\documentclass[11pt]{article}

\usepackage{amssymb,amsmath,amsthm,amsfonts}
\usepackage{mathtools}
\IfFileExists{bbm.sty}{\usepackage{bbm}\newcommand{\1}{\mathbbm{1}}}{\newcommand{\1}{\mathbf{1}}}
\usepackage{microtype}
\usepackage[round,authoryear]{natbib}

\usepackage[
  top=0.8in,
  bottom=1in,
  left=0.9in,
  right=0.9in
]{geometry}

\usepackage{array}
\usepackage{tabularx}
\usepackage{graphicx}

\usepackage{hyperref}

\hypersetup{
  pdftitle={Entropy Geometry of Learned Memory: Entropy Production, Symmetric Information Bottlenecks, and Topological Structure},
  pdfauthor={Justin Candler},
  pdfsubject={Mathematical framework for learned memory dynamics},
  pdfkeywords={entropy production, information bottleneck, memory, stochastic thermodynamics},
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{assumption}[theorem]{Assumption}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\newtheorem*{lemma*}{Lemma}
\newtheorem*{proposition*}{Proposition}
\theoremstyle{definition}
\newtheorem*{assumption*}{Assumption}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\KL}{\mathrm{KL}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\SymMem}{\textsc{SymMem}}
\newcommand{\LsymIB}{\mathcal{L}_{\mathrm{sym\text{-}IB}}}
\newcommand{\Lsib}{\LsymIB}
\newcommand{\Lib}{\mathcal{L}_{\mathrm{IB}}}
\newcommand{\Normal}{\mathcal{N}}
\newcommand{\ED}{\mathsf{ED}}
\newcommand{\Hz}{\mathcal H_0}

\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\tr}{tr}

\begin{document}

\thispagestyle{empty}
\begin{center}
\vspace*{0.65in}
{\LARGE\bfseries Entropy Geometry of Learned Memory\par}
\vspace{0.18in}
{\large Entropy Production, Symmetric Information Bottlenecks,\\
and Topological Structure\par}
\vspace{0.32in}
{\large Justin Candler\par}
\vspace{0.06in}
Independent Researcher\\
Nous Enterprises LLC\par
\vspace{0.22in}
November 28, 2026\par
\vspace{0.62in}
\includegraphics[width=2.85in]{nous_logo.png}\par
\end{center}
\clearpage

\begingroup
\fontsize{10}{11.1}\selectfont
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt}
\begin{center}\large\bfseries Abstract\end{center}

Large language models increasingly rely on explicit memory mechanisms to stabilize behavior over long horizons, aggregate evidence, and moderate hallucinations.
Recent engineering work has proposed time-symmetric memory architectures (\SymMem; \citealp{candler-symmem2025,candler-symmem2026}) equipped with entropy-production penalties and symmetric information-bottleneck (IB) objectives, but the underlying mathematical structure of such systems has remained only partly understood.
This paper develops a formal ``entropy geometry'' for learned memory processes, with three goals: (O1) to relate path-space entropy production to behavioral stability; (O2) to clarify the statistical behavior of symmetric IB objectives in high dimensions; and (O3) to understand how memory topology shapes relaxation, entropy production, and concentration.

We begin by modeling memory as a driven Markov process on a measurable state space, potentially endowed with additional graph structure.
For a fixed observation stream, we define path-space entropy production (EP) in the stochastic-thermodynamic sense: the Kullback--Leibler divergence between the forward path measure and the law of the time-reversed trajectory generated under the time-reversed observation protocol.
We show that EP is a sum of nonnegative per-step divergences, that it vanishes exactly when each forward one-step joint law equals its protocol-reversed counterpart, and that for undriven reversible memories it equals the cumulative relaxation of relative entropy toward equilibrium.
Using Pinsker-type inequalities and transportation inequalities of Talagrand type, we show that small EP controls total variation and Wasserstein distances between forward and reverse trajectories, and hence yields explicit stability bounds for bounded and Lipschitz behavioral observables.
We extend these arguments to perturbed observation streams through a chain-rule protocol divergence, giving robustness guarantees for input perturbations.

We then turn to symmetric IB objectives that couple past and future context $(H^-_\tau,H^+_\tau)$ through an intermediate memory state $M_\tau$ and a task variable $Y_\tau$.
Under a natural multi-view latent structure, restricting the encoder to a sufficient statistic is without loss of optimality, and on that class the symmetric IB objective equals a supervised IB, placing it squarely within the classical IB/InfoMax landscape.
For bounded Donsker--Varadhan critics we prove non-asymptotic, uniform concentration bounds over a parametric critic class, of order $e^{2B}\sqrt{p\log n/n}$ for $p$ parameters and critic range $B$.
These results delineate regimes in which symmetric IB penalties are statistically well behaved versus regimes in which high-capacity or large-range critics make the estimator unreliable, consistent with known formal limits on mutual-information estimation.

Finally, we move beyond flat matrix memories and treat memory as a Markov field on a graph.
For reversible linear-Gaussian dynamics driven by a graph Laplacian $L$, we obtain the exact spectral gap of the memory chain, an exact sandwich of relaxation entropy dissipation and path-space EP in the mean-shift regime (Gaussian marginals with stationary covariance), and a sharp one-sided entropy contraction for arbitrary finite-relative-entropy initial laws, and a Gaussian tail bound, controlled by $\lambda_2$, for the distance of the memory state from a valid set.
For non-reversible memories we give an exact formula for stationary (housekeeping) EP and show that, to leading order in a small antisymmetric drive, it is a mode-weighted quadratic form whose weights grow as the Laplacian eigenvalues shrink, with greater leading-order cost for circulation coupling slower mode pairs at fixed Frobenius norm and step size; a topology ranking requires matching the circulation orientation.
A worked example on a path graph illustrates how eigenmodes, stationary variances, and dissipation rates can be computed in closed form.

Finally, we connect the abstract model to the \SymMem{} architecture.
For residual Gaussian memory updates with integrable stationary transition observables, mean EP has a density-free transition estimator in stationarity; nonstationary total EP additionally includes a marginal-entropy contribution.
Under isotropic noise, a linearized update is reversible exactly when its Jacobian is symmetric, and stationary EP admits exact two-sided bounds when the full noise-whitened linear update has spectral norm strictly below one. A pointwise Jacobian penalty alone is not a nonlinear reversibility certificate.
For reversible frozen kernels, driven EP measures the relative entropy released in an update; a linear Gaussian tracking example quantifies lag separately.
The symmetric positional kernel computes a two-filter smoother rather than a reversible chain, so it separates training-time symmetry from deployment-time reversibility.

Taken together, these results provide a unified framework linking entropy production, information bottlenecks, and memory topology for time-symmetric neural memory systems, and supply concrete tools for analyzing and designing structured memory modules in large models, complementing the empirical \SymMem{} architecture developed in our companion work.



\endgroup

\newpage
\tableofcontents
\newpage

\section{Introduction}

Modern sequence models often require some form of \emph{memory}: a state that summarizes past observations and guides future predictions.
Architectures such as recurrent networks, attention mechanisms, key-value caches, and external memory modules instantiate different trade-offs between expressivity, stability, and computational cost.
Recent work on time-symmetric memory architectures (e.g.\ \SymMem; \citealp{candler-symmem2025}) proposes to treat memory as a stochastic process endowed with three additional structures:
(i) a notion of \emph{entropy production} controlling the degree of time-irreversibility;
(ii) a \emph{symmetric information bottleneck} (IB) objective linking memory to both past and future context; and
(iii) an explicit separation between ``generator'' and ``validator'' circuits that act on a common memory state.

That work left several mathematical questions open, summarized as:

\begin{itemize}
  \item[(O1)] \textbf{Entropy production and stability.}
  Formally quantify how the entropy production of the memory process controls behavioral stability under time reversal and under perturbations of the input stream or model parameters.

  \item[(O2)] \textbf{High-dimensional mutual information.}
  Characterize the statistical behavior of variational estimators for the symmetric IB objective in high-dimensional latent spaces, identifying regimes where they are accurate versus degenerate.

  \item[(O3)] \textbf{Memory topology.}
  Extend memory beyond a flat matrix representation to structured states (graphs, and prospectively manifolds or tensor networks) and characterize how topology interacts with relaxation, entropy production, and the concentration of the memory state near a valid region.
\end{itemize}

This paper addresses each problem in turn.

\subsection{Contribution overview}

We model the memory as a controlled Markov process driven by an external observation stream and make the following contributions.

\paragraph{Entropy production.}
We define forward and time-reversed path measures for the memory process, with the reversed measure obtained by running the same kernels under the time-reversed observation protocol from the final marginal and reading the trajectory backward \citep{crooks1999,seifert2005,seifert2012}.
The path-space entropy production
\(
\Delta S_T = \KL(P_{\mathrm{fwd}} \Vert P_{\mathrm{rev}})
\)
under appropriate integrability decomposes into a system term (change in memory entropy) and a transition-log-ratio term (a physical medium term only with local detailed balance), and also into a sum of nonnegative one-step divergences $\sigma_t$ (Proposition~\ref{prop:per-step}).
It vanishes exactly when all forward and protocol-reversed one-step joint laws agree, and for undriven reversible memories it equals the cumulative relaxation of relative entropy, $\KL(p_0\Vert\pi)-\KL(p_T\Vert\pi)$ (Proposition~\ref{prop:reversible-ep}).

\paragraph{Entropy production--stability bounds.}
We show that small $\Delta S_T$ controls forward/reverse differences for specified \emph{behavioral observables}:
for any bounded or Lipschitz functional $F$ of the memory trajectory, the difference in expectations between forward and protocol-reversed dynamics is bounded by a function of $\Delta S_T$ (with a transportation hypothesis for Lipschitz observables). Perturbed forward dynamics require a distinct divergence.
This yields EP--stability inequalities of the form
\[
\bigl|\E_{\mathrm{fwd}} F - \E_{\mathrm{rev}} F\bigr|
 \;\le\; C_F \sqrt{\Delta S_T},
\]
with explicit constants $C_F$.
For perturbed observation streams the controlling quantity is a protocol divergence that decomposes, by the chain rule, into accumulated per-step kernel divergences along the forward trajectory.
The inequalities themselves are direct applications of Pinsker and transportation inequalities; their content lies in identifying $\Delta S_T$ as the quantity whose smallness certifies statistically time-symmetric behavior.

\paragraph{Symmetric IB in high dimensions.}
We formalize the symmetric IB objective
\(
I(H^-_\tau,H^+_\tau;M_\tau) - \beta I(M_\tau;Y_\tau)
\)
where $H^-_\tau,H^+_\tau$ denote past and future context, $M_\tau$ is memory, and $Y_\tau$ is a task variable (e.g.\ an answer token).
We show that, under natural conditional-independence assumptions, encoders may be restricted to a sufficient statistic of the two views without loss, and that the objective then equals a supervised IB, inheriting the associated InfoMax characterizations.
We then analyze Donsker--Varadhan estimators for the symmetric IB with bounded parametric critics and prove a uniform non-asymptotic deviation bound with explicit dependence on critic dimension, critic range, and sample size.
The exponential dependence on critic range is consistent with formal limitations on high-confidence mutual-information estimation \citep{mcallester-stratos2020}, and clarifies the regimes where symmetric IB estimates are reliable and when they collapse, informing regularization and architecture choices.

\paragraph{Topological memory structure.}
Finally, we generalize the memory state from a flat matrix $M_t\in\R^{n_m\times d_m}$ to a field over a graph.
Transitions are constrained by the underlying topology, and we express relaxation, entropy dissipation, and entropy production in terms of the graph Laplacian spectrum.
For reversible linear-Gaussian graph memories we prove that the spectral gap of the memory chain equals $\eta\lambda_2$, that in the mean-shift regime the per-step relaxation dissipation is sandwiched between $\eta\lambda_2(2-\eta\lambda_2)$ and $\eta\lambda_{\max}(2-\eta\lambda_{\max})$ times the current relative entropy, and that the stationary distance to a nonempty valid set has a Gaussian tail about its mean governed by $\lambda_2$. A standard Gaussian entropy-contraction argument extends the lower dissipation bound to all finite-relative-entropy initial laws.
For non-reversible memories we give an exact formula for stationary EP and a leading-order expansion giving larger weights to slower mode pairs; cross-topology comparisons require matching step size, magnitude and modal orientation.
Together these results show how entropy production scales with the hyperparameters of the memory kernel (the step size $\eta$, the noise covariance, and the topology through its Laplacian spectrum), and we discuss how hierarchical and fractal topologies offer intermediate trade-offs.

\paragraph{Bridge to SymMem (Section~\ref{sec:symmem-bridge}).}
We map each \SymMem{} component to the objects above.
We give an exact medium-term formula and stationary entropy-production estimator for residual Gaussian updates (Proposition~\ref{prop:symmem-medium}).
We prove that a linear update with isotropic noise is reversible if and only if its matrix is symmetric (Lemma~\ref{lem:iso-reversible}), derive a perturbative stationary EP formula (Proposition~\ref{prop:antisym-jacobian}) and an exact spectral-norm bound (Proposition~\ref{prop:ep-resolvent}), and propose a local regularization surrogate.
We derive per-step entropy production for observation-driven memories with reversible kernels, including the steady cost and lag of tracking moving evidence (Propositions~\ref{prop:driven-reversible} and~\ref{prop:tracking}).
We show that the symmetric positional kernel is exactly a two-filter smoother (Proposition~\ref{prop:two-filter}).

The contribution is a synthesis and memory-specific measurement/design framework, with explicit Gaussian specializations of established mathematical tools; priority for the individual standard identities is not claimed. Throughout, our aim is not to propose yet another neural architecture, but to supply an analytic framework, with precisely stated assumptions, for reasoning about entropy, information, and topology in learned memory systems.

\subsection{Scope: what this paper does not do}

To keep claims calibrated, we list what the framework leaves open.
(i) Section~\ref{sec:symmem-bridge} connects the model to the \SymMem{} architecture exactly for its residual Gaussian update and in linearization for reversibility; the nonlinear attention-based update, and the interaction of the forward and backward recursions during training, are not analyzed.
(ii) The generator/validator separation (item~(iii) above) is used only interpretively, through the validator-defined valid set of Section~\ref{sec:geometry-hallucination}; it is not analyzed as a two-circuit dynamical system.
(iii) Observation driving is treated for kernels that are reversible for each fixed observation (Propositions~\ref{prop:driven-reversible} and~\ref{prop:tracking}); driven non-reversible kernels are not given explicit formulas.
(iv) Among variational MI estimators, only Donsker--Varadhan is analyzed; NWJ and InfoNCE are discussed but not bounded.
(v) Graph quantities beyond the Laplacian spectrum, such as effective resistance, are not used.
(vi) No experiments on trained models are reported; numerical checks verify the mathematics only.

\subsection{Related work}

\paragraph{Stochastic thermodynamics.}
Defining entropy production as the log-ratio of forward and time-reversed path probabilities goes back to fluctuation theorems for Markov dynamics \citep{crooks1999} and to trajectory-level entropy for stochastic systems \citep{seifert2005}; see \citet{seifert2012} for a review and \citet{maes2021} for local detailed balance.
Thermodynamic uncertainty relations \citep{barato-seifert2015,gingrich2016,horowitz-gingrich2017} and their discrete-time variants \citep{proesmans-vdb2017} bound current fluctuations by entropy production.
Stochastic thermodynamics has been applied to learning in neural networks, bounding the information a network acquires by the dissipation of the learning process \citep{goldt-seifert2017}.
Excess (non-adiabatic) and housekeeping entropy production for driven systems were separated by \citet{hatano-sasa2001} and \citet{esposito-vdb2010}; Proposition~\ref{prop:driven-reversible} is the discrete-time memory analogue of the excess part.
The weight-learning literature concerns a different object from the inference-time memory state considered here. \citet{sagawa2026} develops stochastic thermodynamics for non-Markovian autoregressive observed sequences, including a linear Gaussian example and experiments on GPT-2 and Qwen3-4B-Base; our object is an explicit stochastic memory-transition state under a fixed observation protocol, not the emitted token process. EP is a statistical path-law divergence here, not a physical energy cost or a semantic-accuracy certificate.

\paragraph{Information bottlenecks and MI estimation.}
The information bottleneck \citep{tishby-IB-1999} and its variational forms \citep{alemi2017deepVIB} are standard tools for representation learning, and their explanatory role for deep networks is debated \citep{saxe2018ib}.
The closest prior work to Section~\ref{sec:symmetric-ib} is the multi-view information bottleneck of \citet{federici2020multiview}, which uses the assumption that two views carry the same task-relevant information to discard view-specific, superfluous information without labels.
Our Proposition~\ref{prop:symib-mvib} is a simpler, supervised counterpart for past and future context.
The Gaussian IB optimization problem has a classical analytic solution \citep{chechik2005}; our Gaussian calculation concerns the optimal DV density-ratio critic, not a new solution of Gaussian IB. Neural MI estimators \citep{belghazi2018MINE,oord2018CPC,poole2019variationalMI,tschannen2019mutual} and their formal limits \citep{mcallester-stratos2020} frame our concentration analysis.

\paragraph{Gaussian dynamics and graph diffusion.}
The equivalence of reversibility and zero EP in continuous-time linear Gaussian dynamics was established by \citet{qian2001}; for stationary multivariate linear processes see \citet{tong-zhang2005}. The continuous-time oscillatory-mode decomposition of dissipation in \citet{sekizawa2024} is adjacent to our discrete-time graph-mode perturbation calculation, not an identical formula. We use standard discrete Lyapunov/Sylvester algebra for the stationary model.
Linear Laplacian dynamics of the form \eqref{eq:linear-dynamics} are the discrete-time consensus and diffusion processes studied in networked control \citep{olfati-saber2007} and network science \citep{masuda2017random}, with spectral graph theory \citep{chung1997spectral} supplying the relevant eigenvalue estimates.
Our treatment of the consensus mode (Section~\ref{sec:topology}) mirrors the standard practice of analyzing consensus dynamics on the disagreement subspace.
What we add is the stochastic-thermodynamic reading: relaxation and housekeeping entropy production of noisy consensus dynamics, and their topology dependence.

\paragraph{Reversible networks and smoothing.}
Reversible residual networks \citep{gomez2017revnet} make layer updates invertible to save activation memory; invertibility of an update is distinct from statistical reversibility of a stochastic memory chain (Section~\ref{sec:symmem-bridge}).
Combining a forward and a backward filter into a smoother is classical \citep{fraser-potter1969}, and it is the structure of symmetric-kernel summaries.

\paragraph{Companion work.}
The original \SymMem{} architecture \citep{candler-symmem2025} motivates this paper; the subsequent Comprehensive release \citep{candler-symmem2026} is the current companion reference. The analysis here is of the explicit mathematical surrogate, not an audit of the full released architecture.
The Biased Belief-State Model and integrity-stack framing \citep{candler-bbsm2025} motivates the validator view of Section~\ref{sec:geometry-hallucination}.
Later work develops governed memory-state dynamics \citep{candler-viscoelastic2026,candler-cns2026} that use the entropy-production and information-bottleneck objects formalized here.

\section{Setup and notation}
\label{sec:setup}

We now formalize the memory process, entropy production, and symmetric IB objective.
Table~\ref{tab:notation} collects the main notation.

\begin{table}[h]
\centering
\small
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.26\textwidth}X}
\hline
\textbf{Symbol} & \textbf{Meaning} \\
\hline
$M_t,\ O_t,\ Y_t$ & Memory state, observation, task variable at step $t$ \\
$k_\phi(\cdot\mid m,o)$ & Transition density of the memory kernel \\
$p_t$, $\pi$ & Marginal density of $M_t$; stationary density (undriven case) \\
$\Theta$, $\tilde o$ & Trajectory reversal; reversed observation protocol \\
$P_{\mathrm{fwd}}$, $P_{\mathrm{rev}}$ & Forward path measure; reversed path measure $\Theta_\#\tilde P$ \\
$\Delta S_T$, $\sigma_t$ & Path-space entropy production; per-step entropy production \\
$\sigma_{\mathrm{ss}}$ & Stationary (housekeeping) entropy production per step \\
$\Ent_t$, $\ED_t$ & Relative entropy to $\pi$; entropy dissipation $\Ent_t-\Ent_{t+1}$ \\
$D_T(o\Vert o')$ & Protocol divergence between two observation streams \\
$H^\pm_\tau$, $U_\tau$, $X_\tau$ & Past/future views, their pair, a sufficient statistic \\
$\LsymIB$, $\Lib$ & Symmetric and supervised IB objectives \\
$T_\theta$, $p$, $B$ & Parametric critic, parameter dimension, critic range \\
$L$, $\lambda_k$, $\varphi_k$ & Graph Laplacian, eigenvalues ($\lambda_1=0<\lambda_2\le\dots$), eigenvectors \\
$\Hz$ & Deviation-from-consensus subspace $(\mathbf 1^\perp)\otimes\R^{d_m}$ \\
$\eta$, $\mu_k=1-\eta\lambda_k$ & Step size; mode contraction factors \\
$\Gamma$, $\gamma_{k,j}$ & Stationary covariance and its mode variances \\
$\mathcal M_{\mathrm{valid}}$, $\mathcal T_\delta$ & Valid memory set and its $\delta$-tube \\
$G_\phi$, $\sigma_{\mathrm{mem}}$ & \SymMem{} residual update map and memory noise scale \\
$A_s$, $A_a$ & Symmetric and antisymmetric parts of a linearized update \\
$m^\star_o$, $d_t$ & Equilibrium mean under observation $o$; lag $m_t-m^\star_{o_{t+1}}$ \\
$\mu^\pm_\tau$ & Causal and anti-causal halves of a symmetric-kernel summary \\
\hline
\end{tabularx}
\caption{Main notation.}
\label{tab:notation}
\end{table}

\subsection{Memory as a driven Markov process}

Let $(\Omega,\mathcal F,\Prob)$ be a probability space supporting:
\begin{itemize}
  \item an \emph{observation process} $(O_t)_{t\ge 0}$ taking values in a measurable space $(\mathcal O,\mathcal B(\mathcal O))$;
  \item a \emph{memory process} $(M_t)_{t\ge 0}$ taking values in a measurable state space $(\mathcal M,\mathcal B(\mathcal M))$;
  \item optionally, a \emph{task process} $(Y_t)_{t\ge 0}$ in state space $(\mathcal Y,\mathcal B(\mathcal Y))$.
\end{itemize}

We model $(M_t)$ as a controlled Markov chain driven by $(O_t)$.
For each observation $o\in\mathcal O$, there is a Markov kernel
\[
K_\phi(\,\cdot \mid m,o): \mathcal M \times \mathcal O \to \mathcal P(\mathcal M)
\]
parametrized by $\phi$.
Given an observation path $o_{0:T}=(o_0,\dots,o_T)$, the memory path measure $P_{\mathrm{fwd}}^{o_{0:T}}$ on $\mathcal M^{T+1}$ is determined by an initial law $\mu_0$ and kernels
\begin{equation}
\Prob(M_0\in A) = \mu_0(A), \qquad
\Prob(M_{t+1}\in A \mid M_t, O_{t+1}=o_{t+1}) = K_\phi(A\mid M_t,o_{t+1})
\end{equation}
for all measurable $A\subseteq\mathcal M$ and $0\le t<T$.
When clear from context we suppress the dependence on $o_{0:T}$ and write $P_{\mathrm{fwd}}$ for the resulting path measure on $\mathcal M^{T+1}$.

\begin{assumption}[Regularity of the memory kernel]
\label{assump:kernel}
The memory state space $(\mathcal M,\mathcal B(\mathcal M))$ is Polish and equipped with a $\sigma$-finite reference measure $\lambda$.
For each $o\in\mathcal O$:
\begin{enumerate}
  \item The transition kernel $K_\phi(\cdot\mid m,o)$ admits a density
  $k_\phi(\cdot\mid m,o)$ with respect to $\lambda$, and
  $(m,m',o)\mapsto k_\phi(m'\mid m,o)$ is measurable and locally bounded.
  \item \emph{Microscopic reversibility of supports:} $k_\phi(m'\mid m,o)>0$ if and only if $k_\phi(m\mid m',o)>0$.
  \item The initial law $\mu_0$ has a density $p_0$ with respect to $\lambda$; consequently each marginal law of $M_t$ has a density $p_t$.
  \item In the undriven case (a fixed observation), the kernel is Feller, irreducible, and aperiodic on $\mathcal M$.
\end{enumerate}
\end{assumption}

These assumptions are standard.
Items~1 and~3 ensure well-defined path densities; item~2 ensures that every transition possible forward is possible in reverse, which is exactly what is needed for the absolute continuity in Lemma~\ref{lem:path-ratio}; item~4 is used only when we speak of stationary laws of undriven dynamics.
We assume throughout that observations are even under time reversal, i.e.\ they carry no velocity-like variables that change sign when time is reversed.

\subsection{Time reversal and entropy production}

Fix a finite horizon $T\in\mathbb N$.
Let $M_{0:T} := (M_0,\dots,M_T)$ denote the memory trajectory, and let
\[
\Theta:\mathcal M^{T+1}\to\mathcal M^{T+1},\qquad \Theta(m_0,\dots,m_T):=(m_T,\dots,m_0)
\]
be the trajectory-reversal map.
The time-reversed observation protocol is
\[
\tilde o_{s} := o_{T+1-s},\qquad s=1,\dots,T,
\]
so that the $s$-th reversed transition is driven by the same observation as the forward transition it undoes.

\begin{definition}[Reversed process and reversed path measure]
\label{def:reverse}
Let $\tilde P$ be the law of the Markov chain $(\tilde M_s)_{s=0}^T$ with initial density $p_T$ (the final forward marginal) and transitions $\tilde M_{s+1}\sim K_\phi(\cdot\mid \tilde M_s,\tilde o_{s+1})$: the \emph{same} kernels run under the reversed protocol.
The reversed path measure is the image of $\tilde P$ under trajectory reversal,
\[
P_{\mathrm{rev}} := \Theta_{\#}\tilde P .
\]
For an observable $F$ we write $\E_{\mathrm{rev}}F := \E_{P_{\mathrm{rev}}}[F] = \E_{\tilde P}[F\circ\Theta]$.
\end{definition}

Initializing the reversed process at $p_T$ yields total EP under the chosen protocol comparator. Other initializations or adjoint kernels yield different path divergences; a non-adiabatic/housekeeping decomposition requires its own comparator and assumptions \citep{seifert2012,esposito-vdb2010}.

\begin{remark}[Why not the Bayesian backward kernel]
\label{rem:bayes-reversal}
A tempting alternative is to define the reverse process through the Bayesian backward kernels
$\tilde k(m_t\mid m_{t+1})=p_t(m_t)k_\phi(m_{t+1}\mid m_t,o_{t+1})/p_{t+1}(m_{t+1})$, started at $p_T$.
By Bayes' rule this produces exactly the same joint law of $(M_0,\dots,M_T)$ as the forward chain, so the resulting ``entropy production'' is identically zero for every dynamics.
Entropy production must instead compare the forward law with the probability that the \emph{forward} dynamics, run backward in time, retraces the trajectory, which is what Definition~\ref{def:reverse} does.
\end{remark}

Under Assumption~\ref{assump:kernel}, $P_{\mathrm{fwd}}$ is absolutely continuous with respect to $P_{\mathrm{rev}}$ on the path space, and the Radon--Nikodym derivative admits a familiar factorization.

\begin{lemma}[Pathwise log-density ratio]
\label{lem:path-ratio}
Under Assumption~\ref{assump:kernel}, $P_{\mathrm{fwd}}\ll P_{\mathrm{rev}}$ and, $P_{\mathrm{fwd}}$-almost surely,
\begin{equation}
\label{eq:path-ratio}
\log\frac{\mathrm{d}P_{\mathrm{fwd}}}{\mathrm{d}P_{\mathrm{rev}}}(M_{0:T})
 = \underbrace{\log\frac{p_0(M_0)}{p_T(M_T)}}_{\text{system term}}
   + \underbrace{\sum_{t=0}^{T-1}
       \log\frac{k_\phi(M_{t+1}\mid M_t,o_{t+1})}{k_\phi(M_t\mid M_{t+1},o_{t+1})}}_{\text{medium term}}.
\end{equation}
\end{lemma}

\begin{proof}
With respect to $\lambda^{\otimes(T+1)}$, $P_{\mathrm{fwd}}$ has density
$p_0(m_0)\prod_{t=0}^{T-1}k_\phi(m_{t+1}\mid m_t,o_{t+1})$.
Since $\lambda^{\otimes(T+1)}$ is invariant under $\Theta$, $P_{\mathrm{rev}}=\Theta_\#\tilde P$ has density $\tilde p(\Theta m_{0:T})$, where $\tilde p$ is the density of $\tilde P$; the explicit computation is in Appendix~\ref{app:path-ratio} and gives
$p_T(m_T)\prod_{t=0}^{T-1}k_\phi(m_t\mid m_{t+1},o_{t+1})$.
By Assumption~\ref{assump:kernel}(2) this density is positive wherever the forward density is, so $P_{\mathrm{fwd}}\ll P_{\mathrm{rev}}$, and the ratio of densities is \eqref{eq:path-ratio}.
\end{proof}

\begin{definition}[Path-space entropy production]
The \emph{entropy production} over horizon $T$ is the Kullback--Leibler divergence
\begin{equation}
\Delta S_T(\phi)
 := \KL\bigl(P_{\mathrm{fwd}} \Vert P_{\mathrm{rev}}\bigr)
 = \E_{\mathrm{fwd}}
   \Bigl[
      \log\frac{\mathrm{d}P_{\mathrm{fwd}}}{\mathrm{d}P_{\mathrm{rev}}}(M_{0:T})
   \Bigr]\ \ge\ 0.
\end{equation}
\end{definition}

If the endpoint log densities and transition log-ratio terms are integrable under the forward law, combining this with Lemma~\ref{lem:path-ratio} yields the decomposition
\begin{equation}
\label{eq:ep-decomposition}
\Delta S_T(\phi)
 = \underbrace{h(p_T)-h(p_0)}_{\Delta S^{\mathrm{sys}}_T}
 + \underbrace{\sum_{t=0}^{T-1}\E_{\mathrm{fwd}}\Bigl[\log\frac{k_\phi(M_{t+1}\mid M_t,o_{t+1})}{k_\phi(M_t\mid M_{t+1},o_{t+1})}\Bigr]}_{\Delta S^{\mathrm{med}}_T},
\end{equation}
where $h$ denotes differential entropy with respect to $\lambda$.
With local detailed balance this has the physical interpretation of the trajectory-level decomposition of \citet{seifert2005}: the change in the memory's own entropy plus the entropy exchanged with the environment through the update rule.
Without local detailed balance the second term is a statistical transition-log-ratio contribution, not necessarily physical heat or entropy flow. Neither term is separately nonnegative in general; their sum is.
A finer statement holds.

\begin{proposition}[Per-step decomposition]
\label{prop:per-step}
For $0\le t<T$ define the one-step joint densities on $\mathcal M^2$
\[
q_t(x,y):=p_t(x)\,k_\phi(y\mid x,o_{t+1}),\qquad
\tilde q_t(x,y):=p_{t+1}(y)\,k_\phi(x\mid y,o_{t+1}),
\]
and $\sigma_t := \KL(q_t\Vert\tilde q_t)$.
Then $\tilde q_t$ is a probability density, $\sigma_t\ge0$, and
\begin{equation}
\label{eq:ep-sum}
\Delta S_T(\phi)=\sum_{t=0}^{T-1}\sigma_t .
\end{equation}
In particular $T\mapsto\Delta S_T$ is nondecreasing along a fixed protocol.
\end{proposition}

\begin{proof}
$\int\!\!\int\tilde q_t(x,y)\,\lambda(\mathrm dx)\lambda(\mathrm dy)=\int p_{t+1}(y)\,\lambda(\mathrm dy)=1$, so $\tilde q_t$ is a probability density, and $\sigma_t\ge0$ by Gibbs' inequality.
Since $(M_t,M_{t+1})$ has density $q_t$ under $P_{\mathrm{fwd}}$,
\[
\sigma_t=\E_{\mathrm{fwd}}\Bigl[\log\frac{p_t(M_t)}{p_{t+1}(M_{t+1})}
  +\log\frac{k_\phi(M_{t+1}\mid M_t,o_{t+1})}{k_\phi(M_t\mid M_{t+1},o_{t+1})}\Bigr].
\]
Summing the joint log-ratios pointwise telescopes the intermediate marginal terms, giving \eqref{eq:path-ratio}. Each joint log-ratio has integrable negative part (for probability densities $q,\tilde q$, $\int_{q<\tilde q}q\log(\tilde q/q)\le 1/e$), so for finite $T$ the expectation of their sum equals the sum of the KL divergences even if some are infinite. No separate differential-entropy finiteness is needed for this identity.
\end{proof}

The term $\tilde q_t(x,y)$ is the density, evaluated at the forward pair $(x,y)$, of the event that the memory, started from the next marginal $p_{t+1}$ at $y$, steps back to $x$.
Thus $\sigma_t$ measures how distinguishable a single forward update is from its reversal.

\begin{corollary}[Per-step control of entropy production]
\label{cor:per-step-ep}
If there exists $\varepsilon\ge 0$ such that $\sigma_t\le\varepsilon$ for all $t=0,\dots,T-1$, then
\[
  \Delta S_T(\phi) \le T\,\varepsilon .
\]
In particular, entropy production grows at most linearly in $T$ when every step is uniformly close to reversible, and the bound is tight for stationary dynamics with constant per-step production.
\end{corollary}

\begin{remark}[When entropy production vanishes]
\label{rem:zero-ep}
$\sigma_t=0$ if and only if $p_t(x)k_\phi(y\mid x,o_{t+1})=p_{t+1}(y)k_\phi(x\mid y,o_{t+1})$ almost everywhere.
If $p_t=p_{t+1}=\pi$ and $k_\phi(\cdot\mid\cdot,o)$ satisfies detailed balance with respect to $\pi$, then $\sigma_t=0$.
Stationarity alone is \emph{not} sufficient: a stationary chain without detailed balance carries probability currents and has $\sigma_t>0$; this is the \emph{housekeeping} entropy production computed for linear-Gaussian memories in Appendix~\ref{app:graph-gaussian}.
Entropy production therefore measures time-irreversibility induced by the driving observations, by non-equilibrated memory, and by non-reversible update rules, not mere deviation from stationarity.
\end{remark}

\begin{proposition}[Entropy production of an undriven reversible memory]
\label{prop:reversible-ep}
Suppose the kernel does not depend on the observation, $k_\phi(\cdot\mid\cdot,o)\equiv k$, and satisfies detailed balance with respect to a probability density $\pi>0$: $\pi(x)k(y\mid x)=\pi(y)k(x\mid y)$.
Then for every initial density $p_0$ with $\KL(p_0\Vert\pi)<\infty$,
\begin{equation}
\label{eq:reversible-ep}
\Delta S_T=\KL(p_0\Vert\pi)-\KL(p_T\Vert\pi)=\sum_{t=0}^{T-1}\ED_t,
\qquad \ED_t:=\KL(p_t\Vert\pi)-\KL(p_{t+1}\Vert\pi).
\end{equation}
\end{proposition}

\begin{proof}
Detailed balance gives $\log\bigl(k(M_{t+1}\mid M_t)/k(M_t\mid M_{t+1})\bigr)=\log\bigl(\pi(M_{t+1})/\pi(M_t)\bigr)$, so the medium term in \eqref{eq:path-ratio} telescopes to $\log\pi(M_T)-\log\pi(M_0)$.
Hence $\Delta S_T=\E[\log(p_0/\pi)(M_0)]-\E[\log(p_T/\pi)(M_T)]$ with $M_0\sim p_0$ and $M_T\sim p_T$, which is \eqref{eq:reversible-ep}.
\end{proof}

\begin{remark}[Stationary case and relaxation]
If, in addition, $M_0\sim\pi$, then $\Delta S_T=0$ for every $T$.
Proposition~\ref{prop:reversible-ep} is the precise link between path-space entropy production and the relaxation (entropy-dissipation) quantities studied in Section~\ref{sec:topology}: for reversible memories, all entropy production is \emph{excess} production released while relaxing toward equilibrium, and the per-step entropy production equals the per-step entropy dissipation, $\sigma_t=\ED_t$.
\end{remark}

\subsection{Behavioral observables}

We are ultimately interested in \emph{behavioral functionals} of the memory process, representing model behavior.
Formally, let
\[
F: \mathcal M^{T+1} \to \R
\]
be a measurable functional (e.g.\ indicator of consistent answers under perturbations, loss on a downstream task, calibration score).
We abbreviate
\(
\E_{\mathrm{fwd}} F := \E_{P_{\mathrm{fwd}}}[F(M_{0:T})]
\)
and $\E_{\mathrm{rev}} F := \E_{P_{\mathrm{rev}}}[F(M_{0:T})]$, the expectation of $F$ on reversed-process trajectories read backward (Definition~\ref{def:reverse}).

The central question of O1 is: how does $\Delta S_T(\phi)$ control
\(
|\E_{\mathrm{fwd}} F - \E_{\mathrm{rev}} F|
\)
and, more generally, differences between expectations under perturbed dynamics?

\subsection{Symmetric information bottleneck}

We now recall the symmetric IB objective arising in time-symmetric memory architectures.
Fix an index $\tau\in\{0,\dots,T\}$.
Let
\begin{itemize}
  \item $H^-_\tau$ denote a summary of past features (e.g.\ encoder states at or before $\tau$);
  \item $H^+_\tau$ denote a summary of future features (at or after $\tau$);
  \item $M_\tau$ denote the memory state at time $\tau$;
  \item $Y_\tau$ denote a task variable (e.g.\ an answer token or classification label) derived from the same episode.
\end{itemize}
We assume all four variables are defined on a common probability space and admit a joint law.

\begin{definition}[Symmetric IB objective]
The \emph{symmetric information bottleneck} objective at index $\tau$ is
\begin{equation}
\LsymIB
  := I(H^-_\tau,H^+_\tau;M_\tau)
     - \beta\, I(M_\tau;Y_\tau),
\end{equation}
where $I(\cdot;\cdot)$ denotes mutual information and $\beta>0$ is a trade-off parameter.
\end{definition}

In practice, one minimizes $\LsymIB$ over parameters of an encoder $q_\phi(m\mid h^-,h^+)$ and a task decoder $q_\psi(y\mid m)$ using variational bounds on mutual information.
Section~\ref{sec:symmetric-ib} analyzes this objective in high dimensions.

\subsection{Topological memory structure}

So far we have treated $\mathcal M$ as an abstract measurable space.
For O3 we enrich it with a \emph{topological} or \emph{geometric} structure.

A convenient starting point is a finite graph $G=(V,E)$ with $|V|=n_m$ nodes, representing memory ``sites'', and local states $M_t(v)\in\R^{d_m}$ at each node $v\in V$.
We write
\[
M_t = (M_t(v))_{v\in V} \in \mathcal M:= \R^{d_m n_m}.
\]
The adjacency matrix $A_G$, degree matrix $D$, and (combinatorial) Laplacian $L = D-A_G$ encode the topology.
Transitions of the memory Markov chain are constrained to respect this topology, for example via local update rules of the form
\begin{equation}
\label{eq:local-update-setup}
M_{t+1}(v)
  = F_\phi\bigl(M_t(v), \{M_t(u)\colon u\sim v\}, O_{t+1}\bigr)
    + \xi_{t+1}(v),
\end{equation}
where $u\sim v$ indicates neighbors and $\xi_{t+1}(v)$ is noise.
Section~\ref{sec:topology} relates properties of $G$ (spectral gap, spectrum, diameter) to relaxation, entropy production, and concentration of the memory state.

\section{Entropy production and behavioral stability}
\label{sec:entropy-stability}

We now address Problem (O1): quantify how entropy production controls the stability of behavioral observables.

\subsection{Standing assumptions for the memory process}
\label{subsec:standing-assumptions}

Throughout this section we work under Assumption~\ref{assump:kernel}.
We additionally assume a path-space transportation inequality for the reverse-time dynamics.

\begin{assumption}[Path-space transportation inequality]
\label{assump:t2}
Let $P_{\mathrm{rev}}$ denote the reversed path measure on
$\mathcal M^{T+1}$ induced by the memory process under a fixed observation
sequence. There exists a constant $C>0$ and a metric $d_T$ on
$\mathcal M^{T+1}$ such that $P_{\mathrm{rev}}$ satisfies a Talagrand
$T_2(C)$ inequality:
for all probability measures $Q$ on $\mathcal M^{T+1}$ with
$Q \ll P_{\mathrm{rev}}$,
\[
  W_2^2(Q,P_{\mathrm{rev}})
  \;\le\; 2C\,\KL(Q \Vert P_{\mathrm{rev}}),
\]
where $W_2$ is the $2$-Wasserstein distance induced by $d_T$.
\end{assumption}

Transportation inequalities of this type originate with \citet{talagrand1996} for Gaussian measures and follow from logarithmic Sobolev inequalities \citep{otto-villani2000,bobkov-gotze1999}; see \citet{villani2008,ledoux2001,bakry-gentil-ledoux2014}.
For Gaussian path measures (e.g. linear Gaussian dynamics with Gaussian initial law), Assumption~\ref{assump:t2} holds for the Euclidean path metric with $C$ equal to the largest eigenvalue of the path covariance. This constant may depend on the horizon; it need not grow without bound in a fixed stable system. For nonlinear kernels the transportation inequality is an independent hypothesis.

\subsection{EP and total variation distance}

Our first result is a generic inequality between entropy production and total variation distance between the forward and reverse path measures.

\begin{definition}[Total variation distance]
For probability measures $P,Q$ on a measurable space $(\mathcal X,\mathcal A)$, the total variation distance is
\[
\|P-Q\|_{\TV}
 := \sup_{A\in\mathcal A} |P(A)-Q(A)|
 = \frac12 \int_{\mathcal X} \bigl|\mathrm{d}P - \mathrm{d}Q\bigr|.
\]
\end{definition}

\begin{lemma}[Pinsker inequality; \citealp{pinsker1964,cover-thomas-2006}]
\label{lem:pinsker}
For any $P,Q$ with $P\ll Q$,
\begin{equation}
\|P-Q\|_{\TV}^2 \le \tfrac12 \KL(P\Vert Q).
\end{equation}
\end{lemma}

A self-contained proof is given in Appendix~\ref{app:pinsker}.
Applying Lemma~\ref{lem:pinsker} to $P_{\mathrm{fwd}}$ and $P_{\mathrm{rev}}$ yields:

\begin{proposition}[EP bounds pathwise TV distance]
\label{prop:ep-tv}
Under Assumption~\ref{assump:kernel},
\begin{equation}
\|P_{\mathrm{fwd}} - P_{\mathrm{rev}}\|_{\TV}
 \;\le\; \sqrt{\tfrac12 \Delta S_T(\phi)}.
\end{equation}
\end{proposition}

\subsection{EP and bounded behavioral observables}

We can now control differences in expectations of bounded observables.

\begin{proposition}[EP--stability for bounded observables]
\label{prop:ep-bounded}
Let $F:\mathcal M^{T+1}\to\R$ satisfy $\|F\|_\infty := \sup_{x} |F(x)| <\infty$.
Then
\begin{equation}
\bigl|\E_{\mathrm{fwd}} F - \E_{\mathrm{rev}} F\bigr|
  \le 2 \|F\|_\infty \,\|P_{\mathrm{fwd}} - P_{\mathrm{rev}}\|_{\TV}
  \le 2\|F\|_\infty \sqrt{\tfrac12 \Delta S_T(\phi)}.
\end{equation}
\end{proposition}

\begin{proof}
The first inequality is a standard property of total variation distance:
\[
\bigl|\E_P F - \E_Q F\bigr|
 = \left|\int F\,(\mathrm{d}P-\mathrm{d}Q)\right|
 \le \|F\|_\infty \int |\mathrm{d}P-\mathrm{d}Q|
 = 2\|F\|_\infty \|P-Q\|_{\TV}.
\]
Applying Proposition~\ref{prop:ep-tv} yields the second inequality.
\end{proof}

\begin{remark}[Interpretation]
If $\Delta S_T(\phi)$ is small, then any bounded functional of the memory trajectory has nearly identical expectation under forward and time-reversed dynamics.
In practice this means that statistics of model behavior that can be written as bounded functionals of memory (error rates, abstention frequencies, calibration scores) cannot distinguish the memory's forward evolution from its time reversal by more than $O(\sqrt{\Delta S_T})$.
By Proposition~\ref{prop:reversible-ep}, a reversible memory started in equilibrium has $\Delta S_T=0$; positive EP arises from relaxation out of a non-equilibrium state, from driving by observations, or from non-reversible update rules.
\end{remark}

\subsection{EP and Lipschitz observables}

For many tasks, $F$ is not merely bounded but \emph{Lipschitz} with respect to a metric $d_T$ on the path space, e.g.\ an $L^2$ path metric.
In that case we can refine the bound using transportation inequalities.

Let $(\mathcal X,d)$ be a Polish metric space and let $\mathcal P_2(\mathcal X)$ be the space of measures with finite second moment.
We say that a measure $\mu$ satisfies a $T_2(C)$ transportation inequality if for all $\nu\ll\mu$
\begin{equation}
W_2^2(\nu,\mu) \le 2C\, \KL(\nu\Vert\mu),
\end{equation}
where $W_2$ is the $2$-Wasserstein distance.

Assumption~\ref{assump:t2} posits such a $T_2(C)$ inequality for $P_{\mathrm{rev}}$ on the path space with respect to a path metric $d_T$; in many reversible Markov settings this follows from a log-Sobolev inequality.
Then for any $1$-Lipschitz $F$ we have the Kantorovich--Rubinstein duality bound
\begin{equation}
\bigl|\E_{\mathrm{fwd}} F - \E_{\mathrm{rev}} F\bigr|
  \le W_1(P_{\mathrm{fwd}},P_{\mathrm{rev}})
  \le W_2(P_{\mathrm{fwd}},P_{\mathrm{rev}}).
\end{equation}
Combining with $T_2(C)$ yields:

\begin{proposition}[EP--stability for Lipschitz observables]
\label{prop:ep-lipschitz}
Suppose $P_{\mathrm{rev}}$ satisfies a $T_2(C)$ inequality on the path space and let $F$ be $L$-Lipschitz with respect to $d_T$.
Then
\begin{equation}
\bigl|\E_{\mathrm{fwd}} F - \E_{\mathrm{rev}} F\bigr|
  \le L \sqrt{2 C\, \Delta S_T(\phi)}.
\end{equation}
\end{proposition}

The proof is a straightforward combination of Kantorovich--Rubinstein duality, the $T_2(C)$ inequality from Assumption~\ref{assump:t2}, and the identity $\Delta S_T(\phi)=\KL(P_{\mathrm{fwd}}\Vert P_{\mathrm{rev}})$; details are in Appendix~\ref{app:ep-observables}.

\subsection{Perturbations of the observation stream}

So far we have compared forward and time-reversed dynamics for a fixed observation path.
In practice we care more about stability under perturbations of the \emph{observations} $O_{0:T}$ (e.g.\ changes in prompts, noise in retrieved documents, small edits).

Let $o_{0:T}$ and $o'_{0:T}$ be two observation sequences and let $P_{\mathrm{fwd}}^{o}$ and $P_{\mathrm{fwd}}^{o'}$ be the corresponding memory path measures.
Define the \emph{protocol divergence} between the two dynamics,
\begin{equation}
\label{eq:protocol-divergence}
D_T(o\Vert o')
 := \KL\bigl(P_{\mathrm{fwd}}^{o} \Vert P_{\mathrm{fwd}}^{o'}\bigr)
 =\KL(p_0\Vert p_0')+\sum_{t=0}^{T-1}\E^{o}_{\mathrm{fwd}}\Bigl[\KL\bigl(K_\phi(\cdot\mid M_t,o_{t+1})\,\Vert\, K_\phi(\cdot\mid M_t,o'_{t+1})\bigr)\Bigr],
\end{equation}
where the second equality is the chain rule for KL divergence and $p_0'$ is the initial density under $o'$ (usually $p_0'=p_0$, in which case the first term vanishes).
This divergence compares two forward processes and is distinct from $\Delta S_T$.
For finite protocol KL the two forward laws must satisfy the relevant cross-protocol absolute-continuity and integrability conditions; otherwise the bound is vacuous. Pinsker's inequality yields:

\begin{proposition}[Observation perturbation stability]
\label{prop:obs-perturb}
For any bounded $F$,
\begin{equation}
\bigl|\E_{\mathrm{fwd}}^{o} F - \E_{\mathrm{fwd}}^{o'} F\bigr|
 \le 2\|F\|_\infty \sqrt{\tfrac12 D_T(o\Vert o')}.
\end{equation}
If $F$ is $L$-Lipschitz and $P_{\mathrm{fwd}}^{o'}$ satisfies a $T_2(C)$ inequality, the same refinement as in Proposition~\ref{prop:ep-lipschitz} applies: $\bigl|\E_{\mathrm{fwd}}^{o} F - \E_{\mathrm{fwd}}^{o'} F\bigr|\le L\sqrt{2C\,D_T(o\Vert o')}$.
\end{proposition}

This gives a direct way to quantify robustness of memory-based behavior to perturbations in the input stream, mediated by relative entropy between the induced path measures.
The chain-rule form \eqref{eq:protocol-divergence} makes the bound operational: robustness to a prompt or retrieval perturbation is controlled by the accumulated per-step divergence between the perturbed and unperturbed memory kernels, averaged along the forward trajectory.

\section{Symmetric information bottlenecks in high dimensions}
\label{sec:symmetric-ib}

We now turn to Problem (O2): the behavior of symmetric IB objectives and their
variational estimators in high-dimensional settings.

Throughout this section we fix a time index $\tau$ and write
\[
  U_\tau := (H^-_\tau,H^+_\tau), \qquad
  M_\tau, \qquad
  Y_\tau
\]
for the combined past--future view, memory state, and task variable defined in
Section~\ref{sec:setup}.  When no confusion can arise we abbreviate
$U:=U_\tau$, $M:=M_\tau$, $Y:=Y_\tau$.

\subsection{Multi-view latent structure and symmetric IB}

We first formalize the latent multi-view structure that underlies the
symmetric IB objective.\footnote{See the classical information bottleneck
\citep{tishby-IB-1999} and the variational forms in
\citep{alemi2017deepVIB,poole2019variationalMI,tschannen2019mutual}.}

\begin{assumption}[Multi-view latent structure]
\label{assump:multiview}
For each index $\tau$ there exists a latent variable $Z_\tau$ such that
the following conditional independence relations hold:
\begin{enumerate}
  \item $(H^-_\tau,H^+_\tau) \perp\!\!\!\perp Y_\tau \mid Z_\tau$;
  \item $H^-_\tau \perp\!\!\!\perp H^+_\tau \mid Z_\tau$;
  \item The memory state $M_\tau$ is generated from a (possibly stochastic)
        encoder $p_\phi(m_\tau \mid h^-_\tau,h^+_\tau)$, so that
        $M_\tau$ is conditionally independent of $(Z_\tau,Y_\tau)$ given
        $(H^-_\tau,H^+_\tau)$.
\end{enumerate}
We further assume that there exists a (possibly vector-valued) statistic
$X_\tau = s(H^-_\tau,H^+_\tau)$ such that $X_\tau$ is \emph{sufficient} for
$Z_\tau$:
\[
  p(z_\tau \mid h^-_\tau,h^+_\tau)
  \;=\; p(z_\tau \mid x_\tau)
  \quad\text{for } x_\tau = s(h^-_\tau,h^+_\tau).
\]
\end{assumption}

Intuitively, $Z_\tau$ represents the task-relevant latent state of the episode
at index $\tau$, $(H^-_\tau,H^+_\tau)$ are noisy multi-view observations of it,
and $X_\tau$ is a sufficient statistic of $(H^-_\tau,H^+_\tau)$ for $Z_\tau$ (not necessarily minimal).  The reduction is over unrestricted stochastic kernels on standard Borel spaces (regular conditional laws exist); it does not guarantee realization in a fixed parametric class. The encoder is allowed to be stochastic, but, as we now show, it
may depend on $(H^-_\tau,H^+_\tau)$ only through $X_\tau$ without loss in optimality.
Condition~2 motivates the multi-view interpretation (the past and future views are conditionally independent readings of the same latent) but is not used in the proofs below.

Recall from Section~\ref{sec:setup} that the symmetric IB objective at index
$\tau$ is
\[
  \Lsib := I(U_\tau;M_\tau) - \beta I(M_\tau;Y_\tau),
  \qquad \beta>0.
\]

\begin{proposition}[Reduction to supervised IB under multi-view structure]
\label{prop:symib-mvib}
Suppose Assumption~\ref{assump:multiview} holds.
\begin{enumerate}
  \item For every encoder $p_\phi(m\mid u)$ there is an encoder $\tilde q(m\mid x)$, depending on $u$ only through $x=s(u)$, such that $I(U;\tilde M)\le I(U;M)$ and $I(\tilde M;Y)=I(M;Y)$. Hence restricting to such encoders does not increase the infimum of $\Lsib$.
  \item For every encoder of the form $q_\phi(m\mid s(u))$, with the joint law of $(U,X,Y)$ fixed,
  \[
  I(U_\tau;M_\tau) = I(X_\tau;M_\tau), \qquad I(M_\tau;Y_\tau) \text{ unchanged,}
  \]
  and hence $\Lsib=\Lib(X_\tau,M_\tau,Y_\tau)$, where
  \begin{equation}
  \label{eq:supervised-ib}
  \Lib(X_\tau,M_\tau,Y_\tau)
  := I(X_\tau;M_\tau) - \beta I(M_\tau;Y_\tau).
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
We work at a fixed $\tau$ and suppress the index; full details are in Appendix~\ref{app:symib-proofs}.

\emph{Step 1: Markov relations.}
By condition~1 and sufficiency, $p(y\mid u)=\int p(y\mid z)p(z\mid s(u))\,\mathrm dz=p(y\mid s(u))$, so $U\to X\to Y$ is a Markov chain (indeed $U\to X\to Z\to Y$).
Under an encoder of the form $q_\phi(m\mid s(u))$ we also have $U\to X\to M$, and the joint law factors as
\[
  p(u,x,z,y,m)
  = p(u)\, \1\{x=s(u)\}\, p(z\mid x)\, p(y\mid z)\, q_\phi(m\mid x).
\]

\emph{Step 2: $I(U;M)=I(X;M)$ for $X$-measurable encoders.}
By the chain rule,
\(
  I(U;M) = I(X,U;M) = I(X;M) + I(U;M\mid X),
\)
and $M \perp\!\!\!\perp U \mid X$ gives $I(U;M\mid X)=0$.

\emph{Step 3: reduction of a general encoder.}
Given $p_\phi(m\mid u)$, let $\tilde q(m\mid x)$ be the conditional law of $M$ given $X=x$.
Because $Y\perp\!\!\!\perp U\mid X$, the pair $(\tilde M,Y)$ has the same law as $(M,Y)$, so $I(\tilde M;Y)=I(M;Y)$.
The pair $(X,\tilde M)$ has the same law as $(X,M)$, so by Step~2 and data processing, $I(U;\tilde M)=I(X;M)\le I(U;M)$.
\end{proof}

Proposition~\ref{prop:symib-mvib} situates the symmetric IB objective firmly
inside the classical IB / InfoMax landscape: under a natural multi-view
structure, optimizing a symmetric bottleneck on $(H^-_\tau,H^+_\tau,M_\tau)$
is equivalent to an ordinary supervised IB on a single sufficient statistic
$X_\tau$ of the two views.
The reduction is elementary.
Its role is to show that, under multi-view structure, the ``symmetric'' bottleneck adds no new optimization problem beyond choosing the right statistic of past and future context.
It complements the unsupervised multi-view IB of \citet{federici2020multiview}, which instead exploits the redundancy between views to discard view-specific information when no labels are available.

\subsection{Variational representations and parametric critics}

The symmetric IB objective is not directly tractable in high dimension.
We therefore introduce variational representations for mutual information.

Let $(U,V)$ be random variables with joint distribution $P_{UV}$ and
product-of-marginals distribution $P_U\otimes P_V$, and let
\(
  \frac{\mathrm d P_{UV}}{\mathrm d (P_U\otimes P_V)}(u,v)
\)
denote the Radon--Nikodym derivative whenever it exists.

\begin{lemma}[Donsker--Varadhan representation for mutual information; \citealp{donsker-varadhan1975}]
\label{lem:dv-mi}
Assume $P_{UV} \ll P_U\otimes P_V$ and
$I(U;V) = \KL(P_{UV} \Vert P_U\otimes P_V) < \infty$.
Then
\begin{equation}
\label{eq:dv-mi}
  I(U;V)
  = \sup_{T}
      \Big\{
        \E\big[T(U,V)\big]
        - \log \E\big[e^{T(U,V')}\big]
      \Big\},
\end{equation}
where the supremum ranges over all measurable functions
$T:\mathcal U\times\mathcal V\to\R$ for which the expectations are finite, and
$V'$ is an independent copy of $V$.
When $P_{UV}$ and $P_U\otimes P_V$ are equivalent, the supremum is attained at
\[
  T^\star(u,v)
  = \log\frac{\mathrm d P_{UV}}{\mathrm d (P_U\otimes P_V)}(u,v),
\]
up to additive constants. If the density ratio vanishes on a set of positive product measure, real-valued critics approach the supremum by truncation but need not attain it.
\end{lemma}

\begin{proof}
The statement is an application of the Donsker--Varadhan variational formula
for Kullback--Leibler divergence.
For any probability measures $P\ll Q$ on the same space,
\[
  \KL(P\Vert Q)
  = \sup_{T}
    \Big\{
      \int T \,\mathrm dP
      - \log\int e^T \,\mathrm dQ
    \Big\},
\]
with supremum attained by the log-density ratio if $P$ and $Q$ are equivalent and the KL is finite. Otherwise use truncation of the extended log-density ratio.
Taking $P=P_{UV}$ and $Q=P_U\otimes P_V$ yields \eqref{eq:dv-mi}.
\end{proof}

Specializing to $U=U_\tau=(H^-_\tau,H^+_\tau)$ and $V=M_\tau$ gives
\[
  I(U_\tau;M_\tau)
  = \sup_T
      \Big\{
        \E[T(U_\tau,M_\tau)]
        - \log \E[e^{T(U_\tau,M'_\tau)}]
      \Big\}.
\]
In practice, one restricts $T$ to a parametric family
$\{T_\theta\}_{\theta\in\Theta}$ and maximizes over $\Theta$.

Let $(U_i,V_i)_{i=1}^n$ be i.i.d.\ samples from $P_{UV}$ and let
$(V_i')_{i=1}^n$ be i.i.d.\ samples from $P_V$, independent of the
$(U_i,V_i)$.
The empirical DV functional is
\begin{equation}
\label{eq:emp-dv}
  \widehat I_{\mathrm{DV}}^{(n)}(\theta)
  := \frac1n\sum_{i=1}^n T_\theta(U_i,V_i)
    - \log\Big(
        \frac1n\sum_{i=1}^n e^{T_\theta(U_i,V'_i)}
      \Big).
\end{equation}
We write $I_{\mathrm{DV}}(\theta)$ for the corresponding population quantity,
\[
  I_{\mathrm{DV}}(\theta)
  := \E[T_\theta(U,V)] - \log \E[e^{T_\theta(U,V')}],
\]
so that $I(U;V) \ge \sup_\theta I_{\mathrm{DV}}(\theta)$, with equality
whenever $T^\star$ lies in the parametric family (up to an additive constant).

To analyze high-dimensional behavior we impose regularity on the critic class.

\begin{assumption}[Bounded Lipschitz critic class]
\label{assump:critic}
Let $\{T_\theta:\mathcal U\times\mathcal V\to\R\}_{\theta\in\Theta}$ be a
parametric family with:
\begin{enumerate}
  \item \emph{Compact parameter set:} $\Theta\subset\R^p$ is contained in an $\ell_2$ ball of
        radius $R<\infty$.
  \item \emph{Lipschitz dependence on parameters:} there exists $L_\Theta>0$
        such that for all $\theta,\theta'\in\Theta$ and all $(u,v)$,
        \[
          |T_\theta(u,v) - T_{\theta'}(u,v)|
          \le L_\Theta \|\theta-\theta'\|_2.
        \]
  \item \emph{Bounded range:} there exists $B<\infty$ such that $|T_\theta(u,v)|\le B$ for all $\theta,u,v$.
\end{enumerate}
\end{assumption}

Assumption~\ref{assump:critic} is satisfied by neural critic families with bounded weights and $1$-Lipschitz non-linearities on bounded inputs, provided a uniform parameter-Lipschitz constant exists. Output clipping gives bounded range only: for $T_\theta(u)=\tanh(\theta u)$ with unbounded $u$ and parameter values near zero, the parameter derivative is not uniformly bounded.
Sub-Gaussian tails of $T_\theta$ alone do not control the tails of $e^{T_\theta}$: if $T$ is Gaussian, $e^T$ is log-normal and is not sub-exponential. The bounded-range condition supplies the needed concentration control.

\subsection{Uniform concentration of the DV functional}

We now quantify how well $\widehat I_{\mathrm{DV}}^{(n)}(\theta)$ concentrates
around $I_{\mathrm{DV}}(\theta)$, uniformly over $\theta\in\Theta$.

\begin{theorem}[Uniform concentration of the DV functional]
\label{thm:dv-uniform-concentration}
Assume~\ref{assump:critic}. Let $\delta\in(0,1)$, $n\ge(L_\Theta R)^{-2}$, and
\[
\Lambda_n:=p\log\bigl(5RL_\Theta\sqrt n\bigr)+\log(4/\delta).
\]
With probability at least $1-\delta$,
\begin{equation}
\label{eq:dv-uniform-bound}
  \sup_{\theta\in\Theta}
  \bigl|
    \widehat I_{\mathrm{DV}}^{(n)}(\theta)
    - I_{\mathrm{DV}}(\theta)
  \bigr|
  \;\le\;
  \frac{2+2e^{2B}}{\sqrt n}+\left(\sqrt2 B+\frac{e^{2B}}{\sqrt2}\right)\sqrt{\frac{\Lambda_n}{n}} .
\end{equation}
\end{theorem}

\begin{proof}[Proof sketch]
We decompose the deviation into two terms:
\[
  \widehat I_{\mathrm{DV}}^{(n)}(\theta) - I_{\mathrm{DV}}(\theta)
  = \bigl(
      \widehat A_n(\theta) - A(\theta)
    \bigr)
    - \bigl(
        \widehat B_n(\theta) - B(\theta)
      \bigr),
\]
where
\[
\begin{aligned}
  \widehat A_n(\theta)
  &:= \frac1n\sum_{i=1}^n T_\theta(U_i,V_i), \quad
  A(\theta) := \E[T_\theta(U,V)],\\
  \widehat B_n(\theta)
  &:= \log\Big(
        \frac1n\sum_{i=1}^n e^{T_\theta(U_i,V'_i)}
      \Big), \quad
  B(\theta) := \log \E[e^{T_\theta(U,V')}].
\end{aligned}
\]
For the linear term, boundedness and Hoeffding's inequality give pointwise concentration at rate $B/\sqrt n$; an $\varepsilon$-net of $\Theta$ with $\log|\mathcal N|\le p\log(5RL_\Theta\sqrt n)$, combined with the parameter-Lipschitz property, makes it uniform.
For the log-partition term we first control
\(
  \sup_{\theta}
  \bigl|
    \frac1n\sum_{i} e^{T_\theta(U_i,V'_i)}
    - \E[e^{T_\theta(U,V')}]
  \bigr|
\)
by the same argument applied to the class $\{e^{T_\theta}\}$, whose members take values in $[e^{-B},e^B]$ and are $e^BL_\Theta$-Lipschitz in $\theta$.
We then transfer concentration from the empirical partition function to its logarithm, using that both the empirical and population partition functions are always at least $e^{-B}$, so $\log$ is $e^B$-Lipschitz on their range.
A union bound over the two terms gives \eqref{eq:dv-uniform-bound}.
A detailed proof is provided in Appendix~\ref{app:dv-concentration}.
\end{proof}

Theorem~\ref{thm:dv-uniform-concentration} yields consistency of the
parametric DV estimator and, when combined with Lemma~\ref{lem:dv-mi}, a
non-asymptotic error bound on the approximated mutual information.

\begin{corollary}[Parametric DV estimator error]
\label{cor:dv-estimator-error}
Assume~\ref{assump:critic} and suppose there exists
$\theta^\star\in\Theta$ such that
$I(U;M) = I_{\mathrm{DV}}(\theta^\star)$
(i.e.\ the optimal critic $T^\star$ lies in the parametric family).
Let
\[
  \hat\theta_n
  \in \arg\max_{\theta\in\Theta}
          \widehat I_{\mathrm{DV}}^{(n)}(\theta)
\]
be any maximizer of the empirical DV functional.
Then on the event of Theorem~\ref{thm:dv-uniform-concentration}, which has probability at least $1-\delta$,
\begin{equation}
\label{eq:dv-error-final}
  \bigl|
    \widehat I_{\mathrm{DV}}^{(n)}(\hat\theta_n)
    - I(U;M)
  \bigr|
  \;\le\;
  \Delta_n:=\frac{2+2e^{2B}}{\sqrt n}+\left(\sqrt2 B+\frac{e^{2B}}{\sqrt2}\right)\sqrt{\frac{\Lambda_n}{n}} .
\end{equation}
\end{corollary}

\begin{proof}
Write $\Delta_n$ for the uniform deviation.
On one side,
$\widehat I(\hat\theta_n)\ge\widehat I(\theta^\star)\ge I_{\mathrm{DV}}(\theta^\star)-\Delta_n=I(U;M)-\Delta_n$.
On the other,
$\widehat I(\hat\theta_n)\le I_{\mathrm{DV}}(\hat\theta_n)+\Delta_n\le I(U;M)+\Delta_n$, since $I_{\mathrm{DV}}(\theta)\le I(U;M)$ for every $\theta$.
\end{proof}

Without realizability let $a_\Theta=I(U;M)-\sup_\Theta I_{\rm DV}(\theta)\ge0$. The same event gives $|\sup_\Theta\widehat I_{\rm DV}-I(U;M)|\le a_\Theta+\Delta_n$ and $\sup_\Theta I_{\rm DV}-I_{\rm DV}(\hat\theta_n)\le 2\Delta_n$. The error bound \eqref{eq:dv-error-final} exhibits the expected
\emph{high-dimensional trade-off}: for a critic class with $p$ free
parameters, the sample complexity required to estimate $I(U;M)$ within
$\varepsilon$ scales as
\[
  n = \tilde O\Big(\frac{p\,e^{4B}}{\varepsilon^2}\Big),
\]
ignoring logarithmic factors.
If the critic is too expressive relative to the available sample size $n$,
the bound becomes vacuous and the estimator can exhibit severe upward bias or
collapse.

\begin{remark}[Critic range and the cost of measuring large information]
\label{rem:critic-range}
The bound exhibits two distinct costs.
Critic capacity enters polynomially, through $p\log n$.
Critic \emph{range} enters exponentially.
Since every bounded critic satisfies $I_{\rm DV}(\theta)\le 2B$, approximating $I(U;V)$ within $\varepsilon$ requires $B\ge (I(U;V)-\varepsilon)/2$. The sufficient sample size of our bound grows exponentially with $B$; this is not a universal lower bound for structured parametric estimators.
This is consistent with the formal limitation that distribution-free, high-confidence lower bounds on mutual information cannot exceed $O(\log n)$ \citep{mcallester-stratos2020}, and with the empirically high variance of DV/MINE estimators \citep{belghazi2018MINE,poole2019variationalMI}.
For symmetric-IB training this argues for small-range critics, bottleneck regimes in which $I(U;M)$ is kept modest, or lower-variance contrastive bounds \citep{oord2018CPC,poole2019variationalMI}, accepting their own bias (InfoNCE, for example, saturates at $\log$ of the batch size).
\end{remark}

\subsection{Gaussian example and critic sufficiency}

We illustrate the foregoing results in a simple Gaussian latent regime, which
captures the behavior of linear encoders in high dimension.

\begin{assumption}[Gaussian latent regime]
\label{assump:gaussian}
Assume:
\begin{enumerate}
  \item $U\in\R^{d_u}$ and $M\in\R^{d_m}$.
  \item $U\sim\mathcal N(0,I_{d_u})$.
  \item Conditioned on $U=u$,
        $M \mid U=u \sim \mathcal N(Wu,\Sigma)$
        for some matrix $W\in\R^{d_m\times d_u}$ and positive-definite
        covariance $\Sigma\in\R^{d_m\times d_m}$.
\end{enumerate}
\end{assumption}

Under Assumption~\ref{assump:gaussian} $(U,M)$ is jointly Gaussian and the
mutual information admits the closed form
\begin{equation}
\label{eq:gaussian-mi}
  I(U;M)
  = \tfrac12 \log\frac{\det(WW^\top+\Sigma)}{\det\Sigma}
  = \tfrac12 \log\det\bigl(I_{d_u} + W^\top \Sigma^{-1} W\bigr),
\end{equation}
the second form by Sylvester's determinant identity.

Consider the bilinear critic family
\begin{equation}
\label{eq:bilinear-critic}
  T_\theta(u,m)
  = a + b^\top m + u^\top C^\top m,
\end{equation}
with parameters $\theta=(a,b,C)$.

\begin{proposition}[Optimal DV critic in the Gaussian regime]
\label{prop:gaussian-critic}
Under Assumption~\ref{assump:gaussian}, the optimal DV critic
\[
T^\star(u,m) = \log\Normal(m;Wu,\Sigma)-\log\Normal(m;0,WW^\top+\Sigma)
\]
is a quadratic polynomial in $(u,m)$.
In particular:
\begin{enumerate}
  \item $T^\star$ lies in the \emph{affine-quadratic} family
        \[
          T^\star(u,m)
          = c_0 + c_1^\top u + c_2^\top m
            + u^\top Q m + u^\top R u + m^\top S m
        \]
        with $c_1=c_2=0$, $Q=W^\top\Sigma^{-1}$, $R=-\tfrac12W^\top\Sigma^{-1}W$, $S=\tfrac12[(WW^\top+\Sigma)^{-1}-\Sigma^{-1}]$, and $c_0=\tfrac12\log\det(WW^\top+\Sigma)-\tfrac12\log\det\Sigma$.
  \item The bilinear family \eqref{eq:bilinear-critic} does not contain $T^\star$ unless $W=0$; if it is augmented to include quadratic terms in $u$ and $m$, then there exists
        $\theta^\star$ in the corresponding parameter set such that
        $T_{\theta^\star} = T^\star$ and hence $I(U;M) = I_{\mathrm{DV}}(\theta^\star)$.
\end{enumerate}
\end{proposition}

\begin{proof}
For jointly Gaussian $(U,M)$, $\mathrm dP_{UM}/\mathrm d(P_U\otimes P_M)(u,m)=p(m\mid u)/p(m)$ with $p(m\mid u)=\Normal(m;Wu,\Sigma)$ and $p(m)=\Normal(m;0,WW^\top+\Sigma)$.
Expanding the two Gaussian log-densities gives the stated coefficients.
The second claim is immediate once $T^\star$ is recognized as a member of the affine-quadratic family.
\end{proof}

Combining Proposition~\ref{prop:gaussian-critic} with
Corollary~\ref{cor:dv-estimator-error} shows that, in the Gaussian regime,
a critic family that contains $T^\star$ is \emph{information-sufficient}:
the only remaining source of error is finite-sample estimation.
There is, however, a tension with Assumption~\ref{assump:critic}.

\begin{remark}[Realizability versus boundedness]
\label{rem:realizability}
$T^\star$ is unbounded on $\R^{d_u+d_m}$, so the affine-quadratic family violates the bounded-range condition.
Clipping at level $B$ makes Theorem~\ref{thm:dv-uniform-concentration} applicable but introduces an approximation error $I(U;M)-\sup_{\|T\|_\infty\le B}I_{\mathrm{DV}}(T)$ that decreases as $B$ grows, while the estimation error \eqref{eq:dv-uniform-bound} increases with $B$.
The Gaussian regime therefore makes the bias--variance trade-off of symmetric-IB estimation explicit: the critic family and clipping level must be matched both to the sample size and to the size of the information being estimated.
\end{remark}

In the context of symmetric IB for memory processes, Assumption~\ref{assump:gaussian}
can be viewed as a local approximation to the encoder behavior around a fixed
trajectory.
The analysis above then clarifies which regimes allow reliable symmetric-IB
estimation (critic capacity and range matched to sample size) and which regimes are
dominated by estimator variance or bias.
A more detailed treatment of non-Gaussian encoders and of contrastive
InfoNCE- and NWJ-type estimators is left to future work.

\section{Topological structure of memory}
\label{sec:topology}

We finally address Problem (O3): how the \emph{topology} of the memory
state, encoded as a graph, controls mixing, entropy dissipation, the path-space entropy production of the memory process, and the concentration of the memory state.

\subsection{Graph-structured memory and linearized dynamics}

Let $G=(V,E)$ be a finite, connected, undirected graph with $|V|=n_m$.
We endow $G$ with the combinatorial Laplacian
\[
  L := D - A_G,
\]
where $A_G$ is the adjacency matrix and $D$ is the diagonal degree matrix.
The eigenvalues of $L$ satisfy
\[
  0 = \lambda_1 < \lambda_2 \le \cdots \le \lambda_{n_m},
\]
with orthonormal eigenvectors $\varphi_k$, $\varphi_1=n_m^{-1/2}\mathbf 1$; $\lambda_2$ is the \emph{algebraic connectivity} of $G$.

Each node $v\in V$ carries a local memory state $M_t(v)\in\R^{d_m}$ at time
$t$, and $M_t := (M_t(v))_{v\in V} \in \R^{d_m n_m}$.
We are interested in \emph{local} update rules of the form
\begin{equation}
\label{eq:local-update}
  M_{t+1}(v)
  = F_\phi\bigl(
      M_t(v),
      \{M_t(u) : u\sim v\},
      O_{t+1}
    \bigr)
    + \xi_{t+1}(v),
\end{equation}
where $u\sim v$ denotes graph neighbors, $O_{t+1}$ is the external
observation at time $t+1$, and $\xi_{t+1}(v)$ is centered noise with
covariance $\Sigma_v$.

To expose the role of topology we study a linearized model obtained by fixing
an observation $o^\star$ and linearizing around a stable equilibrium
$M^\star$ of \eqref{eq:local-update}.
Writing $X_t := M_t - M^\star$ for deviations from equilibrium and stacking
coordinates into a vector in $\R^{d_m n_m}$, we obtain
\begin{equation}
\label{eq:linear-dynamics}
  X_{t+1}
  = A X_t + \Xi_{t+1},
  \qquad
  A := I_{d_m n_m} - \eta (L\otimes I_{d_m}),
\end{equation}
where $\eta>0$ is an effective step size and
$\Xi_{t+1}\sim\mathcal N(0,\Sigma)$ is a Gaussian noise term aggregating the
$\xi_{t+1}(v)$.

\paragraph{The consensus mode.}
Because $\lambda_1=0$, $A$ has eigenvalue exactly $1$ on the consensus direction $\varphi_1\otimes\R^{d_m}$.
Noise injected in that direction accumulates as a random walk, so no stationary law exists on all of $\R^{d_mn_m}$.
We therefore work on the deviation-from-consensus subspace
\[
\Hz:=(\mathbf 1^\perp)\otimes\R^{d_m},
\]
which is invariant under $A$; equivalently, we treat memory modulo a global offset.
For concreteness we assume:

\begin{assumption}[Reversible linear-Gaussian graph-structured memory]
\label{assump:graph-memory}
The linearized memory dynamics obey \eqref{eq:linear-dynamics} on $\Hz$ with:
\begin{enumerate}
  \item $0<\eta\le1/\lambda_{n_m}$;
  \item $\Xi_t$ i.i.d.\ $\mathcal N(0,\Sigma)$, where $\Sigma$ is supported on $\Hz$, positive definite there, and commutes with $L\otimes I_{d_m}$.
\end{enumerate}
\end{assumption}

On $\Hz$ the eigenvalues of $A$ are $\mu_k:=1-\eta\lambda_k\in[0,1)$, $k\ge2$, each repeated $d_m$ times, so $\rho(A|_{\Hz})=1-\eta\lambda_2<1$.
Under Assumption~\ref{assump:graph-memory}, $(X_t)_{t\ge 0}$ is a time-homogeneous linear Gaussian Markov chain on $\Hz$ with a unique stationary distribution $\pi = \mathcal N(0,\Gamma)$, where $\Gamma$ solves the discrete Lyapunov equation
\begin{equation}
\label{eq:lyapunov}
  \Gamma = A \Gamma A^\top + \Sigma
\end{equation}
(Lemma~\ref{lem:stationary-existence} in Appendix~\ref{app:graph-gaussian}).
Stability only requires $\eta<2/\lambda_{n_m}$; the stronger condition $\eta\le1/\lambda_{n_m}$ makes every $\mu_k$ nonnegative and is used for the positivity of the Markov operator below.

\begin{remark}[Grounded alternative]
Equivalently one may keep the full space and add a leak, $A=I-\eta((L+\kappa I)\otimes I_{d_m})$ with $\kappa>0$ (a ``grounded'' Laplacian).
With positive-definite commuting noise on the full space and $0<\eta\le1/(\lambda_{n_m}+\kappa)$, the corresponding mode, gap, and relaxation results hold with $\lambda_k$ replaced by $\lambda_k+\kappa$ and $k$ ranging over $1,\dots,n_m$; the slowest mode is then the consensus mode, relaxing at rate $\eta\kappa$, and $\lambda_2$ governs the slowest \emph{non-uniform} mode.
\end{remark}

\begin{lemma}[Spectral decomposition of the stationary covariance]
\label{lem:gamma-spectrum}
Let $(\lambda_k,\varphi_k)_{k=1}^{n_m}$ be an orthonormal eigenbasis of $L$.
Under Assumption~\ref{assump:graph-memory}, the covariance $\Gamma$ is diagonal in the basis
$\{\psi_{k,j}:2\le k\le n_m,\ 1\le j\le d_m\}$, a joint orthonormal eigenbasis of $L\otimes I_{d_m}$ and $\Sigma$ on $\Hz$, with graph eigenvalues indexed by multiplicity. Within a degenerate eigenspace the vectors need not be pure tensors.
For each graph mode $k\ge2$ and feature index $j$, the variance
$\gamma_{k,j}$ along $\psi_{k,j}$ is
\begin{equation}
\label{eq:gamma-eigs}
  \gamma_{k,j}
  = \frac{\sigma_{k,j}^2}{1 - (1-\eta\lambda_k)^2}
  = \frac{\sigma_{k,j}^2}{\eta\lambda_k(2-\eta\lambda_k)},
\end{equation}
where $\sigma_{k,j}^2$ is the corresponding eigenvalue of $\Sigma$.
\end{lemma}

\begin{proof}
Because $\Sigma$ commutes with $L\otimes I_{d_m}$ and $A$ is a polynomial in
$L\otimes I_{d_m}$, they are simultaneously diagonalizable.
Then $A\psi_{k,j}=\mu_k\psi_{k,j}$ and $\Sigma\psi_{k,j}=\sigma_{k,j}^2\psi_{k,j}$.
Writing $\Gamma\psi_{k,j} = \gamma_{k,j}\psi_{k,j}$ and substituting into
\eqref{eq:lyapunov} gives $\gamma_{k,j}=\mu_k^2\gamma_{k,j}+\sigma_{k,j}^2$, hence \eqref{eq:gamma-eigs}.
The denominator is positive because $0\le\mu_k<1$ for $k\ge2$.
\end{proof}

Lemma~\ref{lem:gamma-spectrum} shows explicitly how the graph spectrum
$(\lambda_k)$ controls the stationary fluctuations of each mode. For equal noise variances, high
eigenvalues (tightly coupled, rapidly relaxing modes) correspond to small
stationary variance, while low-frequency modes carry the largest variance.
With isotropic noise $\Sigma=\sigma^2\Pi_{\Hz}$, the largest stationary variance is
$\|\Gamma\|_{\mathrm{op}}=\sigma^2/(\eta\lambda_2(2-\eta\lambda_2))$, carried by the $\lambda_2$ (Fiedler) mode.

\subsection{Entropy dissipation, Dirichlet forms, and spectral gap}

We now connect the topology of $G$ to relaxation and entropy dissipation.
Let $P$ denote the Markov operator acting on functions $f\in L^2(\pi)$ via
\[
  (Pf)(x) := \E[f(X_{t+1}) \mid X_t=x].
\]
Since $A$ is symmetric and commutes with $\Gamma$, we have $A\Gamma=\Gamma A^\top$.
The stationary pair $(X_t,X_{t+1})$, with covariance $\left(\begin{smallmatrix}\Gamma&\Gamma A^\top\\A\Gamma&\Gamma\end{smallmatrix}\right)$, therefore has an exchangeable law: the chain satisfies detailed balance with respect to $\pi$, and $P$ is self-adjoint on $L^2(\pi)$.

\begin{definition}[Spectral gap and Dirichlet form]
The \emph{spectral gap} of the self-adjoint operator $P$ is
\[
  \gamma(P)
  := 1 - \sup\bigl(\mathrm{spec}(P)\setminus\{1\}\bigr).
\]
The associated Dirichlet form is
\[
  \mathcal E(f,f)
  := \langle f, (I-P) f\rangle_{L^2(\pi)},
  \qquad f\in L^2(\pi).
\]
\end{definition}

By the spectral theorem we have the Poincar\'e inequality
\begin{equation}
\label{eq:poincare}
  \mathrm{Var}_\pi(f)
  \le \frac{1}{\gamma(P)} \mathcal E(f,f),
  \qquad f\in L^2(\pi),
\end{equation}
where $\mathrm{Var}_\pi(f)$ denotes the variance of $f$ under $\pi$.
For the Gaussian graph chain, the spectral gap can be expressed exactly in terms of the graph Laplacian.

\begin{lemma}[Spectral gap of the graph Ornstein--Uhlenbeck chain]
\label{lem:spectral-gap}
Under Assumption~\ref{assump:graph-memory}, the spectrum of $P$ on $L^2(\pi)$ is
\[
\overline{\Bigl\{\textstyle\prod_{k\ge2,\,j}\mu_k^{a_{k,j}}\ :\ a_{k,j}\in\mathbb N_0\Bigr\}},
\]
$P$ is positive, and
\begin{equation}
\label{eq:gamma-exact}
  \gamma(P)=1-\mu_2=\eta\lambda_2 .
\end{equation}
\end{lemma}

\begin{proof}
In whitened mode coordinates $z_{k,j}=\langle\psi_{k,j},X\rangle/\sqrt{\gamma_{k,j}}$, the chain factorizes into independent scalar AR(1) chains
\[
z_{k,j}'=\mu_kz_{k,j}+\sqrt{1-\mu_k^2}\,\xi_{k,j},\qquad\xi_{k,j}\sim\Normal(0,1),
\]
each stationary for $\Normal(0,1)$.
For such a chain the Hermite polynomials $H_a$ are eigenfunctions with eigenvalues $\mu_k^a$ (Mehler's formula; \citealp{bakry-gentil-ledoux2014}), and tensor products of Hermite polynomials form an orthogonal basis of $L^2(\pi)$.
Hence the spectrum is as stated; since every $\mu_k\in[0,1)$, all eigenvalues are nonnegative and the largest eigenvalue below $1$ is $\max_k\mu_k=\mu_2=1-\eta\lambda_2$.
\end{proof}

The gap is linear in the algebraic connectivity, with no step-size correction, once $\eta\le1/\lambda_{n_m}$.
The squared-eigenvalue expression $1-\max_{k\ge2}(1-\eta\lambda_k)^2$ is not the spectral gap of $P$.

We next introduce a notion of \emph{entropy dissipation} with respect to the
stationary measure $\pi$.

\begin{definition}[Relative entropy and entropy dissipation]
For a probability measure $\mu$ absolutely continuous with respect to $\pi$,
write
\[
  \Ent(\mu\Vert\pi)
  := \KL(\mu\Vert\pi)
  = \int \log\Big(\frac{\mathrm d\mu}{\mathrm d\pi}\Big)\,\mathrm d\mu.
\]
Let $\mu_t$ denote the law of $X_t$ under some initial distribution
$\mu_0\ll\pi$, and write $\Ent_t:=\Ent(\mu_t\Vert\pi)$.
The \emph{entropy dissipation} at time $t$ is
\begin{equation}
\label{eq:entropy-dissipation}
  \ED_t
  := \Ent_t - \Ent_{t+1}
  \;\ge 0,
\end{equation}
nonnegative by the data-processing inequality, since $\mu_{t+1}=\mu_tP$ and $\pi=\pi P$.
\end{definition}

By Proposition~\ref{prop:reversible-ep}, for this reversible undriven chain the per-step path-space entropy production equals $\ED_t$.
To obtain exact, topology-dependent rates we work in the \emph{mean-shift regime}
\[
\mu_t=\Normal(m_t,\Gamma),\qquad m_t\in\Hz,
\]
in which deviations from equilibrium are carried by the mean while second-order fluctuations are already equilibrated.
This is a natural regime for the linearized dynamics (for instance, after a localized perturbation of an equilibrated memory), and it is invariant: $\mu_{t+1}=\Normal(Am_t,A\Gamma A^\top+\Sigma)=\Normal(Am_t,\Gamma)$.

\begin{theorem}[Topology--entropy dissipation trade-off]
\label{thm:topology-entropy}
Under Assumption~\ref{assump:graph-memory}, in the mean-shift regime, for all $t\ge0$,
\begin{equation}
\label{eq:ed-bounds}
  \eta\lambda_2(2-\eta\lambda_2)\,\Ent_t
  \;\le\;
  \ED_t
  \;\le\;
  \eta\lambda_{n_m}(2-\eta\lambda_{n_m})\,\Ent_t,
\end{equation}
and both bounds are attained, by $m_t$ in the $\lambda_2$- and $\lambda_{n_m}$-eigenspaces respectively.
Consequently
\begin{equation}
\label{eq:ent-decay}
(1-\eta\lambda_{n_m})^{2t}\,\Ent_0\ \le\ \Ent_t\ \le\ (1-\eta\lambda_2)^{2t}\,\Ent_0 .
\end{equation}
In the small-step regime, $\eta\lambda_{n_m}\ll1$, this reads $2\eta\lambda_2\Ent_t\lesssim\ED_t\lesssim2\eta\lambda_{n_m}\Ent_t$.
\end{theorem}

\begin{proof}
Write $\tilde m_{k,j}:=\langle\psi_{k,j},m_t\rangle$.
For Gaussians with a common covariance, $\Ent_t=\tfrac12m_t^\top\Gamma^{-1}m_t=\tfrac12\sum_{k\ge2,j}\gamma_{k,j}^{-1}\tilde m_{k,j}^2$, and since $m_{t+1}=Am_t$, $\Ent_{t+1}=\tfrac12\sum_{k,j}\mu_k^2\gamma_{k,j}^{-1}\tilde m_{k,j}^2$.
Hence
\[
\ED_t=\tfrac12\sum_{k\ge2,j}(1-\mu_k^2)\,\gamma_{k,j}^{-1}\,\tilde m_{k,j}^2 .
\]
The factor $1-\mu_k^2=\eta\lambda_k(2-\eta\lambda_k)$ is increasing in $\lambda_k$ on $[0,1/\eta]$, so it lies between its values at $\lambda_2$ and $\lambda_{n_m}$, which gives \eqref{eq:ed-bounds}; equality holds when $m_t$ is supported on a single extreme eigenspace.
Iterating $\Ent_{t+1}=\Ent_t-\ED_t$ gives \eqref{eq:ent-decay}.
\end{proof}

Theorem~\ref{thm:topology-entropy} makes the topology--entropy link precise:
for fixed noise level and step size, the rate at which the memory process
dissipates relative entropy toward equilibrium is sandwiched between
factors set by the smallest and largest non-zero eigenvalues of the
graph Laplacian.
Highly connected graphs (large $\lambda_2$) enforce rapid entropy dissipation,
whereas sparse or tree-like graphs (small $\lambda_2$) can sustain
long-lived, low-dissipation modes.

\begin{corollary}[Topology bounds on path-space entropy production]
\label{cor:topology-ep}
Under the assumptions of Theorem~\ref{thm:topology-entropy}, with $X_0\sim\Normal(m_0,\Gamma)$ and $\Ent_0=\tfrac12m_0^\top\Gamma^{-1}m_0$,
\begin{equation}
\label{eq:topology-ep}
  \bigl(1-(1-\eta\lambda_2)^{2T}\bigr)\,\Ent_0
  \ \le\ \Delta S_T\ \le\
  \bigl(1-(1-\eta\lambda_{n_m})^{2T}\bigr)\,\Ent_0 .
\end{equation}
\end{corollary}

\begin{proof}
The chain is undriven and reversible, so Proposition~\ref{prop:reversible-ep} gives $\Delta S_T=\Ent_0-\Ent_T$; apply \eqref{eq:ent-decay}.
\end{proof}

\begin{remark}[Connection to path-space entropy production]
In the driven setting of Section~\ref{sec:entropy-stability}, the memory
process is subjected to a time-varying observation stream.
For undriven reversible memories, Corollary~\ref{cor:topology-ep} shows that topology controls exactly how fast the excess entropy of an out-of-equilibrium memory state is released: a large algebraic connectivity forces near-complete release within $T\approx(\eta\lambda_2)^{-1}$ steps.
For slowly driven dynamics the memory tracks a sequence of quasi-stationary laws, and each observation that displaces the memory from its current quasi-equilibrium contributes an excess term of this form, with per-step rate controlled by the same spectral factors.
Making the slow-driving statement quantitative requires an adiabatic expansion that we do not carry out.
In exact equilibrium, $\Delta S_T=0$ regardless of topology; stationary entropy production requires non-reversible updates, treated next.
\end{remark}

\begin{proposition}[Gaussian entropy contraction beyond the mean-shift regime]
\label{prop:gaussian-sdpi}
Under Assumption~\ref{assump:graph-memory}, set $a=1-\eta\lambda_2$. For every law $\nu$ on $\Hz$ with $\KL(\nu\Vert\pi)<\infty$,
\[
\KL(\nu P\Vert\pi)\le a^2\KL(\nu\Vert\pi).
\]
The coefficient is optimal: equality holds for $\nu=\Normal(m,\Gamma)$ with $m$ in the slowest eigenspace. Thus $\ED_t\ge(1-a^2)\Ent_t$ and $\Delta S_T\ge(1-a^{2T})\Ent_0$ for the undriven reversible chain. This is a standard Gaussian logarithmic Sobolev/strong data-processing consequence, not a novel general contraction theorem.
\end{proposition}
\begin{proof}
Whiten the stationary covariance in the joint eigenbasis of Lemma~\ref{lem:gamma-spectrum}. The stationary law is now $\gamma=\Normal(0,I)$ and the update is $Z'=MZ+(I-M^2)^{1/2}\xi$, with $M=\operatorname{diag}(\mu_i)$, $0\le\mu_i\le a<1$. If $a=0$, one step samples $\gamma$ independently and the result is immediate. Otherwise factor the channel into the isotropic Ornstein--Uhlenbeck transition $Z_1=aZ+(1-a^2)^{1/2}\xi_1$ and the $\gamma$-invariant Gaussian channel $Z'=CZ_1+(I-CC^\top)^{1/2}\xi_2$, where $C=M/a$ and the independent noises are standard Gaussian. Its combined covariance is $(1-a^2)CC^\top+I-CC^\top=I-M^2$ and combined drift $aC=M$. The Gaussian logarithmic Sobolev inequality gives $\operatorname{Ent}_\gamma(f)\le\frac12 I_\gamma(f)$; along the OU semigroup, $\frac{d}{dt}\operatorname{Ent}_\gamma(f_t)=-I_\gamma(f_t)$, hence at time $t=-\log a$ relative entropy contracts by $a^2$ \citep{bakry-gentil-ledoux2014,ledoux2001}. The inequality extends to finite-relative-entropy densities by regularization and lower semicontinuity. The second channel preserves $\gamma$, so data processing completes the proof. Equality follows directly from the KL formula for equal-covariance mean shifts. Iterate the bound and use Proposition~\ref{prop:reversible-ep}.
\end{proof}
\begin{remark}[The upper dissipation bound remains restricted]
If a scalar whitened mode has $0<\mu<1$ and starts at $\Normal(0,v)$ with $v\downarrow0$, its initial relative entropy is $(v-1-\log v)/2\to\infty$ while its next variance $\mu^2v+1-\mu^2$ has a finite positive limit. Therefore $\ED/\Ent\to1$, contradicting an unrestricted upper bound $(1-\mu^2)\Ent$. The two-sided sandwich of Theorem~\ref{thm:topology-entropy} is a mean-shift result.
\end{remark}

\subsection{Non-reversible memories and housekeeping entropy production}
\label{subsec:housekeeping}

Non-reversibility enters when the update has an antisymmetric component, for instance a circulation term along graph edges, or when the noise covariance fails to commute with the drift.
Appendix~\ref{app:graph-gaussian} gives an exact formula for the stationary per-step entropy production $\sigma_{\mathrm{ss}}$ of any stable linear-Gaussian memory (Proposition~\ref{prop:stationary-ep}).
For a small antisymmetric perturbation of the graph dynamics it yields the following leading-order law.

\begin{proposition}[Mode-weighted housekeeping EP]
\label{prop:housekeeping-quadratic}
Under Assumption~\ref{assump:graph-memory} with $d_m=1$, $n_m\ge3$, and isotropic noise $\Sigma=\sigma^2\Pi_{\Hz}$, let $A_\varepsilon=A+\varepsilon K$, where $K$ is antisymmetric and maps $\Hz$ to itself, with entries $K_{ij}=\langle\varphi_i,K\varphi_j\rangle$ in the Laplacian eigenbasis ($i,j\ge2$).
Then, as $\varepsilon\to0$,
\begin{equation}
\label{eq:housekeeping-quadratic}
\sigma_{\mathrm{ss}}(\varepsilon)=2\varepsilon^2\sum_{i\ne j}\frac{K_{ij}^2}{1-\mu_i\mu_j}+O(\varepsilon^3),
\qquad \mu_i=1-\eta\lambda_i,
\end{equation}
independently of $\sigma^2$.
Define $c_K=2\sum_{i\ne j}K_{ij}^2/(1-\mu_i\mu_j)$ so that $\sigma_{\rm ss}(\varepsilon)=\varepsilon^2 c_K+O(\varepsilon^3)$. Then the quadratic coefficient satisfies
\begin{equation}
\label{eq:housekeeping-bounds}
\frac{2\|K\|_F^2}{1-\mu_{n_m-1}\mu_{n_m}}
\ \le\ c_K\ \le\
\frac{2\|K\|_F^2}{1-\mu_2\mu_3},
\end{equation}
and for small $\eta$, $1-\mu_i\mu_j\approx\eta(\lambda_i+\lambda_j)$.
\end{proposition}

The proof is in Appendix~\ref{app:graph-gaussian}; we verified \eqref{eq:housekeeping-quadratic} numerically against the exact formula.
The weights $1/(1-\mu_i\mu_j)\approx1/(\eta(\lambda_i+\lambda_j))$ are largest for pairs of \emph{slow} modes.
For a fixed Frobenius norm, circulation concentrated on slow mode pairs has larger leading-order cost than circulation concentrated on fast pairs. Across graph families one must also control the step size and the modal orientation of $K$; sparsity or $\lambda_2$ alone does not order housekeeping EP.

\subsection{Hierarchical, grid and fractal topologies}

If the linearized coupling between memory slots is nearest-neighbor along a linear order, the memory topology is a simple path graph on $n_m$ sites (Appendix~\ref{app:path-graph}). In \SymMem{} the slot coupling is produced by attention over slots and is generally dense, so its linearization is closer to a weighted complete graph; the path graph is the natural model for recursions over token positions (Section~\ref{sec:symmem-bridge}).
More expressive memory topologies arise by choosing $G$ from different graph
families.
Because the spectral gap equals $\eta\lambda_2$ (Lemma~\ref{lem:spectral-gap}), standard spectral estimates \citep{chung1997spectral,masuda2017random} translate directly into relaxation times $\tau_{\mathrm{rel}}\approx(\eta\lambda_2)^{-1}$:

\begin{itemize}
  \item \textbf{Path and cycle graphs.}
        Here $\lambda_2(G) = \Theta(n_m^{-2})$ and the diameter scales as
        $\Theta(n_m)$.
        Relaxation is slow and long-range correlations persist;
        memory behaves like a one-dimensional diffusive channel.
  \item \textbf{Grid and lattice graphs.}
        In $d$-dimensional grids, $\lambda_2(G)=\Theta(n_m^{-2/d})$ while the
        diameter scales as $\Theta(n_m^{1/d})$.
        Mixing and entropy dissipation are faster than in the path case but
        still polynomial in system size.
  \item \textbf{Tree and hierarchical graphs.}
        Balanced trees of bounded branching have $\lambda_2=\Theta(n_m^{-1})$ and logarithmic diameter: they
        support efficient local aggregation but slow global mixing.
        The slowest modes are associated with transitions across high-level branches.
  \item \textbf{Expanders and small-world graphs.}
        Expander families have $\lambda_2(G)$ bounded away from zero
        as $n_m\to\infty$, leading to rapid mixing and fast release of excess entropy.
        They support fast global reconfiguration of memory, and by Proposition~\ref{prop:housekeeping-quadratic} they also give lower weights to matched faster mode pairs.
  \item \textbf{Fractal and self-similar graphs.}
        Graphs arising from fractal constructions (e.g.\ Sierpinski-gasket approximants)
        exhibit non-integer \emph{spectral dimension} $d_s$; the integrated density of
        states of $L$ near zero scales as $\lambda^{d_s/2}$, with $d_s\in(1,2)$ for the gasket.
        In such cases relaxation and dissipation rates exhibit anomalous
        scaling intermediate between the path and grid regimes.
        A possible connection to quantum-fractal tensor networks is speculative and is developed separately in \citealp{candler-qftn2025}.
\end{itemize}

In all cases, the Laplacian spectrum of $G$ supplies a concise \emph{entropy
geometry} for memory: it determines the stationary variance of each mode
(Lemma~\ref{lem:gamma-spectrum}), the spectral gap (Lemma~\ref{lem:spectral-gap}), the rate at which nonequilibrium
perturbations relax and release entropy (Theorem~\ref{thm:topology-entropy} and Corollary~\ref{cor:topology-ep}), and the housekeeping cost of circulation (Proposition~\ref{prop:housekeeping-quadratic}).

\subsection{Design implications for \SymMem{} architectures}

The graph-structured analysis suggests several concrete design knobs for
time-symmetric memory modules.
These are heuristic consequences of the linear-Gaussian theory, not theorems about nonlinear architectures.

\begin{enumerate}
  \item \textbf{Topology as a bias.}
        Choosing $G$ and $\eta$ fixes the spectrum $\{1-\eta\lambda_k\}$ of memory relaxation rates, and hence a prior on how perturbations are absorbed and how excess entropy is released across memory modes.
        Sparse, low-$\lambda_2$ topologies favor long-lived, slowly relaxing memories but can increase the leading-order cost of circulation coupled to their slow modes;
        dense, high-$\lambda_2$ graphs favor fast reconfiguration.
  \item \textbf{Multi-scale memory.}
        Hierarchical or fractal graphs can be used to embed multi-scale
        memory states, with coarse modes corresponding to low $\lambda_k$ and
        fine modes to high $\lambda_k$.
        The relaxation spectrum then mirrors the intended temporal
        persistence of each scale.
  \item \textbf{Coupling to symmetric IB.}
        In the symmetric IB objective of Section~\ref{sec:symmetric-ib},
        the effective capacity of $M_\tau$ is shaped not only by the
        encoder and critic class but also by the topology-induced spectrum of
        $L$.
        With isotropic noise, high-frequency modes (large $\lambda_k$) have small stationary variance. How this affects information capacity depends on the signal and noise allocation of the encoder; stationary variance alone does not determine mutual information.
        Making this quantitative requires a joint encoder/topology model.
\end{enumerate}

These observations point toward a principled program for designing
graph-structured \SymMem{} architectures: choose a topology $G$ and step size
$\eta$ to realize a desired relaxation and dissipation profile (via
$\lambda_2(G)$ and $\lambda_{n_m}(G)$), budget any intended non-reversible circulation using Proposition~\ref{prop:housekeeping-quadratic}, and couple this to a symmetric IB
objective whose critic capacity and range are matched to the resulting spectrum and sample size.
A full exploration of this design space is left to future work.

\section{From SymMem to the Markov memory model}
\label{sec:symmem-bridge}

Sections~\ref{sec:setup}--\ref{sec:topology} treat memory as an abstract driven Markov chain.
This section connects that model to the concrete components of the \SymMem{} architecture \citep{candler-symmem2025,candler-symmem2026}:
(i) a residual memory update with additive Gaussian noise;
(ii) a Jacobian regularizer that promotes invertibility of the update;
(iii) a symmetric exponential positional kernel $w_\alpha(t;\tau)=e^{-\alpha|t-\tau|}$ used in attention and in summary embeddings; and
(iv) a symmetric information-bottleneck training objective.
For each component we identify the mathematical object it corresponds to here and state what it does and does not control.
The analysis is exact for the residual Gaussian update and is linearized where stated; the full nonlinear architecture remains outside its scope.

\subsection{The SymMem memory update as a Markov kernel}

The \SymMem{} memory state is a matrix of $n_m$ memory slots, which we flatten to a vector $M_t\in\R^d$, $d=n_md_m$.
The update reads the new interaction event through an encoder $e_{t+1}=\psi(O_{t+1})$ and applies a residual step with Gaussian noise,
\begin{equation}
\label{eq:symmem-update}
M_{t+1}=M_t+G_\phi(M_t,e_{t+1})+\sigma\,\epsilon_{t+1},\qquad \epsilon_{t+1}\sim\Normal(0,I_d),
\end{equation}
where $G_\phi$ is implemented by attention and feed-forward layers over memory slots and $\sigma=\sigma_{\mathrm{mem}}>0$.
This is a driven Markov chain in the sense of Section~\ref{sec:setup}, with kernel density
\begin{equation}
k_\phi(m'\mid m,o)=\Normal\bigl(m';\,m+G_\phi(m,\psi(o)),\,\sigma^2I_d\bigr).
\end{equation}
The density is everywhere positive, so the support condition of Assumption~\ref{assump:kernel}(2) holds automatically, and Lemma~\ref{lem:path-ratio} applies.

\begin{proposition}[Entropy production of residual Gaussian updates]
\label{prop:symmem-medium}
For the kernel above, with $e=\psi(o)$ and $\Delta:=m'-m$,
\begin{equation}
\label{eq:symmem-medium}
\log\frac{k_\phi(m'\mid m,o)}{k_\phi(m\mid m',o)}
=\frac{1}{\sigma^2}\,\Delta\cdot\bigl(G_\phi(m,e)+G_\phi(m',e)\bigr)
-\frac{1}{2\sigma^2}\Bigl(\|G_\phi(m,e)\|^2-\|G_\phi(m',e)\|^2\Bigr).
\end{equation}
Consequently, for stationary dynamics under a fixed encoded observation $e$ with finite second moments of $M$ and $G_\phi(M,e)$ and integrable stationary log density,
\begin{equation}
\label{eq:symmem-stationary-ep}
\sigma_{\mathrm{ss}}=\frac{1}{\sigma^2}\,\E_\pi\Bigl[(M_{t+1}-M_t)\cdot\bigl(G_\phi(M_t,e)+G_\phi(M_{t+1},e)\bigr)\Bigr].
\end{equation}
\end{proposition}

\begin{proof}
$\log k_\phi(m'\mid m,o)-\log k_\phi(m\mid m',o)=-\frac{1}{2\sigma^2}\bigl(\|\Delta-G(m)\|^2-\|\Delta+G(m')\|^2\bigr)$, and expanding the squares gives \eqref{eq:symmem-medium}.
Assuming $\E_\pi\|M\|^2+\E_\pi\|G(M)\|^2<\infty$ and integrability of the stationary log density, in stationarity the system term in Proposition~\ref{prop:per-step} vanishes, and $\E\|G(M_t)\|^2=\E\|G(M_{t+1})\|^2$ because $M_t$ and $M_{t+1}$ have the same law.
\end{proof}

Formula \eqref{eq:symmem-stationary-ep} is a trapezoidal (Stratonovich-type) discretization of the work done by the update drift, measured in units of the noise variance.
For the linear drift $G(m)=(A-I)m$ it reproduces Proposition~\ref{prop:stationary-ep}; numerically, a Monte Carlo average of \eqref{eq:symmem-stationary-ep} over $4\times10^5$ transitions agreed with the exact value to within $0.5\%$.

\begin{remark}[Estimating entropy production for SymMem]
\label{rem:symmem-estimation}
Because the update network $G_\phi$ is available, the medium term \eqref{eq:symmem-medium} can be evaluated exactly on every sampled transition.
For a stationary ergodic chain and an integrable transition observable, stationary entropy production can therefore be estimated consistently without marginal density estimation, by averaging \eqref{eq:symmem-stationary-ep} along trajectories.
Outside stationarity, the system term $h(p_T)-h(p_0)$ must be accounted for separately when those entropies are finite. The stationary estimator can have high variance; numerical agreement in one example does not bound its error generally.
By contrast, any estimator that builds the reverse kernel by Bayes' rule from the forward kernel and its own marginals is identically zero in expectation (Remark~\ref{rem:bayes-reversal}).
The same holds for its coarse-grained versions: a detailed-balance violation score that compares $\hat\pi(j)\hat K(j'\mid j)$ with a Bayes-reversed $\hat\pi(j')\hat K^{\mathrm{rev}}(j\mid j')$ computed from the same transition counts vanishes for every data set.
The correct coarse-grained score compares forward transition counts in the two directions, $\sum_{j,j'}|N_{j\to j'}-N_{j'\to j}|/N$.
\end{remark}

\subsection{Linearization: reversibility is symmetry of the update Jacobian}

Linearize \eqref{eq:symmem-update} around a stationary point under a fixed observation, so that $X_{t+1}=AX_t+\sigma\epsilon_{t+1}$ with $A=I+\nabla_mG_\phi$, the Jacobian of the residual map.

\begin{lemma}[Isotropic reversibility criterion]
\label{lem:iso-reversible}
Let $X_{t+1}=AX_t+\Xi_{t+1}$ with $\Xi_{t+1}\sim\Normal(0,\sigma^2I)$ and $\rho(A)<1$.
Then the chain is reversible with respect to its stationary law if and only if $A$ is symmetric.
\end{lemma}

\begin{proof}
If $A=A^\top$, then $\Gamma=\sigma^2(I-A^2)^{-1}$ solves the Lyapunov equation and commutes with $A$, so $A\Gamma=\Gamma A^\top$.
Conversely, suppose $A\Gamma=\Gamma A^\top$ (Proposition~\ref{prop:stationary-ep}).
Then $S:=\Gamma^{-1/2}A\Gamma^{1/2}$ is symmetric, since $\Gamma^{-1/2}(A\Gamma)\Gamma^{-1/2}=S$ and $A\Gamma$ is symmetric.
Conjugating the Lyapunov equation $\Gamma-A\Gamma A^\top=\sigma^2I$ by $\Gamma^{-1/2}$ gives $I-SS^\top=\sigma^2\Gamma^{-1}$, i.e.\ $\Gamma^{-1}=(I-S^2)/\sigma^2$.
So $\Gamma$ is a function of $S$ and commutes with it, and $A=\Gamma^{1/2}S\Gamma^{-1/2}=S$ is symmetric.
\end{proof}

\begin{proposition}[Entropy production is controlled by the antisymmetric Jacobian]
\label{prop:antisym-jacobian}
In the setting of Lemma~\ref{lem:iso-reversible}, write $A=A_s+A_a$ with $A_s$ symmetric, $\rho(A_s)<1$, and $A_a$ antisymmetric.
To leading order in $A_a$,
\begin{equation}
\label{eq:antisym-ep}
\sigma_{\mathrm{ss}}=2\sum_{i\neq j}\frac{(A_a)_{ij}^2}{1-\mu_i\mu_j}+O(\|A_a\|_F^3),
\end{equation}
in an orthonormal eigenbasis of $A_s$ with eigenvalues $\mu_i$.
Consequently
\begin{equation}
\label{eq:antisym-bounds}
\|A_a\|_F^2\ \le\ 2\sum_{i\ne j}\frac{(A_a)_{ij}^2}{1-\mu_i\mu_j}\ \le\ \frac{2\,\|A_a\|_F^2}{1-\rho(A_s)^2}.
\end{equation}
\end{proposition}

\begin{proof}
An orthogonal change of basis preserves isotropic noise, antisymmetry, and the Frobenius norm.
In the eigenbasis of $A_s$, the proof of Proposition~\ref{prop:housekeeping-quadratic} (Appendix~\ref{app:graph-gaussian}) applies verbatim: it uses only that the unperturbed matrix is diagonal with $|\mu_i|<1$ and that the noise is isotropic.
The bounds follow from $1-\rho(A_s)^2\le1-\mu_i\mu_j\le1+\rho(A_s)^2\le2$.
\end{proof}

For the tested perturbations of a random symmetric $A_s$ with $\rho=0.7$ and antisymmetric perturbations of strength $0.02$--$0.1$, the exact stationary entropy production lay within the numerical interval obtained by using the two outer expressions in \eqref{eq:antisym-bounds}; this is not a finite-perturbation guarantee. For $A=0.5I+b\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$, exact EP is $4b^2/(0.75-b^2)$ while the leading-order upper expression is $4b^2/0.75$. Their ratio diverges as $b\uparrow\sqrt{0.75}$.

\paragraph{Consequences for SymMem's regularizers.}
\SymMem{} penalizes $R_{\mathrm{Jac}}=\E\|\nabla_mG_\phi\|_F^2$.
This penalty is the sum of the squared Frobenius norms of the symmetric and antisymmetric parts of the residual Jacobian; it also penalizes skew symmetry, but not preferentially.
It penalizes both parts of $\nabla_mG_\phi$ without selectively targeting skew symmetry. For a continuously differentiable residual map, a pointwise operator norm $\|\nabla_mG_\phi\|_2<1$ implies a local diffeomorphism; a global Lipschitz constant below one on $\R^d$ implies global invertibility of $I+G_\phi$ by the contraction mapping theorem applied to $x=y-G_\phi(x)$. Forward contraction requires a separate uniform bound $\|I+\nabla_mG_\phi\|_2\le c<1$ on a convex domain; for $G(x)=0.1x$, $I+G$ expands by $1.1$. An average Frobenius penalty alone establishes neither uniform bound.
The two notions are distinct: a rotation is perfectly invertible and is the canonical circulating, non-reversible update.
By Proposition~\ref{prop:antisym-jacobian}, the quantity that controls stationary entropy production to leading order is the antisymmetric part of the Jacobian.
A regularizer aimed at time symmetry is therefore
\begin{equation}
\label{eq:r-rev}
R_{\mathrm{rev}}:=\E\Bigl\|\tfrac12\bigl(J-J^\top\bigr)\Bigr\|_F^2,\qquad J=I+\nabla_mG_\phi,
\end{equation}
which can be estimated with Hutchinson-type probes as $\E_z\|\tfrac12(Jz-J^\top z)\|^2$ over Rademacher vectors $z$, using one Jacobian--vector and one vector--Jacobian product per probe.
Equation~\eqref{eq:antisym-bounds} controls only the leading-order quadratic term for a frozen, isotropic, linear model. The penalty is a local surrogate, not a global nonlinear certificate. For symmetric $A=\operatorname{diag}(0.8,0.5)$ and $Q=\left(\begin{smallmatrix}1&0.6\\0.6&1\end{smallmatrix}\right)$, the unwhitened skew penalty vanishes while stationary EP is $0.084375$. For the scalar nonlinear transition $Y=0.5\tanh X+\xi$ with unit Gaussian noise, the skew Jacobian is identically zero but the log-ratio around the cycle $0\to1\to2\to0$ is approximately $0.27958$, inconsistent with detailed balance. The following proposition gives an exact linear-model substitute.

\begin{proposition}[Exact stationary EP resolvent and norm bounds]
\label{prop:ep-resolvent}
For a stationary linear Gaussian chain $X'=AX+\xi$, with independent $\xi\sim\Normal(0,Q)$, $Q\succ0$, and $\rho(A)<1$, write $B=Q^{-1/2}AQ^{1/2}$, $K=(B-B^\top)/2$, and $\mathcal L_B(Z)=BZB^\top$. Then
\[
 \sigma_{\rm ss}=2\langle K,(I-\mathcal L_B)^{-1}K\rangle_F.
\]
In particular the chain is reversible iff $B=B^\top$, equivalently $AQ=QA^\top$. If $s=\|B\|_2<1$, then
\begin{equation}\label{eq:ep-norm-bound}
\frac{2\|K\|_F^2}{1+s^2}\le\sigma_{\rm ss}\le\frac{2\|K\|_F^2}{1-s^2}.
\end{equation}
\end{proposition}
\begin{proof}
KL is invariant under the invertible transformation $X\mapsto Q^{-1/2}X$, applied to both coordinates of the stationary pair. Work therefore with drift $B$ and identity noise. If $\Gamma=B\Gamma B^\top+I$, put $D=B\Gamma-\Gamma B^\top$. Substitution yields $D=BDB^\top+B-B^\top$. Since $\rho(\mathcal L_B)=\rho(B)^2<1$ (the vectorized operator is $B\otimes B$), the solution is $D=2(I-\mathcal L_B)^{-1}K$. By Proposition~\ref{prop:stationary-ep}, $\sigma_{\rm ss}=-\tr(BD)=\langle K,D\rangle_F$. Reversibility follows from $D=0$ iff $K=0$.
For the bound set $L=\mathcal L_B$, $r=s^2<1$, and $z=(I-L)^{-1}K$. Then $\|L\|_{F\to F}\le r$ and $\|(I-L)^{-1}\|\le(1-r)^{-1}$ by the Neumann series. Cauchy--Schwarz gives the upper bound. For the lower bound observe
\[
(1+r)\langle z-Lz,z\rangle_F-\|z-Lz\|_F^2
=r\|z\|_F^2+(1-r)\langle Lz,z\rangle_F-\|Lz\|_F^2\ge0,
\]
by $\|Lz\|_F\le r\|z\|_F$ and Cauchy--Schwarz. Since $K=z-Lz$, this proves the lower bound without assuming that the resolvent is self-adjoint. The upper bound is attained, for example, by $B=aI+bJ$ in two dimensions with $J^\top=-J$, $J^2=-I$, and $a^2+b^2<1$; then $L(K)=s^2K$. No universal optimality of the lower constant is claimed for the structured pair $(B,K)$.
\end{proof}

The resolvent identity is a direct discrete Lyapunov/Sylvester calculation; the norm estimate is an elementary Hilbert-space bound. We use them as memory-specific measurement/design tools, without claiming priority for the underlying linear algebra. Spectral radius below one suffices for stationarity, but cannot replace the spectral norm in \eqref{eq:ep-norm-bound} for non-normal matrices. The noise-whitened formulation suggests a prospective regularizer $2\|\operatorname{skew}(B)\|_F^2/(1-\|B\|_2^2)$ in a constrained linear regime with $\|B\|_2\le1-\delta$, $\delta>0$. It is not a certificate for a nonlinear attention update, nonstationary drive, or semantic validity.

\paragraph{Linear test regimes.}
An orthogonal update is not a stationary reversible noisy chain: its eigenvalues have modulus one and positive definite additive noise prevents a stationary law. An invertible rotation may circulate probability. For stable linear isotropic Gaussian updates statistical reversibility is precisely symmetry of the update matrix.

\subsection{Observation driving: entropy production as lag behind the evidence}

During deployment the encoded observation changes from step to step.
The following proposition generalizes Proposition~\ref{prop:reversible-ep} to this driven case.

\begin{proposition}[Driven memories with reversible kernels]
\label{prop:driven-reversible}
Suppose that for each $o$, the kernel $k_\phi(\cdot\mid\cdot,o)$ satisfies detailed balance with respect to a probability density $\pi_o>0$. Assume $\KL(p_t\Vert\pi_{o_{t+1}})<\infty$ for each step considered.
Then the per-step entropy production of Proposition~\ref{prop:per-step} is
\begin{equation}
\label{eq:driven-ep}
\sigma_t=\KL\bigl(p_t\Vert\pi_{o_{t+1}}\bigr)-\KL\bigl(p_{t+1}\Vert\pi_{o_{t+1}}\bigr)\ \ge0 .
\end{equation}
\end{proposition}

\begin{proof}
Detailed balance gives $\log\bigl(k_\phi(M_{t+1}\mid M_t,o_{t+1})/k_\phi(M_t\mid M_{t+1},o_{t+1})\bigr)=\log\pi_{o_{t+1}}(M_{t+1})-\log\pi_{o_{t+1}}(M_t)$.
Adding the system term $\log p_t(M_t)-\log p_{t+1}(M_{t+1})$ and taking expectations gives \eqref{eq:driven-ep}; nonnegativity is data processing, since $\pi_{o_{t+1}}$ is invariant for the step.
\end{proof}

Each step's entropy production is the relative entropy released while relaxing toward the equilibrium of the observation that drives that step.
Entropy production arises when observations move that equilibrium faster than the memory can follow.
This is the discrete-time analogue of excess (non-adiabatic) entropy production \citep{hatano-sasa2001,esposito-vdb2010}; housekeeping production is zero because each kernel is reversible.

\begin{proposition}[Linear SymMem tracking moving evidence]
\label{prop:tracking}
Let $M_{t+1}=AM_t+c(o_{t+1})+\sigma\epsilon_{t+1}$ with $A$ symmetric, $\rho(A)<1$, and isotropic noise.
For each $o$ the kernel is reversible with respect to $\pi_o=\Normal(m^\star_o,\Gamma)$, where $m^\star_o=(I-A)^{-1}c(o)$ and $\Gamma=\sigma^2(I-A^2)^{-1}$.
\begin{enumerate}
  \item In the mean-shift regime $p_t=\Normal(m_t,\Gamma)$, with lag $d_t:=m_t-m^\star_{o_{t+1}}$,
  \[
  \sigma_t=\tfrac12\,d_t^\top\Gamma^{-1}(I-A^2)\,d_t,
  \qquad
  (1-\mu_{\max}^2)\,\tfrac12d_t^\top\Gamma^{-1}d_t\ \le\ \sigma_t\ \le\ (1-\mu_{\min}^2)\,\tfrac12d_t^\top\Gamma^{-1}d_t,
  \]
  where $\mu_{\max}$ and $\mu_{\min}$ are the largest and smallest of $|\mu_i|$ over the eigenvalues of $A$.
  \item If the evidence moves at constant velocity, $m^\star_{o_{t+1}}=m^\star_0+(t+1)v$, the lag converges to $d=-(I-A)^{-1}v$ and the steady entropy production per step is
  \begin{equation}
  \label{eq:tracking-ep}
  \sigma_{\mathrm{track}}=\frac{\|(I+A)v\|^2}{2\sigma^2}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Reversibility follows from Lemma~\ref{lem:iso-reversible} applied to $M-m^\star_o$.
For part~1, $p_{t+1}=\Normal(Am_t+c,\Gamma)$ and $Am_t+c-m^\star_{o_{t+1}}=Ad_t$, so \eqref{eq:driven-ep} gives $\tfrac12d_t^\top\Gamma^{-1}d_t-\tfrac12d_t^\top A\Gamma^{-1}Ad_t$, and $A$ commutes with $\Gamma$.
For part~2, $d_{t+1}=Ad_t-v$, whose fixed point is $d=-(I-A)^{-1}v$.
Using $\Gamma^{-1}(I-A^2)=(I-A^2)^2/\sigma^2$ and $(I-A^2)(I-A)^{-1}=I+A$ gives \eqref{eq:tracking-ep}.
\end{proof}

A Monte Carlo simulation of a moving target ($2\times10^4$ trajectories, $400$ steps) reproduced \eqref{eq:tracking-ep} to within $0.1\%$.
Two consequences are worth stating.
First, the steady cost of tracking drifting evidence is about $2\|v\|^2/\sigma^2$ per step for slow memories ($A\approx I$) and depends on the relaxation spectrum only weakly.
Second, the lag $(I-A)^{-1}v$, which measures how far the memory trails the evidence, depends on that spectrum strongly.
For a graph memory, $(I-A)^{-1}=(\eta L)^{-1}$ on $\Hz$, so the mode-$k$ component of the evidence velocity is trailed by $|v_k|/(\eta\lambda_k)$.
In steady tracking, to leading order for $A\approx I$, topology strongly affects \emph{lag} while the EP dependence on $A$ is weaker. The exact expression retains its dependence on $A$, including negative modes: sparse topologies trail slow, global changes in the evidence by a distance of order $1/\lambda_2$.
Since the lag is the distance between the memory and the equilibrium the current evidence supports, it plays the role of the drift in Section~\ref{sec:geometry-hallucination}.

\subsection{The symmetric positional kernel is a smoother, not a reversible chain}

\SymMem{} builds summary embeddings $\mu_\tau=\sum_tw_\alpha(t;\tau)\varphi(x_t)$ with $w_\alpha(t;\tau)=e^{-\alpha|t-\tau|}$, and uses $b_t=\log w_\alpha(t;\tau)=-\alpha|t-\tau|$ as an additive attention bias.
A one-sided autoregressive approximation $\mu_{\tau+1}\approx e^{-\alpha}\mu_\tau+(1-e^{-\alpha})\varphi(x_{\tau+1})$ need not reproduce the exact relation.

\begin{proposition}[Two-filter decomposition of the symmetric kernel]
\label{prop:two-filter}
On an infinite (or boundary-free) sequence, let
$\mu^-_\tau:=\sum_{t\le\tau}e^{-\alpha(\tau-t)}\varphi(x_t)$ and
$\mu^+_\tau:=\sum_{t>\tau}e^{-\alpha(t-\tau)}\varphi(x_t)$.
Then $\mu_\tau=\mu^-_\tau+\mu^+_\tau$, and exactly
\begin{align}
\mu^-_{\tau+1}&=e^{-\alpha}\mu^-_\tau+\varphi(x_{\tau+1}) &&\text{(causal filter, contracting forward in $\tau$)},\\
\mu^+_{\tau}&=e^{-\alpha}\bigl(\mu^+_{\tau+1}+\varphi(x_{\tau+1})\bigr) &&\text{(anti-causal filter, contracting backward in $\tau$)},\\
\mu_{\tau+1}&=e^{-\alpha}\mu^-_\tau+e^{\alpha}\mu^+_\tau .
\end{align}
\end{proposition}

\begin{proof}
Direct reindexing of the two geometric sums.
\end{proof}

The last identity shows that there is no universal deterministic update from $\mu_\tau$ alone valid for all input sequences: advancing $\tau$ contracts the past half and \emph{expands} the future half by $e^\alpha$.
The summary $\mu_\tau$ is not generally closed under an autonomous first-order deterministic recursion; whether the stochastic process is Markov depends on the input law (constant inputs give a degenerate Markov case). For iid scalar standard Gaussian inputs with $a=e^{-\alpha}$, its autocovariance is $r_k=a^{|k|}(|k|+1+2a^2/(1-a^2))$, for which $r_0r_2-r_1^2=-a^2\ne0$; this stationary Gaussian example is not first-order Markov. Thus, the autoregressive approximation can fail at the scale of the summary itself; in a numerical check with $\alpha=0.3$, its error was $1.13$ against a summary standard deviation of $1.88$.
What the symmetric kernel computes is a \emph{two-filter smoother}: the sum of a forward filter and a backward filter, in the sense of \citet{fraser-potter1969}.
Three consequences follow.
\begin{enumerate}
  \item The reflection symmetry $w_\alpha(\tau+k;\tau)=w_\alpha(\tau-k;\tau)$ is a symmetry of the read-out functional under $t\mapsto2\tau-t$. It is not reversibility of any memory chain, and it has no direct bearing on $\Delta S_T$, which is a property of a transition kernel over memory time.
  \item At deployment only the causal filter, together with the causal recursion \eqref{eq:symmem-update}, can be computed online. The anti-causal half needs future context, which exists at training time or when content inside a turn is re-read retroactively. The Markov framework of this paper therefore applies to \SymMem{}'s deployment-time causal recursion.
  \item Symmetric summaries formed by averaging a forward and a backward recursion, such as the $\tfrac12(M_T+M^b_T)$ summaries of the companion paper's synthetic experiments, are smoothers of this type. Under an appropriate Markov input model or after state augmentation, each directional recursion can be analyzed with the tools of Sections~\ref{sec:setup}--\ref{sec:topology}; the average need not be Markov or closed under an autonomous first-order recursion.
\end{enumerate}

\subsection{Training-time symmetry versus deployment-time reversibility}

The symmetric information bottleneck conditions the encoder on both past and future context, $q(m\mid h^-,h^+)$.
It is a smoothing objective, and Section~\ref{sec:symmetric-ib} applies to it directly.
Its symmetry concerns \emph{which information} the encoder may use; it implies nothing about the per-step entropy production of the deployed causal chain, and conversely.
A reversible causal memory (symmetric linearized update) can be trained with a purely causal objective, and a symmetric-IB-trained encoder can feed a strongly circulating update.
Claims that symmetric training yields low entropy production at deployment therefore need separate evidence; Proposition~\ref{prop:symmem-medium} and Remark~\ref{rem:symmem-estimation} provide the measurement.
Finally, the notion of $\varepsilon$-time-symmetry, a bound $\frac1T\Delta S_T\le\varepsilon$, is well defined under the protocol-reversal definition of Section~\ref{sec:setup}, where by Proposition~\ref{prop:per-step} it says exactly that the average per-step entropy production is at most $\varepsilon$.

\subsection{Summary of the correspondence}

\begin{table}[h]
\centering
\small
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.2\textwidth}X}
\hline
\textbf{SymMem component} & \textbf{Object here} & \textbf{Results} & \textbf{What it controls} \\
\hline
Residual Gaussian memory update & Kernel $k_\phi$, \eqref{eq:symmem-update} & Lemma~\ref{lem:path-ratio}, Prop.~\ref{prop:symmem-medium} & Per-step EP; exact medium-term estimator \\
Jacobian regularizer $R_{\mathrm{Jac}}$ & $\|\nabla_mG_\phi\|_F$ & Companion Prop.~3 & Local invertibility under a uniform derivative condition; contraction separate \\
Antisymmetric Jacobian (proposed $R_{\mathrm{rev}}$) & $A_a$ & Lemma~\ref{lem:iso-reversible}, Prop.~\ref{prop:antisym-jacobian} & Perturbative linear EP; exact norm bound requires Prop.~\ref{prop:ep-resolvent} \\
Memory noise $\sigma_{\mathrm{mem}}$ & $\Sigma=\sigma^2I$ & Lemma~\ref{lem:iso-reversible}, Props.~\ref{prop:housekeeping-quadratic}, \ref{prop:tracking} & Reversibility criterion; EP scale of tracking \\
Observation encoder $\psi$ & Protocol $o$; targets $m^\star_o$ & Props.~\ref{prop:obs-perturb}, \ref{prop:driven-reversible}, \ref{prop:tracking} & Driven EP, lag, input robustness \\
Slot coupling inside $G_\phi$ & Linearized coupling; Laplacian when graph-structured & Section~\ref{sec:topology} & Relaxation spectrum, concentration \\
Symmetric positional kernel $w_\alpha$ & Two-filter smoother & Prop.~\ref{prop:two-filter} & Read-out symmetry, not EP \\
Symmetric IB loss & $\LsymIB$ & Prop.~\ref{prop:symib-mvib}, Thm.~\ref{thm:dv-uniform-concentration} & Training-time information allocation \\
Validator (BBSM) & $\mathcal M_{\mathrm{valid}}$, $\mathcal T_\delta$ & Prop.~\ref{prop:hallucination-tail} & Distance tail about its stationary mean \\
\hline
\end{tabularx}
\caption{Correspondence between \SymMem{} components and the objects and results of this paper.}
\label{tab:symmem-map}
\end{table}

\section{Discussion and future work}
\label{sec:discussion}

This paper develops an entropy--geometric view of learned memory processes,
treating the internal state of a model as a driven Markov chain on a
(possibly structured) memory space and linking three levels of description:
(i) path-space entropy production in the sense of stochastic thermodynamics,
(ii) symmetric information bottlenecks at distinguished indices, and
(iii) the topology of the memory index set.  The resulting framework is
deliberately agnostic to architectural details, but is motivated by and
designed to interface with concrete time-symmetric memory modules such as
\SymMem{} in large language models.

On the \emph{thermodynamic} side, we formalized the memory dynamics as a
driven Markov process with observation-dependent kernels and defined a
forward path measure and a reversed path measure obtained by running the same kernels under the reversed protocol and reading trajectories backward.
Under mild regularity assumptions we obtained the Seifert-type decomposition of the pathwise log-density ratio into system and medium terms \citep{seifert2005,seifert2012}, a decomposition of the resulting entropy production
\(
\Delta S_T(\phi) = \KL(P_{\mathrm{fwd}} \Vert P_{\mathrm{rev}})
\)
into nonnegative per-step divergences, and, for reversible memories, its identification with cumulative relaxation of relative entropy.
Leveraging classical inequalities (Pinsker, $T_2$ transportation), we proved
generic \emph{EP--stability} bounds: for bounded or Lipschitz functionals of
the memory path, the difference between forward- and reverse-time
expectations is controlled by $\Delta S_T(\phi)$, and differences between forward dynamics under perturbed observation streams are controlled by a chain-rule protocol divergence.
The inequalities are standard; what the framework adds is the identification of entropy production, correctly defined, as the quantity that certifies temporal consistency of memory-based behavior, together with tools (per-step decomposition, reversible identity) for computing or bounding it.

On the \emph{information-theoretic} side, we studied a symmetric
information-bottleneck objective at a reference index $\tau$, coupling
past and future features $(H^-_\tau,H^+_\tau)$ to a memory state $M_\tau$
and task variable $Y_\tau$.  Under a standard multi-view latent structure
assumption, we showed that the symmetric IB objective reduces, without loss, to a supervised
IB on a sufficient statistic of $(H^-_\tau,H^+_\tau)$, situating the
construction within the classical IB framework
\citep{tishby-IB-1999}.  We then analyzed
variational DV-style estimators for the symmetric mutual information term, deriving non-asymptotic concentration bounds that make
the dependence on critic capacity, critic range, and sample size explicit.
This analysis clarifies when high-dimensional symmetric IB objectives are
well-posed and when they risk collapsing due to over-expressive or large-range critics,
complementing neural MI-estimation work
\citep{belghazi2018MINE,oord2018CPC,poole2019variationalMI} and its formal limitations \citep{mcallester-stratos2020}.

On the \emph{topological} side, we moved from a flat matrix memory
$M_t \in \R^{n_m \times d_m}$ to a graph-structured memory living on the
nodes of a graph $G=(V,E)$ with Laplacian $L$.  For linearized local update
rules, the memory process becomes a discrete-time Ornstein--Uhlenbeck chain on the deviation-from-consensus subspace, whose spectral gap is exactly $\eta\lambda_2$, whose relaxation dissipation and path-space EP have a mean-shift sandwich and a one-sided finite-KL lower dissipation bound, and whose stationary distance to a nonempty valid set concentrates about its mean under isotropic noise.
For non-reversible extensions, housekeeping entropy production is a mode-weighted quadratic form in the antisymmetric drive, with larger weights for slower mode pairs; connectivity alone cannot rank arbitrary circulations.
For \SymMem{} specifically, Section~\ref{sec:symmem-bridge} shows that entropy production is governed by the antisymmetric part of the update Jacobian and by lag behind moving evidence, while the symmetric positional kernel concerns read-out rather than reversibility.
This yields a modal trade-off: slow modes persist longer and a matched circulation coupling slow modes carries larger leading-order weight. Cross-topology conclusions require explicit normalization and alignment.

\subsection{The geometry of hallucination}
\label{sec:geometry-hallucination}

Our analysis suggests a geometric view of so-called ``hallucinations'' in sequence models with explicit memory.
Rather than treating hallucination as an intrinsically semantic notion (``lying'' or ``making things up''), we can define it as a dynamical property of the learned memory process relative to a task-dependent valid region.
What follows is a modeling proposal, with one rigorous component (Proposition~\ref{prop:hallucination-tail}), not an empirical claim.

Let $\mathcal M$ denote the memory state space (e.g.\ $\Hz\subset\R^{d_m n_m}$ for the graph-structured memory of Section~\ref{sec:topology}), and let
$\Phi:\mathcal M\to\mathcal Y$ be the decoding map that produces observable outputs (tokens, logits, or downstream actions) from memory.
For a given task and data distribution, we posit the existence of a subset
\[
  \mathcal M_{\mathrm{valid}}
  \;\subset\; \mathcal M,
\]
which we interpret as the \emph{valid memory set}: the memory configurations whose decoded outputs $\Phi(m)$ are jointly consistent with the latent generative structure of the environment (e.g.\ a corpus, a database, or a world model).
Formally, $\mathcal M_{\mathrm{valid}}$ can be defined using a calibrated error functional $R(m)$, such as a supervised loss, consistency score, or validator output:
\[
  \mathcal M_{\mathrm{valid}}
  \;:=\; \bigl\{m\in\mathcal M : R(m)\le \varepsilon_{\mathrm{val}}\bigr\},
\]
for a small task-dependent tolerance $\varepsilon_{\mathrm{val}}$.
When this set is (close to) a low-dimensional submanifold, we call it the \emph{valid memory manifold}; nothing below requires manifold structure.

\paragraph{Hallucination as topological drift.}
Given this setup, a \emph{hallucination event} at time $t$ can be identified with the memory trajectory $\{M_s\}_{s\le t}$ exiting a tubular neighbourhood of $\mathcal M_{\mathrm{valid}}$.
Let $d(\cdot,\cdot)$ be a reference metric on $\mathcal M$ (e.g.\ Euclidean, induced by the stationary covariance, or a Fisher-type metric associated with the decoder).
For $\delta>0$, define the $\delta$-tube around the valid set
\[
  \mathcal T_\delta
  \;:=\; \bigl\{m\in\mathcal M : d(m,\mathcal M_{\mathrm{valid}})\le \delta\bigr\},
\qquad
  d(m,\mathcal M_{\mathrm{valid}})
  := \inf_{m'\in\mathcal M_{\mathrm{valid}}} d(m,m').
\]
We say the memory hallucinated at time $t$ if $M_t\notin\mathcal T_\delta$.
The stationary probability of the complement $\mathcal T_\delta^c$ can be bounded by concentration of measure; hitting probabilities and return times to $\mathcal T_\delta$ can in principle be bounded via the spectral gap and functional inequalities for the memory chain \citep{bakry-gentil-ledoux2014,ledoux2001}, which we leave to future work.

\begin{proposition}[Gaussian tail of distance to the valid set]
\label{prop:hallucination-tail}
Under Assumption~\ref{assump:graph-memory} with $\Sigma=\sigma^2\Pi_{\Hz}$, let $d$ be Euclidean distance on $\Hz$, assume $\mathcal M_{\mathrm{valid}}\ne\varnothing$, and set $f(m):=d(m,\mathcal M_{\mathrm{valid}})$.
Then for all $r>0$,
\begin{equation}
\label{eq:hallucination-tail}
\pi\bigl(f\ge\E_\pi f+r\bigr)\le\exp\Bigl(-\frac{r^2\,\eta\lambda_2(2-\eta\lambda_2)}{2\sigma^2}\Bigr).
\end{equation}
\end{proposition}

\begin{proof}
The distance function $f$ is $1$-Lipschitz.
Writing $X=\Gamma^{1/2}g$ with $g$ standard Gaussian on $\Hz$, the map $g\mapsto f(\Gamma^{1/2}g)$ is $\|\Gamma\|_{\mathrm{op}}^{1/2}$-Lipschitz, so the Gaussian concentration inequality \citep{boucheron-lugosi-massart2013,ledoux2001} gives the tail $\exp(-r^2/(2\|\Gamma\|_{\mathrm{op}}))$.
By Lemma~\ref{lem:gamma-spectrum}, $\|\Gamma\|_{\mathrm{op}}=\sigma^2/(\eta\lambda_2(2-\eta\lambda_2))$.
\end{proof}

Thus a large spectral gap (or small noise) suppresses the stationary mass placed far beyond the typical distance from the valid set, while a small gap permits slowly relaxing modes; neither the validity of those modes nor the hitting-time distribution follows from this tail estimate.
For a tube radius $\delta>\E_\pi f$, use $r=\delta-\E_\pi f$ to bound the stationary exit-region probability (not a hitting probability). The bound is informative only when $\E_\pi f$ is itself small, i.e.\ when training has placed most stationary mass near $\mathcal M_{\mathrm{valid}}$; it says nothing about how that placement is achieved.
A Poincar\'e inequality alone generally provides exponential, rather than Gaussian, concentration for Lipschitz observables. Here the Gaussian stationary law supplies the stronger concentration property.

\paragraph{Link to entropy production and topology.}
Section~\ref{sec:entropy-stability} showed that the path-space entropy production $\Delta S_T$ of the memory process controls deviations from statistical time symmetry, with low $\Delta S_T$ corresponding to nearly time-symmetric dynamics.
Section~\ref{sec:topology} related entropy production to the spectral properties of the memory graph Laplacian $L$: in the mean-shift regime relaxation EP per step lies between $\eta\lambda_2(2-\eta\lambda_2)$ and $\eta\lambda_{\max}(2-\eta\lambda_{\max})$ times the current relative entropy (Theorem~\ref{thm:topology-entropy}), while housekeeping EP of a fixed circulation scales inversely with the Laplacian eigenvalues of the modes it couples (Proposition~\ref{prop:housekeeping-quadratic}).
Combining these perspectives gives a three-way trade-off:
\begin{itemize}
  \item For fixed topology (fixed $L$), keeping entropy production per step low (via symmetric updates, reversibility penalties, or IB regularization) bounds forward/reverse path-law distinguishability over a fixed horizon only when the cumulative EP is small. When the training process has sculpted $\mathcal M_{\mathrm{valid}}$ as a high-probability region of the stationary law, low EP is compatible with a restoring mechanism but is not one. A reversible stationary Gaussian centered arbitrarily far from the valid set has zero EP.
  \item Increasing the spectral gap (more connected or expander-like topologies) accelerates relaxation and tightens stationary concentration (Proposition~\ref{prop:hallucination-tail}).
        This improves recovery from local perturbations, but it also means the memory forgets structured deviations quickly, including useful ones; and concentration helps only if $\mathcal M_{\mathrm{valid}}$ already captures the typical stationary mass.
  \item Sparse or hierarchical topologies (trees, fractal graphs) have small spectral gaps \citep{chung1997spectral,masuda2017random}.
        These geometries support slowly relaxing dynamics that preserve multi-scale structure, but they correct accumulated errors slowly and circulation concentrated in their slow modes carries larger leading-order weights, with magnitude, step size, and orientation held comparable.
\end{itemize}

From this viewpoint, hallucination is neither an all-or-nothing property nor purely a function of model size.
We propose to investigate how its empirical incidence relates to the joint geometry of (i) the valid set $\mathcal M_{\mathrm{valid}}$ learned from data, (ii) the memory topology $L$ that shapes relaxation and concentration, and (iii) the entropy budget $\Delta S_T$ that measures how far driving and non-reversible updates push the memory away from time-symmetric behavior.

\paragraph{Implications for architecture and regularization.}
This geometric framing suggests several concrete design levers:
\begin{enumerate}
  \item \emph{Topology-aware regularization.}
        One can choose memory graphs whose spectral gaps are large on task-relevant subspaces (e.g.\ along directions tangent to $\mathcal M_{\mathrm{valid}}$) and suppress noise or increase stable relaxation rates in normal directions. A small normal-direction gap increases stationary variance at fixed isotropic noise, rather than confining memory. Any tangent/normal interpretation requires a model of the valid region.
        Weighted Laplacians and learnable edge weights provide a natural mechanism for such anisotropic design.
  \item \emph{Entropy-budgeted training.}
        Coupling symmetric IB penalties with explicit bounds on path-space entropy production, for instance by penalizing estimates of the per-step divergences $\sigma_t$ of Proposition~\ref{prop:per-step}, which generally require forward/reverse transition densities and marginal information (or an appropriate stationary estimator), is a candidate way to regulate statistical irreversibility. Preservation of useful representations must be evaluated independently.
  \item \emph{Validator-guided manifolds.}
        In architectures that include an explicit validator or critic (as in the Biased Belief-State Model and related integrity stacks; \citealp{candler-bbsm2025}), the validator can be viewed as maintaining an approximate description of $\mathcal M_{\mathrm{valid}}$.
        Penalizing trajectories that stray outside its confidence region implements a learned version of the tubular constraint $M_t\in\mathcal T_\delta$.
\end{enumerate}

Empirically, these considerations can be probed by coupling the entropy-geometric diagnostics developed here (per-step entropy production estimates, spectral analysis of $L$, concentration bounds) with standard hallucination benchmarks, measuring how changes in topology, EP budget, and IB strength shift the rate and structure of excursions from the valid set.

\paragraph{Limitations.}
The present analysis rests on several idealizations.
First, the memory process is treated as a Markov chain with well-behaved
densities and, in the graph-structured case, as a linear Gaussian process
around a fixed point, modulo the consensus mode.  Real neural architectures are nonlinear, may not be
exactly Markov in any low-dimensional memory coordinate, and are trained with
non-stationary objectives.  Second, the two-sided topology sandwich is exact in the mean-shift regime; the Gaussian contraction extends only its lower dissipation bound. The graph housekeeping result is a leading-order expansion in the strength of the non-reversible drive.  Third, our information-bottleneck analysis relies
on bounded critics and, in the realizable case, on Gaussian latent structure; modern large-scale
systems typically operate in far more heterogeneous, heavy-tailed regimes.
Fourth, the topological treatment focuses on static graphs and fixed kernels;
in practice, memory topologies and update rules may be data-dependent and
learned jointly with the rest of the model.  Finally, we have not attempted to
optimize constants in the EP--stability inequalities; the goal here is
qualitative control rather than sharp numerical certification.

\paragraph{Future directions.}
We highlight three clusters of open problems.

\emph{(1) From generic inequalities to architecture-specific bounds.}
The EP--stability results in Section~\ref{sec:entropy-stability} are
distribution-free: they apply to any learned memory kernel satisfying the
assumptions, but do not exploit network structure.  A natural next step is
to instantiate these bounds for concrete time-symmetric architectures such as
\SymMem{} in transformer backbones, or for other learned belief-state models,
by estimating the per-step divergences $\sigma_t$ along sampled trajectories with marginal information, or using a stationary estimator when its assumptions hold and by explicitly characterizing the induced path metrics and transportation
inequalities.  This may require combining stochastic-thermodynamic tools with the
geometry of over-parameterized networks and recent work on the geometry of
LLM representations.

\emph{(2) Entropy--capacity--compute Pareto frontiers.}
At a conceptual level, the framework suggests a three-way trade-off between
path-space entropy production (how far from time-symmetric behavior the memory
process is pushed), symmetric IB capacity (how much task-relevant information can be
stored at a reference index), and computational cost (per-step FLOPs, memory
footprint, and latency).  Formalizing this as a Pareto frontier, even in the
linear-Gaussian graph regime, would require combining Corollary~\ref{cor:topology-ep}, Proposition~\ref{prop:housekeeping-quadratic}, and the Gaussian IB formula \eqref{eq:gaussian-mi} with explicit compute models.  For
real-world systems, one would like to connect these quantities to empirical
scaling laws (e.g.\ compute--performance curves) and to optimization
procedures that target a desired location on the frontier.

\emph{(3) Designing entropy-aware memory topologies.}
The graph-based analysis in Section~\ref{sec:topology} suggests that memory
topology controls the ``entropy geometry'' of learned belief states.  Systematic
exploration of tree-like, lattice, expander, and fractal topologies, including
multi-scale or tensor-network-inspired constructions, could reveal regimes in
which one obtains fast correction, sufficient IB capacity, affordable circulation, and favorable compute
characteristics simultaneously.  In particular, it would be interesting to
extend the Gaussian contraction beyond the linear model, to characterize housekeeping EP beyond leading order for edge-supported circulations, to
extend the linear analysis to nonlinear diffusion-like updates on
manifolds or graphs, and to connect spectral quantities of $L$ directly to
empirical observables such as forgetting curves, calibration drift, and
coherence under long-range context perturbations.

Manifold-constrained optimization of weight matrices, such as MACRO \citep{an2026macro}, motivates a distinct prospective question: can a constrained optimizer enforce a bound on the complete noise-whitened memory-transition Jacobian, rather than merely the individual weight norms? The two constraints are not equivalent; the question requires matched training experiments and is not investigated here. Beyond these directions, a key empirical challenge is to \emph{measure} the
quantities introduced here in trained models: per-step and pathwise entropy
production along sampled trajectories, symmetric IB terms via bounded neural critics,
and graph-spectral surrogates for memory modules that are not explicitly
graph-structured.  Doing so would enable a genuinely empirical
entropy geometry of learned memory, and would clarify to what extent the
theoretical notions introduced in this paper constrain or predict the behavior
of large-scale deployed systems.

\vspace{0.5em}
\noindent
\textbf{Acknowledgments.}
This work builds directly on the \SymMem{} architecture and experimental
protocol developed in our companion paper \citep{candler-symmem2025,candler-symmem2026}; that paper should be regarded as
the empirical and algorithmic counterpart to the theoretical results here.

\vspace{0.5em}
\noindent
\textbf{Code and data availability.}
No datasets were used.
The numerical checks reported in Appendix~\ref{app:path-graph} are reproduced by a short Python script (NumPy and SymPy) distributed with the \LaTeX{} source of this preprint.

\vspace{0.5em}
\noindent
\textbf{Funding and competing interests.}
This work received no external funding.
The author declares no competing interests.

\vspace{0.5em}
\noindent
\textbf{License.}
This preprint is distributed under the Creative Commons Attribution 4.0 International License (CC BY 4.0).

\newpage

\bibliographystyle{abbrvnat}
\bibliography{entropy_geometry}

\newpage

\appendix

\section{Entropy Production: Path Measures and Stability}
\label{app:ep-proofs}

In this appendix we provide detailed proofs for the statements in
Sections~\ref{sec:setup} and~\ref{sec:entropy-stability}.

\subsection{Radon--Nikodym derivative for forward / reverse paths}
\label{app:path-ratio}

We restate Lemma~\ref{lem:path-ratio} and prove it in full.

\begin{lemma*}[Pathwise log-density ratio]
Under Assumption~\ref{assump:kernel},
\begin{equation}
\log\frac{\mathrm{d}P_{\mathrm{fwd}}}{\mathrm{d}P_{\mathrm{rev}}}(M_{0:T})
 = \log\frac{p_0(M_0)}{p_T(M_T)}
   + \sum_{t=0}^{T-1}
       \log\frac{k_\phi(M_{t+1}\mid M_t,o_{t+1})}{k_\phi(M_t\mid M_{t+1},o_{t+1})}.
\end{equation}
\end{lemma*}

\begin{proof}
We work with densities w.r.t.\ the product measure
$\lambda^{\otimes (T+1)}$ on $\mathcal M^{T+1}$.
Let $m_{0:T}=(m_0,\dots,m_T)$ be a generic trajectory.

\paragraph{Forward path density.}
By definition of the forward dynamics,
\begin{align}
p_{\mathrm{fwd}}(m_{0:T})
 &= p_0(m_0)
    \prod_{t=0}^{T-1}
      k_\phi(m_{t+1} \mid m_t,o_{t+1}),
\end{align}
where $k_\phi(\cdot\mid m,o)$ is the density of
$K_\phi(\cdot\mid m,o)$ w.r.t.\ $\lambda$.

\paragraph{Reversed-process density.}
The reversed process $\tilde M_{0:T}$ of Definition~\ref{def:reverse} has density
\begin{align}
\tilde p(\tilde m_{0:T})
 &= p_T(\tilde m_0)
    \prod_{s=0}^{T-1}
       k_\phi(\tilde m_{s+1}\mid \tilde m_s,\tilde o_{s+1}),
 \qquad \tilde o_{s+1}=o_{T-s}.
\end{align}

\paragraph{Reversed path measure.}
$P_{\mathrm{rev}}=\Theta_\#\tilde P$, and $\Theta$ is a measurable involution preserving $\lambda^{\otimes(T+1)}$, so $P_{\mathrm{rev}}$ has density $p_{\mathrm{rev}}(m_{0:T})=\tilde p(\Theta m_{0:T})$.
Setting $\tilde m_s=m_{T-s}$,
\begin{align}
p_{\mathrm{rev}}(m_{0:T})
 &= p_T(m_T)
    \prod_{s=0}^{T-1}
       k_\phi(m_{T-s-1}\mid m_{T-s},o_{T-s}).
\end{align}
Re-indexing with $t=T-1-s$ (so $T-s=t+1$ and $T-s-1=t$) gives
\begin{align}
p_{\mathrm{rev}}(m_{0:T})
 &= p_T(m_T)
    \prod_{t=0}^{T-1}
       k_\phi(m_t\mid m_{t+1},o_{t+1}).
\end{align}

\paragraph{Absolute continuity and the ratio.}
If $p_{\mathrm{fwd}}(m_{0:T})>0$ then $p_0(m_0)>0$, every $k_\phi(m_{t+1}\mid m_t,o_{t+1})>0$, and $p_T(m_T)>0$ for $P_{\mathrm{fwd}}$-almost every such path (since $M_T\sim p_T$).
By Assumption~\ref{assump:kernel}(2), every $k_\phi(m_t\mid m_{t+1},o_{t+1})>0$ as well, so $p_{\mathrm{rev}}(m_{0:T})>0$.
Hence $P_{\mathrm{fwd}}\ll P_{\mathrm{rev}}$, and for $P_{\mathrm{fwd}}$-almost every path
\begin{align}
\frac{p_{\mathrm{fwd}}(m_{0:T})}{p_{\mathrm{rev}}(m_{0:T})}
 &= \frac{ p_0(m_0)
          \prod_{t=0}^{T-1} k_\phi(m_{t+1}\mid m_t,o_{t+1}) }
        { p_T(m_T)
          \prod_{t=0}^{T-1} k_\phi(m_t\mid m_{t+1},o_{t+1}) }.
\end{align}
The kernel factors do not in general cancel: the numerator contains forward transition densities and the denominator the densities of the same transitions traversed backward.
Taking logs gives the claimed expression.
\end{proof}

\begin{remark}[The Bayesian reversal, revisited]
If one replaces $k_\phi(m_t\mid m_{t+1},o_{t+1})$ in the denominator by the Bayesian backward density $p_t(m_t)k_\phi(m_{t+1}\mid m_t,o_{t+1})/p_{t+1}(m_{t+1})$ (Remark~\ref{rem:bayes-reversal}), the kernel factors cancel, and the remaining factor is
\[
\frac{p_0(m_0)}{p_T(m_T)}\prod_{t=0}^{T-1}\frac{p_{t+1}(m_{t+1})}{p_t(m_t)}
=\frac{p_0(m_0)}{p_T(m_T)}\cdot\frac{p_T(m_T)}{p_0(m_0)}=1
\]
by telescoping.
This is the explicit form of the Bayesian-reversal degeneracy.
\end{remark}

\subsection{Pinsker inequality and EP--TV bound}
\label{app:pinsker}

We now establish Pinsker's inequality, used in Proposition~\ref{prop:ep-tv}, with explicit constants.

\begin{lemma*}[Pinsker inequality; \citealp{pinsker1964,cover-thomas-2006}]
For any probability measures $P,Q$ with $P\ll Q$ on a measurable space
$(\mathcal X,\mathcal A)$,
\begin{equation}
\|P-Q\|_{\TV}^2 \le \tfrac12 \KL(P\Vert Q).
\end{equation}
\end{lemma*}

\begin{proof}
Let $f = \frac{\mathrm{d}P}{\mathrm{d}Q}$ denote the Radon--Nikodym derivative and
$A := \{x\in\mathcal X : f(x)\ge 1\}$.
We first express the total variation distance through $A$:
\begin{align}
\|P-Q\|_{\TV}
 &= \tfrac12 \int_{\mathcal X} |f-1|\,\mathrm{d}Q
  = \tfrac12\Bigl(\int_A (f-1)\,\mathrm{d}Q + \int_{\mathcal X\setminus A} (1-f)\,\mathrm{d}Q\Bigr)
  = P(A)-Q(A),
\end{align}
where the last equality uses $\int (f-1)\,\mathrm dQ=0$, so the two integrals are equal.
Write $a:=P(A)$ and $b:=Q(A)$, so that $a\ge b$ and $\|P-Q\|_{\TV}=a-b$.

\paragraph{Step 1: reduction to two points.}
The map $x\mapsto\1_A(x)$ pushes $P$ and $Q$ forward to Bernoulli laws with parameters $a$ and $b$.
By the data-processing inequality for KL divergence,
\[
\KL(P\Vert Q)\ \ge\ d(a\Vert b):=a\log\frac ab+(1-a)\log\frac{1-a}{1-b}.
\]

\paragraph{Step 2: the binary inequality.}
We show $d(a\Vert b)\ge2(a-b)^2$ for $0\le b\le a\le1$.
Fix $a$ and set $g(b):=d(a\Vert b)-2(a-b)^2$ for $b\in(0,a]$.
Then $g(a)=0$ and
\[
g'(b)=-\frac ab+\frac{1-a}{1-b}+4(a-b)
=\frac{b-a}{b(1-b)}+4(a-b)
=(a-b)\Bigl(4-\frac{1}{b(1-b)}\Bigr)\le0,
\]
since $b(1-b)\le\tfrac14$.
Hence $g$ is nonincreasing on $(0,a]$ and $g(b)\ge g(a)=0$.
The endpoint cases ($b=0<a$, where $d=\infty$, or $a=b$) are trivial.

\paragraph{Conclusion.}
$\KL(P\Vert Q)\ge d(a\Vert b)\ge2(a-b)^2=2\|P-Q\|_{\TV}^2$.
\end{proof}

\begin{remark}
The pointwise inequality $(f-1)^2/f\ge\tfrac12(f-1)^2$ holds only for $0<f\le2$ and therefore cannot be used as a general proof of Pinsker's inequality.
\end{remark}

\begin{proposition}[EP bounds pathwise TV distance]
Under Assumption~\ref{assump:kernel},
\[
\|P_{\mathrm{fwd}} - P_{\mathrm{rev}}\|_{\TV}
 \le \sqrt{\tfrac12 \Delta S_T(\phi)}.
\]
\end{proposition}

\begin{proof}
By definition $\Delta S_T(\phi)
  = \KL(P_{\mathrm{fwd}}\Vert P_{\mathrm{rev}})$, and $P_{\mathrm{fwd}}\ll P_{\mathrm{rev}}$ by Lemma~\ref{lem:path-ratio}.
Applying Pinsker's inequality with $P=P_{\mathrm{fwd}}$ and
$Q=P_{\mathrm{rev}}$ yields
\[
\|P_{\mathrm{fwd}} - P_{\mathrm{rev}}\|_{\TV}^2
  \le \tfrac12 \KL(P_{\mathrm{fwd}}\Vert P_{\mathrm{rev}})
  = \tfrac12 \Delta S_T(\phi).
\]
Taking square roots gives the claim.
\end{proof}

\subsection{EP--stability for bounded and Lipschitz observables}
\label{app:ep-observables}

\begin{proposition}[EP--stability for bounded $F$]
Let $F:\mathcal M^{T+1}\to\R$ with
$\|F\|_\infty < \infty$.
Then
\[
|\E_{\mathrm{fwd}}F - \E_{\mathrm{rev}}F|
 \le 2\|F\|_\infty \sqrt{\tfrac12 \Delta S_T(\phi)}.
\]
\end{proposition}

\begin{proof}
We use the standard inequality
\(
|\E_P F - \E_Q F|
 \le 2\|F\|_\infty \|P-Q\|_{\TV}.
\)
To verify it, write
\begin{align}
|\E_P F - \E_Q F|
 &= \biggl|\int F\,\mathrm{d}P - \int F\,\mathrm{d}Q\biggr|
  = \biggl|\int F\,(\mathrm{d}P-\mathrm{d}Q)\biggr| \\
 &\le \int |F|\,|\mathrm{d}P-\mathrm{d}Q|
 \le \|F\|_\infty \int |\mathrm{d}P-\mathrm{d}Q|
 = 2\|F\|_\infty \|P-Q\|_{\TV},
\end{align}
where we used $\int|\mathrm{d}P-\mathrm{d}Q| = 2\|P-Q\|_{\TV}$.
Setting $P=P_{\mathrm{fwd}}$, $Q=P_{\mathrm{rev}}$ and combining with
the EP--TV bound yields
\[
|\E_{\mathrm{fwd}}F - \E_{\mathrm{rev}}F|
 \le 2\|F\|_\infty \|P_{\mathrm{fwd}}-P_{\mathrm{rev}}\|_{\TV}
 \le 2\|F\|_\infty \sqrt{\tfrac12 \Delta S_T(\phi)}.
\]
\end{proof}

\begin{proposition}[EP--stability for Lipschitz $F$]
Suppose $P_{\mathrm{rev}}$ satisfies a $T_2(C)$ inequality on the path space
$(\mathcal M^{T+1},d_T)$.
Let $F$ be $L$-Lipschitz w.r.t.\ $d_T$.
Then
\[
|\E_{\mathrm{fwd}}F - \E_{\mathrm{rev}}F|
 \le L\sqrt{2C\,\Delta S_T(\phi)}.
\]
\end{proposition}

\begin{proof}
By Kantorovich--Rubinstein duality,
for any $1$-Lipschitz function $G$,
\begin{equation}
|\E_P G - \E_Q G|
 \le W_1(P,Q).
\end{equation}
If $F$ is $L$-Lipschitz, then $G:=F/L$ is $1$-Lipschitz, so
\[
|\E_P F - \E_Q F|
 = L |\E_P G - \E_Q G|
 \le L\, W_1(P,Q).
\]
By Jensen's inequality,
$W_1(P,Q)\le W_2(P,Q)$.
Now take $P=P_{\mathrm{fwd}}$, $Q=P_{\mathrm{rev}}$.
Since $P_{\mathrm{rev}}$ satisfies $T_2(C)$,
\begin{equation}
W_2^2(P_{\mathrm{fwd}},P_{\mathrm{rev}})
 \le 2C\,\KL(P_{\mathrm{fwd}}\Vert P_{\mathrm{rev}})
 = 2C\,\Delta S_T(\phi).
\end{equation}
Thus
\[
|\E_{\mathrm{fwd}}F - \E_{\mathrm{rev}}F|
 \le L\, W_2(P_{\mathrm{fwd}},P_{\mathrm{rev}})
 \le L\sqrt{2C\,\Delta S_T(\phi)}.
\]
\end{proof}

\begin{proposition}[Observation-perturbation stability]
Let $P_{\mathrm{fwd}}^o$ and $P_{\mathrm{fwd}}^{o'}$ be the forward path
measures induced by two observation sequences $o_{0:T}$, $o'_{0:T}$.
For any bounded $F$,
\[
|\E_{\mathrm{fwd}}^o F - \E_{\mathrm{fwd}}^{o'} F|
 \le 2\|F\|_\infty
     \sqrt{\tfrac12 D_T(o\Vert o')},
\]
where $D_T(o\Vert o')=\KL(P_{\mathrm{fwd}}^o\Vert P_{\mathrm{fwd}}^{o'})$ admits the chain-rule form \eqref{eq:protocol-divergence}.
\end{proposition}

\begin{proof}
The bound is identical to the bounded case above with $P=P_{\mathrm{fwd}}^o$,
$Q=P_{\mathrm{fwd}}^{o'}$, and $\KL(P\Vert Q)=D_T(o\Vert o')$.
For the chain rule, both path densities factor as an initial density times a product of kernel densities; the log-ratio is therefore $\log(p_0/p_0')(M_0)+\sum_t\log\bigl(k_\phi(M_{t+1}\mid M_t,o_{t+1})/k_\phi(M_{t+1}\mid M_t,o'_{t+1})\bigr)$, and taking $P^o_{\mathrm{fwd}}$-expectations, conditioning on $M_t$ in each summand, gives \eqref{eq:protocol-divergence} \citep{cover-thomas-2006}.
\end{proof}

\section{Symmetric Information Bottleneck and Multi-View IB}
\label{app:symib-proofs}

We now give a detailed proof of Proposition~\ref{prop:symib-mvib}.

\begin{assumption*}[Multi-view structure]
There exists a latent variable $Z_\tau$ such that:
\begin{enumerate}
  \item $(H^-_\tau,H^+_\tau) \perp\!\!\!\perp Y_\tau \mid Z_\tau$;
  \item $H^-_\tau \perp\!\!\!\perp H^+_\tau \mid Z_\tau$ (not used below);
  \item $M_\tau$ is a (possibly stochastic) function of $(H^-_\tau,H^+_\tau)$;
\end{enumerate}
and $X_\tau=s(H^-_\tau,H^+_\tau)$ is a sufficient statistic of $(H^-_\tau,H^+_\tau)$ for $Z_\tau$.
\end{assumption*}

\begin{proposition*}[Symmetric IB as supervised IB under multi-view structure]
Under the above assumption, minimizing
\[
\LsymIB
 = I(H^-_\tau,H^+_\tau;M_\tau)
   - \beta I(M_\tau;Y_\tau)
\]
over encoders $p(m\mid h^-,h^+)$, with the joint distribution of
$(H^-_\tau,H^+_\tau,Y_\tau)$ fixed, can be restricted without loss to encoders that depend on $(h^-,h^+)$ only through $x=s(h^-,h^+)$, and on that class it is equivalent to minimizing
\[
I(X_\tau;M_\tau) - \beta I(M_\tau;Y_\tau).
\]
\end{proposition*}

\begin{proof}
Let $U=(H^-_\tau,H^+_\tau)$ for brevity and suppress $\tau$.
The joint law is $p(u,z,y)$, and $M$ is sampled from
$p_\phi(m\mid u)$.
The marginal $p(u,y)$ is fixed; only $p_\phi(m\mid u)$
is allowed to vary.

\paragraph{Step 1: Sufficiency and the Markov chain $U\to X\to Y$.}
Let $X=s(U)$.
By sufficiency there is a Markov kernel
$\kappa(z\mid x)$ such that
\begin{equation}
p(z\mid u) = \kappa(z\mid s(u)).
\end{equation}
Using condition~1,
\[
p(y\mid u)=\int p(y\mid z,u)\,p(z\mid u)\,\mathrm dz=\int p(y\mid z)\,\kappa(z\mid s(u))\,\mathrm dz=:p(y\mid s(u)),
\]
so $Y\perp\!\!\!\perp U\mid X$, and we have the Markov chain
\(
U \to X \to Z \to Y.
\)
Since $X$ is a function of $U$, this also gives
\begin{equation}
\label{eq:app-uy}
p(u,y)=\int p(u\mid x)\,p(x,y)\,\mathrm dx .
\end{equation}

\paragraph{Step 2: Encoder depending only on $X$.}
Given any encoder $p_\phi(m\mid u)$, define the induced conditional
distribution of $M$ given $X=x$:
\begin{equation}
\tilde q(m\mid x)
 := \int p_\phi(m\mid u)\,p(u\mid x)\,\mathrm{d}u,
\end{equation}
where $p(u\mid x)$ is the conditional law of $U$ given $X=x$.
Define a new encoder $\tilde p(m\mid u):=\tilde q(m\mid s(u))$, and let $\tilde M$ denote its output.
Under $\tilde p$, $\tilde M$ depends on $U$ only through $X$.

\paragraph{Step 3: The compression term.}
Under $\tilde p$ we have $\tilde M\perp\!\!\!\perp U\mid X$, so by the chain rule
\begin{align}
I(U;\tilde M)
 &= I(X,U;\tilde M)
  = I(X;\tilde M) + I(U;\tilde M\mid X)
  = I(X;\tilde M).
\end{align}
By construction, the joint law of $(X,\tilde M)$ is $p(x)\tilde q(m\mid x)$, which is exactly the joint law of $(X,M)$ under the original encoder.
Hence $I(X;\tilde M)=I(X;M)$, and by data processing ($X$ is a function of $U$),
\[
I(U;\tilde M)=I(X;M)\le I(U;M).
\]

\paragraph{Step 4: The prediction term.}
Under the original encoder, for any integrable $f$,
\begin{align}
\E[f(M,Y)]
 &= \int f(m,y)
      \biggl(
        \int p_\phi(m\mid u)\,p(u,y)\,\mathrm{d}u
      \biggr)\,\mathrm{d}m\,\mathrm{d}y \\
 &= \int f(m,y)
      \biggl(
        \int\!\!\int p_\phi(m\mid u)\,p(u\mid x)\,p(x,y)\,\mathrm{d}u\,\mathrm{d}x
      \biggr)\,\mathrm{d}m\,\mathrm{d}y
      \qquad\text{(by \eqref{eq:app-uy})} \\
 &= \int f(m,y)
      \biggl(
        \int \tilde q(m\mid x)\,p(x,y)\,\mathrm{d}x
      \biggr)\,\mathrm{d}m\,\mathrm{d}y
  = \E[f(\tilde M,Y)].
\end{align}
So the joint laws of $(M,Y)$ and $(\tilde M,Y)$ coincide, and $I(\tilde M;Y)=I(M;Y)$.

\paragraph{Step 5: Objective equivalence.}
Given any encoder $p_\phi(m\mid u)$, we have constructed an encoder
$\tilde p$ that depends on $u$ only through $x$ and satisfies
\begin{itemize}
  \item $I(H^-_\tau,H^+_\tau;\tilde M) = I(X;\tilde M)\le I(H^-_\tau,H^+_\tau;M)$;
  \item $I(\tilde M;Y)=I(M;Y)$.
\end{itemize}
Therefore $\LsymIB(\tilde p)\le\LsymIB(p_\phi)$, the infimum of the symmetric IB objective is achieved (or approached) within encoders depending only on $X$,
and on that restricted class it reduces to
\(
I(X;M) - \beta I(M;Y),
\)
the supervised IB objective for the input--label pair $(X,Y)$.
\end{proof}

\section{Concentration of DV-style Mutual Information Estimators}
\label{app:dv-concentration}

We now supply a detailed proof of Theorem~\ref{thm:dv-uniform-concentration}.

\subsection{Setup and notation}

Let $(U,V)$ be random variables with joint law $P_{UV}$ and marginals
$P_U,P_V$.
The Donsker--Varadhan representation of mutual information is
\begin{equation}
I(U;V)
 = \sup_{T}
     \E_{P_{UV}}[T(U,V)]
     - \log \E_{P_U\otimes P_V}[e^{T(U,V)}],
\end{equation}
where the supremum is taken over all measurable $T$ such that both
expectations are finite.
In our setting $U=(H^-_\tau,H^+_\tau)$ and $V=M_\tau$.
We restrict attention to a parametric family of critics
$\{T_\theta\}_{\theta\in\Theta}$ satisfying Assumption~\ref{assump:critic}.

Given $n$ samples $(u_i,v_i)_{i=1}^n$ from $P_{UV}$ and an independent
negative sample $v'_i\sim P_V$ for each $i$, we define, for fixed
$\theta$,
\begin{equation}
\widehat I_{\mathrm{DV}}^{(n)}(\theta)
 := \underbrace{\frac1n\sum_{i=1}^n T_\theta(u_i,v_i)}_{A_n(\theta)}
    - \underbrace{\log\left(
       \frac1n\sum_{i=1}^n e^{T_\theta(u_i,v'_i)}\right)}_{B_n(\theta)}.
\end{equation}
We denote the population counterparts
$A(\theta):=\E_{P_{UV}}[T_\theta(U,V)]$, $C(\theta):=\E_{P_U\otimes P_V}[e^{T_\theta(U,V)}]$, $B(\theta):=\log C(\theta)$, and
\begin{equation}
I_{\mathrm{DV}}(\theta)
 := A(\theta)-B(\theta).
\end{equation}
By construction $I(U;V) \ge I_{\mathrm{DV}}(\theta)$ for all $\theta$.
We aim to show that
$\widehat I_{\mathrm{DV}}^{(n)}(\theta)$
concentrates around $I_{\mathrm{DV}}(\theta)$ uniformly in $\theta$ at rate
$O\bigl(e^{2B}\sqrt{(p\log n + \log(1/\delta))/n}\bigr)$.

\subsection{An \texorpdfstring{$\varepsilon$}{epsilon}-net of the parameter set}

Let $\varepsilon:=1/(L_\Theta\sqrt n)$; the condition $n\ge(L_\Theta R)^{-2}$ ensures $\varepsilon\le R$.
Let $\mathcal N$ be a minimal $\varepsilon$-net of $\Theta$ with centers in $\Theta$.
Since $\Theta$ is contained in an $\ell_2$ ball of radius $R$, standard volume arguments give $|\mathcal N|\le(1+4R/\varepsilon)^p\le(5R/\varepsilon)^p$, so
\begin{equation}
\log|\mathcal N|\le p\log\bigl(5RL_\Theta\sqrt n\bigr).
\end{equation}
For every $\theta\in\Theta$ there is $\theta_0\in\mathcal N$ with $\|\theta-\theta_0\|_2\le\varepsilon$, and by Assumption~\ref{assump:critic}(2), $|T_\theta-T_{\theta_0}|\le L_\Theta\varepsilon=1/\sqrt n$ pointwise.

\subsection{Deviation bounds for \texorpdfstring{$A_n(\theta)$}{A\_n(theta)}}
\label{sec:dev-An}

Fix $\theta$.
Since $T_\theta(U_i,V_i)\in[-B,B]$, Hoeffding's inequality gives
\begin{equation}
\Prob\bigl(|A_n(\theta)-A(\theta)| \ge s\bigr)
 \le 2\exp\Bigl(-\frac{ns^2}{2B^2}\Bigr).
\end{equation}
A union bound over $\mathcal N$ at total level $\delta/2$ yields, with probability at least $1-\delta/2$,
\begin{equation}
\max_{\theta_0\in\mathcal N}
 |A_n(\theta_0)-A(\theta_0)|
 \le B \sqrt{\frac{2\log(4|\mathcal N|/\delta)}{n}}
 \le B\sqrt{\frac{2\Lambda_n}{n}}.
\end{equation}
For any $\theta\in\Theta$ with nearest net point $\theta_0$,
\begin{align}
|A_n(\theta)-A(\theta)|
 &\le |A_n(\theta)-A_n(\theta_0)|
      + |A_n(\theta_0)-A(\theta_0)|
      + |A(\theta_0)-A(\theta)|
 \le \frac{2}{\sqrt n}+B\sqrt{\frac{2\Lambda_n}{n}}.
\end{align}
Hence
\begin{equation}
\label{eq:An-uniform}
\sup_{\theta\in\Theta}
 |A_n(\theta)-A(\theta)|
 \le \frac{2}{\sqrt n}+\sqrt2\,B\sqrt{\frac{\Lambda_n}{n}}.
\end{equation}

\subsection{Deviation bounds for the partition term}
\label{sec:dev-Cn}

Let
\[
C_n(\theta)
 := \frac1n\sum_{i=1}^n e^{T_\theta(u_i,v'_i)},
\]
so that $B_n(\theta) = \log C_n(\theta)$.
The summands lie in $[e^{-B},e^{B}]$, an interval of length at most $e^B$, so Hoeffding's inequality gives, for fixed $\theta$,
\begin{equation}
\Prob\bigl(|C_n(\theta)-C(\theta)|\ge s\bigr)
 \le 2\exp\Bigl(-\frac{2ns^2}{e^{2B}}\Bigr),
\end{equation}
and a union bound over $\mathcal N$ at level $\delta/2$ yields, with probability at least $1-\delta/2$,
$\max_{\mathcal N}|C_n-C|\le e^B\sqrt{\Lambda_n/(2n)}$.
Since $|e^a-e^b|\le e^B|a-b|$ for $a,b\le B$, discretization adds at most $2e^B/\sqrt n$, so
\begin{equation}
\label{eq:Cn-uniform}
\sup_{\theta\in\Theta} |C_n(\theta)-C(\theta)|
 \le e^B\Bigl(\frac{2}{\sqrt n}+\sqrt{\frac{\Lambda_n}{2n}}\Bigr)=:\Delta^C_n .
\end{equation}

\paragraph{From the partition function to its logarithm.}
Both $C_n(\theta)$ and $C(\theta)$ are always at least $e^{-B}$, by boundedness of the critics. On $[e^{-B},\infty)$ the logarithm is $e^{B}$-Lipschitz, so
\begin{equation}
\label{eq:Bn-uniform}
\sup_{\theta\in\Theta} |B_n(\theta)-B(\theta)|
 \le e^B\Delta^C_n
 =\frac{2e^{2B}}{\sqrt n}+\frac{e^{2B}}{\sqrt2}\sqrt{\frac{\Lambda_n}{n}}.
\end{equation}

\subsection{Putting it together}

For all $\theta\in\Theta$,
\begin{align}
\bigl|\widehat I_{\mathrm{DV}}^{(n)}(\theta)
      - I_{\mathrm{DV}}(\theta)\bigr|
 &= |A_n(\theta)-B_n(\theta)
     - (A(\theta) - B(\theta))|
 \le |A_n(\theta)-A(\theta)|
     + |B_n(\theta)-B(\theta)|.
\end{align}
On the intersection of the events in \eqref{eq:An-uniform} and \eqref{eq:Bn-uniform}, which has probability at least $1-\delta$, taking the supremum over $\theta$ gives
\begin{equation}
\sup_{\theta\in\Theta}
 \bigl|\widehat I_{\mathrm{DV}}^{(n)}(\theta)
       - I_{\mathrm{DV}}(\theta)\bigr|
 \le \frac{2+2e^{2B}}{\sqrt n}+\left(\sqrt2 B+\frac{e^{2B}}{\sqrt2}\right)\sqrt{\frac{\Lambda_n}{n}},
\end{equation}
which is \eqref{eq:dv-uniform-bound}.
In particular, if $I_{\mathrm{DV}}(\theta^\star)=I(U;V)$ for some $\theta^\star\in\Theta$, Corollary~\ref{cor:dv-estimator-error} follows.
This establishes Theorem~\ref{thm:dv-uniform-concentration}.
\qed

\section{Linear Gaussian Memories: Stationary Laws and Entropy Production}
\label{app:graph-gaussian}

Here we work out the linear Gaussian case in more detail, making precise the stationary distribution, the entropy production per step, and its dependence on reversibility and on the graph Laplacian spectrum.

\subsection{Model and stationary distribution}

Consider a stable linear-Gaussian memory
\begin{equation}
X_{t+1} = A X_t + \Xi_{t+1}
\end{equation}
on a finite-dimensional space $\mathcal H$ of dimension $d$ (for the graph model, $\mathcal H=\Hz$ and $d=d_m(n_m-1)$), where $\Xi_{t+1}\sim\mathcal N(0,\Sigma)$ is i.i.d.\ Gaussian noise with $\Sigma\succ0$ on $\mathcal H$ and $A$ maps $\mathcal H$ to itself.

\begin{lemma}[Existence and form of stationary distribution]
\label{lem:stationary-existence}
If $\rho(A)<1$ on $\mathcal H$, there exists a unique
stationary distribution $\pi=\mathcal N(0,\Gamma)$ for the
process $(X_t)$, where $\Gamma\succ0$ is the unique solution of the Lyapunov
equation
\begin{equation}
\Gamma = A\Gamma A^\top + \Sigma .
\end{equation}
\end{lemma}

\begin{proof}
Iterating the covariance recursion from any initial covariance $\Gamma_0$ yields
\[
\Gamma_t = A^t \Gamma_0 (A^\top)^t + \sum_{k=0}^{t-1} A^k \Sigma (A^\top)^k.
\]
If $\rho(A)<1$, then $A^t\to 0$ geometrically, and the series converges to
\[\Gamma=\sum_{k\ge0}A^k\Sigma(A^\top)^k\succeq\Sigma\succ0,\]
which solves the Lyapunov equation; uniqueness follows because the difference $\Delta$ of two solutions satisfies $\Delta=A^t\Delta(A^\top)^t\to0$.
A Gaussian law with these moments is invariant. For uniqueness among all stationary laws, let $\varphi_0$ be the initial characteristic function. Independence of innovations gives \[\varphi_t(u)=\varphi_0((A^\top)^t u)\exp\Big[-\tfrac12 u^\top\Big(\sum_{k=0}^{t-1}A^k\Sigma(A^\top)^k\Big)u\Big].\] Since $A^t\to0$, this converges to the characteristic function of $\Normal(0,\Gamma)$ for every initial law. Any invariant law must equal this limit.
\end{proof}

For the graph model, $L\otimes I_{d_m}$ restricted to $\Hz$ has eigenvalues $\lambda_k$, $k\ge2$, each repeated $d_m$ times, and $A$ has eigenvalues $1-\eta\lambda_k$.
Thus $\rho(A|_{\Hz})<1$ if and only if $0<\eta<2/\lambda_{n_m}$; Assumption~\ref{assump:graph-memory} imposes the stronger $\eta\le1/\lambda_{n_m}$.

\subsection{Pair covariances and reversibility}

The joint law of $(X_t,X_{t+1})$ under stationarity is Gaussian with mean zero and covariance
\[
S
=
\begin{pmatrix}
\Gamma & \Gamma A^\top \\
A\Gamma & \Gamma
\end{pmatrix}.
\]
Indeed, $\mathrm{Cov}(X_t,X_t)=\Gamma$,
\[\mathrm{Cov}(X_t,X_{t+1}) = \E[X_t X_{t+1}^\top] = \E[X_t(A X_t+\Xi_{t+1})^\top] = \Gamma A^\top,\]
and $\mathrm{Cov}(X_{t+1},X_{t+1})=\Gamma$ by stationarity.
The time-reversed pair $(X_{t+1},X_t)$ has covariance
\[
S_{\mathrm{rev}}
=JSJ=
\begin{pmatrix}
\Gamma & A\Gamma \\
\Gamma A^\top & \Gamma
\end{pmatrix},
\qquad
J=\begin{pmatrix}0&I\\I&0\end{pmatrix}.
\]
The pair law is exchangeable, i.e.\ the chain is reversible with respect to $\pi$, if and only if $S=S_{\mathrm{rev}}$, i.e.\ $A\Gamma=\Gamma A^\top$.
In particular, if $A$ is symmetric and commutes with $\Gamma$, as in Assumption~\ref{assump:graph-memory}, the chain is reversible.

\subsection{Entropy production per step}

\begin{proposition}[Exact stationary entropy production]
\label{prop:stationary-ep}
In stationarity, the per-step entropy production $\sigma_{\mathrm{ss}}:=\sigma_t$ of Proposition~\ref{prop:per-step} equals each of
\begin{align}
\label{eq:stationary-ep}
\sigma_{\mathrm{ss}}
&=\tfrac12\tr\bigl(S_{\mathrm{rev}}^{-1}S\bigr)-d \\
\label{eq:stationary-ep-D}
&=\tfrac12\tr\bigl(\Sigma^{-1}(\mathcal DA^\top-A\mathcal D)\bigr),
\qquad \mathcal D:=A\Gamma-\Gamma A^\top .
\end{align}
Moreover $\sigma_{\mathrm{ss}}=0$ if and only if $\mathcal D=0$, i.e.\ if and only if the chain is reversible with respect to $\pi$.
\end{proposition}

\begin{proof}
\emph{Trace form.}
With $p_t=p_{t+1}=\pi$, $q_t$ is the density of $\Normal(0,S)$ and $\tilde q_t(x,y)=q_t(y,x)$ is the density of $\Normal(0,S_{\mathrm{rev}})$.
$S\succ0$ because its Schur complement is $\Gamma-A\Gamma A^\top=\Sigma\succ0$, and $\det S_{\mathrm{rev}}=\det S$ because $J$ is a permutation.
The Gaussian KL formula
$\KL(\Normal(0,S_1)\Vert\Normal(0,S_2))=\tfrac12\bigl(\tr(S_2^{-1}S_1)-k+\log(\det S_2/\det S_1)\bigr)$ with $k=2d$ gives \eqref{eq:stationary-ep}.

\emph{Transition form.}
Alternatively, since the boundary terms cancel in stationarity, $\sigma_{\mathrm{ss}}=\E_\pi[\log k(X_{t+1}\mid X_t)-\log k(X_t\mid X_{t+1})]$, the expected log-ratio of forward and backward transition densities, with $k(y\mid x)=\Normal(y;Ax,\Sigma)$.
Then
\[
\sigma_{\mathrm{ss}}=\tfrac12\E\bigl[(X_t-AX_{t+1})^\top\Sigma^{-1}(X_t-AX_{t+1})\bigr]-\tfrac12\E\bigl[(X_{t+1}-AX_t)^\top\Sigma^{-1}(X_{t+1}-AX_t)\bigr].
\]
The second expectation is $\tr(\Sigma^{-1}\Sigma)=d$.
Using the pair moments, $\E[(X_t-AX_{t+1})(X_t-AX_{t+1})^\top]=\Gamma-\Gamma A^\top A^\top-AA\Gamma+A\Gamma A^\top$.
Substituting $\Gamma=\Sigma+A\Gamma A^\top$ and simplifying gives
$\tr(\Sigma^{-1}(2A\Gamma A^\top-\Gamma A^\top A^\top-AA\Gamma))=\tr\bigl(\Sigma^{-1}(\mathcal DA^\top-A\mathcal D)\bigr)$, which is \eqref{eq:stationary-ep-D}.

\emph{Equality case.}
KL vanishes iff $S=S_{\mathrm{rev}}$, i.e.\ iff $\mathcal D=0$.
\end{proof}

The transition form \eqref{eq:stationary-ep-D} expresses entropy production in terms of the antisymmetric matrix $\mathcal D$, the stationary probability current of the linear chain.
With isotropic noise $\Sigma=\sigma^2I$ it simplifies, using $\mathcal D^\top=-\mathcal D$, to
\begin{equation}
\label{eq:stationary-ep-iso}
\sigma_{\mathrm{ss}}=-\frac{1}{\sigma^2}\tr(A\mathcal D)=\frac{1}{\sigma^2}\tr\bigl(A(\Gamma A^\top-A\Gamma)\bigr).
\end{equation}

\subsection{Symmetric and antisymmetric parts; topology dependence}

Let $A = A_s + A_a$ with
\(
A_s := \tfrac12(A+A^\top)
\)
and
\(
A_a := \tfrac12(A-A^\top)
\)
the symmetric and antisymmetric parts.
For the graph model, diagonalizing $L = U\Lambda U^\top$ shows that
\[
A = I - \eta (L\otimes I_{d_m})
  = (U\otimes I_{d_m})
     \bigl(I - \eta(\Lambda\otimes I_{d_m})\bigr)
     (U^\top\otimes I_{d_m})
\]
is symmetric, so $A_a=0$; with noise commuting with $L\otimes I_{d_m}$, $\mathcal D=0$ and $\sigma_{\mathrm{ss}}=0$: the linear Gaussian graph memory with symmetric couplings is time-reversible.

In practice, non-reversibility arises from observation-dependent, non-symmetric updates and from noise that does not commute with the drift.
Proposition~\ref{prop:housekeeping-quadratic} quantifies the first mechanism for a small antisymmetric perturbation.

\begin{proof}[Proof of Proposition~\ref{prop:housekeeping-quadratic}]
Work in the Laplacian eigenbasis of $\Hz$, where $A=M:=\mathrm{diag}(\mu_i)_{i\ge2}$ and the unperturbed stationary covariance is $\Gamma_0=\mathrm{diag}(g_i)$, $g_i=\sigma^2/(1-\mu_i^2)$.
Let $A_\varepsilon=M+\varepsilon K$ with $K^\top=-K$ and write $\Gamma=\Gamma_0+\varepsilon\Gamma_1+O(\varepsilon^2)$.

\emph{First-order covariance.}
The Lyapunov equation at order $\varepsilon$ reads $\Gamma_1=M\Gamma_1M+K\Gamma_0M+M\Gamma_0K^\top$, i.e.\ entrywise
\[
(\Gamma_1)_{ij}(1-\mu_i\mu_j)=K_{ij}(g_j\mu_j-g_i\mu_i).
\]

\emph{First-order current.}
$\mathcal D=A\Gamma-\Gamma A^\top$ has no zeroth-order term, since $M$ and $\Gamma_0$ commute, and
\[
\mathcal D_{ij}=\varepsilon K_{ij}\Bigl[g_i+g_j+\frac{(\mu_i-\mu_j)(g_j\mu_j-g_i\mu_i)}{1-\mu_i\mu_j}\Bigr]+O(\varepsilon^2)
=\varepsilon K_{ij}\,\frac{2\sigma^2}{1-\mu_i\mu_j}+O(\varepsilon^2),
\]
where the bracket simplifies to $2\sigma^2/(1-\mu_i\mu_j)$ after substituting $g_i=\sigma^2/(1-\mu_i^2)$.

\emph{Entropy production.}
By \eqref{eq:stationary-ep-iso}, $\sigma_{\mathrm{ss}}=-\sigma^{-2}\tr(A_\varepsilon\mathcal D)=-\sigma^{-2}\bigl(\tr(M\mathcal D)+\varepsilon\tr(K\mathcal D)\bigr)$.
Since $\mathcal D$ is antisymmetric, its diagonal vanishes and $\tr(M\mathcal D)=\sum_i\mu_i\mathcal D_{ii}=0$ exactly.
Hence
\[
\sigma_{\mathrm{ss}}=-\frac{\varepsilon}{\sigma^2}\sum_{i,j}K_{ij}\mathcal D_{ji}
=\frac{\varepsilon}{\sigma^2}\sum_{i,j}K_{ij}\mathcal D_{ij}
=2\varepsilon^2\sum_{i\neq j}\frac{K_{ij}^2}{1-\mu_i\mu_j}+O(\varepsilon^3).
\]

\emph{Bounds.}
For $i\neq j$ with $i,j\ge2$, $\mu_i\mu_j$ ranges between $\mu_{n_m-1}\mu_{n_m}$ and $\mu_2\mu_3$, which gives \eqref{eq:housekeeping-bounds} with $\sum_{i\ne j}K_{ij}^2=\|K\|_F^2$.
\end{proof}

\paragraph{Interpretation.}
The weight $1/(1-\mu_i\mu_j)$ is largest for pairs of slow modes.
For small $\eta$ it is approximately $1/(\eta(\lambda_i+\lambda_j))$, so a circulation of fixed Frobenius norm coupling the two slowest non-uniform modes costs roughly $(\lambda_{n_m-1}+\lambda_{n_m})/(\lambda_2+\lambda_3)$ times more entropy per step than one coupling the two fastest modes.
The dependence is inverse in the small-step regime, with the coefficient bounds in \eqref{eq:housekeeping-bounds} at fixed $\|K\|_F$.
For circulations supported on graph edges, $\|K\|_F$ itself depends on the number of edges carrying circulation, so comparisons across topologies should be made at fixed per-edge circulation strength.
Characterizing that comparison is left open.

\section{Worked example: path-graph memory chain}
\label{app:path-graph}

In this appendix we work out a concrete instance of the topology--entropy
geometry connection in full detail. We specialize to:
\begin{itemize}
  \item a one-dimensional local memory state ($d_m = 1$),
  \item a path graph on $n_m$ sites,
  \item linear Gaussian updates of the form used in
        Section~\ref{sec:topology}, on the deviation-from-consensus subspace.
\end{itemize}
This example makes explicit how the eigenstructure of the graph Laplacian
enters the stationary covariance, the entropy dissipation, and the resulting
bounds in terms of $\lambda_2(G)$ and $\lambda_{n_m}(G)$.

\subsection{Path-graph Laplacian and eigenmodes}

Let $G = (V,E)$ be the undirected path graph on $n_m$ vertices
$V = \{1,\dots,n_m\}$, with edges
$E = \{(i,i+1): 1 \le i \le n_m-1\}$.
Its (combinatorial) Laplacian $L \in \R^{n_m \times n_m}$ is
\[
  L_{ij}
  :=
  \begin{cases}
    2, & \text{if } i=j \in \{2,\dots,n_m-1\}, \\
    1, & \text{if } i=j \in \{1,n_m\}, \\
   -1, & \text{if } |i-j|=1, \\
    0, & \text{otherwise.}
  \end{cases}
\]
This is the Laplacian with free (Neumann-type) ends.
It admits the eigendecomposition
\[
  L = Q \Lambda Q^\top,
  \qquad Q^\top Q = QQ^\top = I_{n_m},\qquad
  \Lambda = \mathrm{diag}(\lambda_1,\dots,\lambda_{n_m}),
\]
with eigenvalues
\begin{equation}
\label{eq:path-lambda}
  \lambda_k
  = 2\Bigl(1 - \cos \frac{\pi (k-1)}{n_m}\Bigr),
  \qquad k = 1,\dots,n_m,
\end{equation}
and eigenvectors with entries
\begin{equation}
\label{eq:path-eigvecs}
  Q_{jk}
  = c_k
    \cos\Bigl( \frac{\pi (k-1)(j-\tfrac12)}{n_m} \Bigr),
  \qquad 1 \le j,k \le n_m,
  \qquad c_1=\frac{1}{\sqrt{n_m}},\quad c_k=\sqrt{\frac{2}{n_m}}\ (k\ge2).
\end{equation}
To check \eqref{eq:path-lambda}, note that for an interior vertex the cosine addition formula gives $(LQ_{\cdot k})_j=2Q_{jk}-Q_{j-1,k}-Q_{j+1,k}=2(1-\cos\frac{\pi(k-1)}{n_m})Q_{jk}$, and the half-integer phase $j-\tfrac12$ makes the same identity hold at the free endpoints.
The smallest and largest eigenvalues satisfy
\[
  \lambda_1=0,\qquad
  \lambda_2
   = 2\Bigl(1 - \cos \frac{\pi}{n_m}\Bigr)
   \sim \frac{\pi^2}{n_m^2},
  \qquad
  \lambda_{n_m}
   = 2\Bigl(1 + \cos \frac{\pi}{n_m}\Bigr)
   < 4.
\]
In particular, the algebraic connectivity of the path is $\lambda_2(G)=2(1-\cos(\pi/n_m))$.
For comparison, $2(1-\cos(\pi k/(n_m+1)))$ with sine eigenvectors is the spectrum of the \emph{Dirichlet} path Laplacian, with both ends pinned to zero; that operator has no zero eigenvalue and is distinct from the Laplacian defined above.

\subsection{Linear Gaussian memory dynamics}

We consider the linearized memory dynamics without explicit observation
dependence, on the deviation-from-consensus subspace $\Hz=\mathbf 1^\perp$:
\begin{equation}
\label{eq:lin-dyn}
  M_{t+1}
  = A M_t + \Xi_{t+1},
  \qquad
  A := I_{n_m} - \eta L,
\end{equation}
where $\eta > 0$ is a step size and the noise
$(\Xi_t)_{t \ge 1}$ is i.i.d.\ Gaussian,
\[
  \Xi_t \sim \Normal(0,\sigma^2 \Pi_{\Hz}),\qquad \Pi_{\Hz}=I-\tfrac1{n_m}\mathbf 1\mathbf 1^\top,
\]
independent of $M_0\in\Hz$.

\paragraph{Stability condition.}
The eigenvalues of $A$ are
\[
  \mu_k := 1 - \eta \lambda_k,
  \qquad k=1,\dots,n_m,
\]
with $\mu_1=1$ on the consensus direction, which is excluded by working on $\Hz$.
On $\Hz$,
\(
  \rho(A|_{\Hz}) = \max_{k\ge2} |1 - \eta \lambda_k|,
\)
and a unique stationary Gaussian law exists if and only if
\begin{equation}
\label{eq:eta-stability}
  |1 - \eta \lambda_k| < 1
  \quad \forall k\ge2
  \quad\Longleftrightarrow\quad
  0 < \eta < \frac{2}{\lambda_{n_m}}.
\end{equation}
We assume the stronger $0<\eta\le1/\lambda_{n_m}$ (for instance $\eta\le1/4$), so that $0\le\mu_k<1$ for $k\ge2$.

\paragraph{Diagonalization.}
Using $L = Q\Lambda Q^\top$, we may write
\[
  A = I_{n_m} - \eta L
    = Q (I_{n_m} - \eta \Lambda) Q^\top
    = Q \widetilde\Lambda Q^\top,
  \qquad
  \widetilde\Lambda
  := \mathrm{diag}(\mu_1,\dots,\mu_{n_m}).
\]
Define the rotated coordinates
\[
  X_t := Q^\top M_t,
  \qquad
  \Xi'_t := Q^\top \Xi_t.
\]
Then $X_t^{(1)}=0$ on $\Hz$, and the remaining coordinates evolve as
\begin{equation}
\label{eq:mode-dyn}
  X_{t+1}^{(k)}
  = \mu_k X_t^{(k)} + \Xi_{t+1}^{\prime (k)},
  \qquad k = 2,\dots,n_m,
\end{equation}
with independent Gaussian noises
\(
  \Xi_{t}^{\prime (k)} \sim \Normal(0,\sigma^2)
\),
since $Q$ is orthonormal and the transformed covariance is diagonal: $Q^\top\Pi_{\Hz}Q=\mathrm{diag}(0,1,\dots,1)$.
Thus each non-uniform eigenmode evolves as an independent AR(1) process.

\subsection{Stationary law and mode variances}

For each mode \eqref{eq:mode-dyn}, $k\ge2$, the stationary variance is the unique
solution $\gamma_k$ of
\[
  \gamma_k
  = \E\bigl[(X^{(k)}_{t+1})^2\bigr]
  = \mu_k^2 \E\bigl[(X^{(k)}_t)^2\bigr] + \sigma^2
  = \mu_k^2 \gamma_k + \sigma^2,
\]
which yields
\begin{equation}
\label{eq:gamma-k}
  \gamma_k
  = \frac{\sigma^2}{1 - \mu_k^2}
  = \frac{\sigma^2}
         {1 - (1 - \eta\lambda_k)^2}
  = \frac{\sigma^2}
         {2\eta\lambda_k - \eta^2 \lambda_k^2}.
\end{equation}
Define the diagonal matrix
\(
  \Gamma_X := \mathrm{diag}(0,\gamma_2,\dots,\gamma_{n_m})
\);
the stationary covariance of $M_t$ is
\begin{equation}
\label{eq:Gamma-def}
  \Gamma
  := \E_\pi[M_t M_t^\top]
  = Q \Gamma_X Q^\top,
\end{equation}
where $\pi = \Normal(0,\Gamma)$ is the unique stationary Gaussian law on $\Hz$.
Note that \eqref{eq:gamma-k} directly reflects the spectrum of the path
graph: low-frequency modes (small $\lambda_k$) have larger variance, and
high-frequency modes (large $\lambda_k$) are damped.
The Fiedler mode $k=2$ carries the largest variance, $\gamma_2\sim\sigma^2n_m^2/(2\pi^2\eta)$.

\subsection{Entropy dissipation in mode coordinates}

Recall from Section~\ref{sec:topology} that the
\emph{entropy dissipation} at time $t$ is
\[
  \ED_t
  := \Ent(\mu_t \Vert \pi) - \Ent(\mu_{t+1} \Vert \pi) \;\ge\; 0,
\]
where $\mu_t$ denotes the law of $M_t$, and that for this reversible chain it equals the per-step path-space entropy production (Proposition~\ref{prop:reversible-ep}).
We compute $\ED_t$ explicitly when $\mu_t$ is Gaussian with mean
$m_t := \E[M_t]\in\Hz$ and covariance $\Gamma$ equal to the stationary covariance.

\paragraph{Relative entropy for Gaussians with common covariance.}
Let $\pi = \Normal(0,\Gamma)$ and
$\mu_t = \Normal(m_t,\Gamma)$ on $\Hz$.
The Kullback--Leibler divergence is
\begin{equation}
\label{eq:kl-gauss}
  \Ent(\mu_t \Vert \pi)
  = \KL\bigl(\Normal(m_t,\Gamma)\Vert \Normal(0,\Gamma)\bigr)
  = \frac{1}{2} m_t^\top \Gamma^{+} m_t,
\end{equation}
with $\Gamma^+$ the pseudo-inverse (the inverse on $\Hz$).
Since the dynamics \eqref{eq:lin-dyn} is linear with zero-mean noise,
the mean satisfies
\(
  m_{t+1} = A m_t,
\)
while the covariance remains equal to $\Gamma$.
Using \eqref{eq:kl-gauss}, entropy dissipation is therefore
\begin{align}
  \ED_t
  &= \frac{1}{2} m_t^\top \Gamma^{+} m_t
     - \frac{1}{2} m_{t+1}^\top \Gamma^{+} m_{t+1}
  = \frac{1}{2}
     \Bigl(
       m_t^\top \Gamma^{+} m_t
       - m_t^\top A^\top \Gamma^{+} A m_t
     \Bigr).
\end{align}

\paragraph{Diagonalization in eigenbasis.}
Write the mean in mode coordinates
\(
  \tilde m_t := Q^\top m_t
\),
so that $m_t = Q \tilde m_t$ and $\tilde m_t^{(1)}=0$.
Using \eqref{eq:Gamma-def} we have
\(
  \Gamma^{+} = Q \Gamma_X^{+} Q^\top
\),
and $A = Q \widetilde\Lambda Q^\top$.
Hence
\begin{align}
  m_t^\top \Gamma^{+} m_t
  &= \tilde m_t^\top \Gamma_X^{+} \tilde m_t
   = \sum_{k=2}^{n_m} \gamma_k^{-1} (\tilde m_t^{(k)})^2, \\
  m_{t+1}
  &= A m_t
   = Q \widetilde\Lambda Q^\top Q \tilde m_t
   = Q \widetilde\Lambda \tilde m_t, \\
  m_{t+1}^\top \Gamma^{+} m_{t+1}
  &= \tilde m_t^\top \widetilde\Lambda^\top
     \Gamma_X^{+}
     \widetilde\Lambda \tilde m_t
   = \sum_{k=2}^{n_m}
       \mu_k^2 \gamma_k^{-1} (\tilde m_t^{(k)})^2.
\end{align}
Subtracting gives
\begin{equation}
\label{eq:ED-mode}
  \ED_t
  = \frac{1}{2}
    \sum_{k=2}^{n_m}
      (1 - \mu_k^2)\,\gamma_k^{-1}\,
      (\tilde m_t^{(k)})^2.
\end{equation}
Using the explicit form \eqref{eq:gamma-k},
\(
  \gamma_k^{-1}
  = (1 - \mu_k^2)/\sigma^2,
\)
we obtain the compact expression
\begin{equation}
\label{eq:ED-mode-simplified}
  \ED_t
  = \frac{1}{2\sigma^2}
    \sum_{k=2}^{n_m}
      (1 - \mu_k^2)^2
      (\tilde m_t^{(k)})^2.
\end{equation}

\subsection{Bounds in terms of Laplacian eigenvalues}

We now relate \eqref{eq:ED-mode} and \eqref{eq:ED-mode-simplified} to the spectrum of $L$.
Recall that
\(
  \mu_k = 1 - \eta \lambda_k
\),
so
\[
  1 - \mu_k^2
  = 1 - (1 - \eta\lambda_k)^2
  = 2\eta\lambda_k - \eta^2\lambda_k^2
  = \eta\lambda_k\bigl(2 - \eta\lambda_k\bigr).
\]

\paragraph{Relative to the current relative entropy.}
From \eqref{eq:ED-mode} and $\Ent_t=\tfrac12\sum_{k\ge2}\gamma_k^{-1}(\tilde m_t^{(k)})^2$, and since $1-\mu_k^2$ is increasing in $\lambda_k$ on $[0,1/\eta]$,
\begin{equation}
\label{eq:ED-ent-path}
\eta\lambda_2(2-\eta\lambda_2)\,\Ent_t\ \le\ \ED_t\ \le\ \eta\lambda_{n_m}(2-\eta\lambda_{n_m})\,\Ent_t,
\end{equation}
which is Theorem~\ref{thm:topology-entropy} for the path graph.

\paragraph{Relative to the Euclidean size of the mean.}
Under the condition $\eta\le1/\lambda_{n_m}$, $0 < \eta\lambda_k \le 1$ for all $k\ge2$, hence
\[
  1\le 2 - \eta\lambda_{n_m}
      \le 2 - \eta\lambda_k
      \le 2 - \eta\lambda_2 < 2.
\]
Define
\[
  \alpha_{\min}
  := \min_{k\ge2} (2 - \eta\lambda_k)
     = 2 - \eta\lambda_{n_m},
  \qquad
  \alpha_{\max}
  := \max_{k\ge2} (2 - \eta\lambda_k)
     = 2 - \eta\lambda_2.
\]
Then for all $k\ge2$,
\(
  \eta\lambda_k \alpha_{\min}
  \le 1 - \mu_k^2
  \le \eta\lambda_k \alpha_{\max}.
\)
Substituting into \eqref{eq:ED-mode-simplified} gives
\begin{align}
  \ED_t
  &\ge \frac{\eta^2 \alpha_{\min}^2}{2\sigma^2}
      \sum_{k=2}^{n_m}
        \lambda_k^2
        (\tilde m_t^{(k)})^2,
  \qquad
  \ED_t
  \le \frac{\eta^2 \alpha_{\max}^2}{2\sigma^2}
      \sum_{k=2}^{n_m}
        \lambda_k^2
        (\tilde m_t^{(k)})^2.
\end{align}
Using that $\lambda_2 \le \lambda_k \le \lambda_{n_m}$ for all $k\ge2$, that $\tilde m_t^{(1)}=0$, and that
$Q$ is orthonormal,
\[
  \lambda_2^2 \|m_t\|_2^2
  \le \sum_{k=2}^{n_m}
         \lambda_k^2 (\tilde m_t^{(k)})^2
  \le \lambda_{n_m}^2 \|m_t\|_2^2 .
\]
Hence we obtain the explicit inequalities
\begin{equation}
\label{eq:ED-laplace-bounds}
  c_1 \lambda_2^2 \|m_t\|_2^2
  \;\le\; \ED_t
  \;\le\;
  c_2 \lambda_{n_m}^2 \|m_t\|_2^2,
  \qquad
  c_1 := \frac{\eta^2 \alpha_{\min}^2}{2\sigma^2},
  \quad
  c_2 := \frac{\eta^2 \alpha_{\max}^2}{2\sigma^2}.
\end{equation}
So \eqref{eq:ED-laplace-bounds} provides a concrete instance of
the topology--dissipation trade-off of Section~\ref{sec:topology}: for fixed
mean displacement $\|m_t\|_2^2$, entropy dissipation per step is controlled between
constants times $\lambda_2(G)^2$ and $\lambda_{n_m}(G)^2$.

\paragraph{Small-step limit.}
For small $\eta$, we have
\(
  1 - \mu_k^2
  = 2\eta\lambda_k + O(\eta^2),
\)
so to leading order
\[
  \ED_t
  = \frac{2\eta^2}{\sigma^2}
    \sum_{k=2}^{n_m}
      \lambda_k^2 (\tilde m_t^{(k)})^2
    + O(\eta^3).
\]
At fixed mean displacement, entropy dissipation therefore scales quadratically in $\eta$ and quadratically
in the Laplacian eigenvalues; relative to the current relative entropy, \eqref{eq:ED-ent-path} shows it scales linearly in $\eta\lambda_k$.
The two scalings are consistent: $\Ent_t$ itself weights each mode by $\gamma_k^{-1}\propto\eta\lambda_k$.
Both readings reinforce the interpretation of $\lambda_k$ as setting the ``stiffness'' of the corresponding memory mode.

\paragraph{Connection to \SymMem{} architectures.}
In the basic \SymMem{} implementation, the symmetric kernel acts on token positions, and the slots interact through attention, which generally couples all of them (Section~\ref{sec:symmem-bridge}).
The path graph is therefore the right model when the linearized slot coupling is nearest-neighbour along a linear order, and for chain-structured recursions over positions.
In that case the worked example above describes a ``flat'' chain topology: each non-uniform eigenmode of the memory index
behaves as an independent AR(1) process with stiffness proportional to the
corresponding Laplacian eigenvalue, the slowest non-uniform mode relaxes on a time scale of order $n_m^2/(\pi^2\eta)$, and the entropy dissipation
bounds \eqref{eq:ED-ent-path}--\eqref{eq:ED-laplace-bounds} quantify how strongly the topology
constrains the rate at which structured memory states can be updated.

More general topologies (trees, grids, expanders, or fractal graphs) simply
replace the path-graph spectrum $\{\lambda_k\}$ with the eigenvalues of the
corresponding Laplacian. The same diagonalization and Ornstein--Uhlenbeck mode analysis go
through unchanged, so the qualitative picture persists: sparse, low-gap
topologies may support slowly relaxing modes; the leading-order circulation weights depend on the coupled mode pairs and their contraction factors. This is a spectral characterization within the stipulated graph model, not an identification of the full nonlinear memory geometry with the Laplacian spectrum.

\paragraph{Numerical verification.}
For $n_m=7$ we verified numerically that \eqref{eq:path-lambda}--\eqref{eq:path-eigvecs} reproduce the eigendecomposition of $L$, that $\Gamma$ in \eqref{eq:Gamma-def} solves the Lyapunov equation on $\Hz$, that \eqref{eq:ED-ent-path} holds for $2000$ random means in $\Hz$, and that \eqref{eq:ED-mode-simplified} matches a direct computation.
By Monte Carlo with $4\times10^5$ trajectories we also verified the identity \eqref{eq:reversible-ep} for a scalar AR(1) chain started out of equilibrium, and the stationary-EP formulas \eqref{eq:stationary-ep}--\eqref{eq:stationary-ep-D} for a random non-symmetric $A\in\R^{3\times3}$.
For Section~\ref{sec:symmem-bridge} we verified that a symmetric $A$ gives zero stationary entropy production, that the trajectory estimator \eqref{eq:symmem-stationary-ep} matches the exact value, that the tested finite perturbations of strengths $0.02$--$0.1$ happened to satisfy the interval given by the outer expressions in \eqref{eq:antisym-bounds} (not a proof of a finite-perturbation bound), the tracking formula \eqref{eq:tracking-ep} by Monte Carlo, and the two-filter identities of Proposition~\ref{prop:two-filter} exactly.
The expansion \eqref{eq:housekeeping-quadratic} agrees with the exact formula to within $0.2\%$ at $\varepsilon=10^{-2}$ and $0.02\%$ at $\varepsilon=3\times10^{-3}$ for a random antisymmetric $K\in\R^{5\times5}$.

\section{Thermodynamic uncertainty relations for memory currents}
\label{app:tur}

This appendix sketches how thermodynamic uncertainty relations (TURs) for Markov processes
apply to currents defined on learned memory dynamics, and states their scope precisely.
We rely on existing TUR results from stochastic thermodynamics \citep{barato-seifert2015,gingrich2016,proesmans-vdb2017,seifert2012}.

\subsection{Currents on memory trajectories}

Consider the memory Markov chain $\{M_t\}_{t\ge 0}$ on state space $\mathcal M$, driven by observations as in Section~\ref{sec:entropy-stability}.
For simplicity assume that, after conditioning on a fixed observation protocol, the memory dynamics
admit a unique stationary distribution $\pi$ and that the path measure satisfies local detailed balance
in the sense of \citet{maes2021}.

A \emph{time-integrated current} is a functional of the trajectory of the form
\begin{equation}
  J_T
  \;=\; \sum_{t=0}^{T-1} j(M_t,M_{t+1}),
    \label{eq:def-JT}
\end{equation}
where $j:\mathcal M\times\mathcal M\to\R$ is antisymmetric:
$j(m,m') = -j(m',m)$.
In the discrete-state case, $j$ can be defined on edges of the transition graph; in the continuous-state case one works with suitably regular antisymmetric functions of increments.

\paragraph{Gradient currents versus cycle currents.}
If $j$ is a gradient, $j(m,m')=g(m')-g(m)$, then $J_T=g(M_T)-g(M_0)$ and $\E_\pi J_T=0$ in stationarity.
This includes signed counts of transitions into versus out of a reference region, such as moving toward versus away from $\mathcal T_\delta$, which are therefore unable to carry a nonzero stationary mean.
Currents with nonzero stationary mean require cycles in the coarse-grained transition structure.
By Remark~\ref{rem:zero-ep} such circulation exists only in non-reversible dynamics, with positive housekeeping entropy production.
Examples include:
\begin{itemize}
  \item a net circulation $R_1\to R_2\to R_3\to R_1$ among coarse memory regions, e.g.\ a retrieve--integrate--validate cycle;
  \item an ``evidence accrual'' current that increments when a memory update improves alignment with a target label along a directed processing loop and decrements when the loop runs backward;
  \item a validator current that tracks signed, cyclic revisions of a calibrated consistency score, as opposed to its net change, which is a gradient.
\end{itemize}
We denote the stationary mean and variance of $J_T$ by
\[
  \langle J_T\rangle
  := \E_\pi[J_T],
  \qquad
  \Var_\pi(J_T),
\]
where the expectation is taken over trajectories initialized from stationarity.

\subsection{Entropy production and TUR}

Let $\mathbb P_T$ and $\widetilde{\mathbb P}_T$ denote the forward and time-reversed path measures on trajectories of length $T$, as in Definition~\ref{def:reverse}.
The (dimensionless) total entropy production over $T$ steps is
\begin{equation}
  \Delta S_T
  \;=\; \KL\bigl(\mathbb P_T \,\Vert\, \widetilde{\mathbb P}_T\bigr),
\end{equation}
the path-space functional of Section~\ref{sec:setup}.
In steady state, Proposition~\ref{prop:per-step} gives
\(
  \Delta S_T = T \,\sigma_{\mathrm{ss}},
\)
where $\sigma_{\mathrm{ss}}\ge 0$ is the stationary entropy production rate per step.

For a stationary, time-homogeneous, irreducible finite-state continuous-time Markov jump process with finite positive EP and a time-integrated antisymmetric jump current $J_T$ of nonzero mean and finite variance, the finite-time thermodynamic uncertainty relation states
\begin{equation}
  \frac{\Var(J_T)}{\langle J_T\rangle^2}
  \;\ge\; \frac{2}{\Delta S_T}
  \label{eq:tur-generic}
\end{equation}
in units with $k_B=1$, where $\Delta S_T$ is the mean total entropy production over the observation time \citep{barato-seifert2015,gingrich2016,horowitz-gingrich2017}.
Equivalently, with $\Delta S_T=T\sigma_{\mathrm{ss}}$,
\begin{equation}
  \frac{\Var(J_T)}{T}
  \;\ge\; \frac{2\,\langle J_T\rangle^2}{T^2\,\sigma_{\mathrm{ss}}}.
\end{equation}
Thus the signal-to-noise ratio of any time-integrated current is fundamentally limited by the total entropy production: achieving small relative variance for $J_T$ at fixed mean requires either long integration time $T$ or large $\Delta S_T$; conversely, given a fixed EP budget, the precision of $J_T$ cannot be made arbitrarily high.

\paragraph{Scope.}
The memory process of this paper is a discrete-time Markov chain.
For discrete-time chains, \eqref{eq:tur-generic} can fail and must be replaced by a weaker discrete-time relation \citep{proesmans-vdb2017}.
For example, on a three-state ring with clockwise probability $p=0.9$ and counterclockwise probability $q=0.1$, the stationary distribution is uniform. For a single step the oriented current is $\pm1$ with these probabilities, so $\Var(J)/(\E J)^2=0.5625$, whereas $2/\Delta S=2/[(p-q)\log(p/q)]\approx1.138$. Thus the continuous-time form fails even for this stationary discrete chain.
We therefore apply \eqref{eq:tur-generic} only to memory dynamics that admit a continuous-time jump description, provided the continuous-time hypotheses are established. A small-step limit alone does not establish these hypotheses; otherwise the result is only a qualitative guide.
The proofs of \eqref{eq:tur-generic} rely on large-deviation principles for Markov processes and convexity properties of tilted generators; we refer to \citet{gingrich2016} and references therein, and treat \eqref{eq:tur-generic} as an imported tool.

\subsection{Interpreting TUR in the memory setting}

To connect \eqref{eq:tur-generic} to the discussion in Section~\ref{sec:geometry-hallucination}, choose $J_T$ to be a \emph{correction current}: a cycle current that measures a systematic, directed process of error correction in memory, such as repeated evidence integration around a validate--revise loop.
Gradient-type quantities, such as the net change in a validity score, are not suitable, because their stationary mean is zero.

TUR then implies that if the memory process operates far from equilibrium (large $\sigma_{\mathrm{ss}}$), it may sustain a directed correction current with non-trivial mean and modest relative fluctuations, at an entropic cost.
In qualitative terms:
\begin{itemize}
  \item High entropy production allows the system to sustain fast, precise directed correction (large $|\langle J_T\rangle|$ with controlled relative variance), but it requires strongly non-reversible driving.
        The discrete-time modal calculation in Proposition~\ref{prop:housekeeping-quadratic} is a separate result and does not imply this continuous-time bound.
  \item Low entropy production (near-reversible dynamics) raises the lower bound $2/\Delta S_T$ on the relative variance of any current. A near-reversible memory can therefore sustain a directed correction process only with large relative fluctuations or over long horizons.
\end{itemize}
Equation~\eqref{eq:tur-generic}, within its scope, formalizes a trade-off:
\begin{quote}
  For a fixed entropy budget $\Delta S_T$, the precision with which a memory can sustain a directed correction process is fundamentally limited.
  Precise, low-variance systematic correction cannot be obtained at arbitrarily low entropy production.
\end{quote}
This is a statement about the cost of systematic memory processes.
It does not by itself say that low entropy production causes hallucination: a reversible memory near a well-placed equilibrium can be both low-EP and reliable, because it does not need sustained directed currents to stay near $\mathcal M_{\mathrm{valid}}$ (Proposition~\ref{prop:hallucination-tail}).

Time-symmetric architectures with explicit entropy control provide a way to navigate this trade-off.
They might keep $\sigma_{\mathrm{ss}}$ modest where reliability comes from independently verified equilibrium concentration, and aim to shape the topology and IB constraints so that $\mathcal M_{\mathrm{valid}}$ carries most stationary mass, and spend entropy deliberately on the directed correction loops that need it.
A fully rigorous derivation of TUR-type bounds in the discrete-time and graph-structured settings studied here is left to future work.

\begin{proposition}[Imported finite-time TUR for correction currents]
\label{cor:TUR-hallucination}
Suppose the memory dynamics are a stationary time-homogeneous irreducible finite-state continuous-time Markov jump process, with finite positive mean total entropy production $\Delta S_T$, and $J$ is a time-integrated antisymmetric jump current with finite variance and $\E J\ne0$. By \citet{horowitz-gingrich2017},
\begin{equation}
  \frac{\Var(J)}{(\E J)^2}
  \;\ge\; \frac{2}{\Delta S_T}.
\end{equation}
In particular:
\begin{itemize}
  \item If $J$ counts \emph{correct} directed corrections along a processing cycle, then at fixed mean correction rate, reducing entropy production raises the lower bound on the relative variance of $J$.
  \item Any process satisfying these hypotheses that sustains a directed current with relative variance at most $\epsilon^2$ must produce at least $2/\epsilon^2$ units of entropy over the horizon.
\end{itemize}
\end{proposition}

\section{A Rosetta stone between entropy geometry and LLM engineering}
\label{app:rosetta-stone}

For convenience we summarize the mapping between the main mathematical
objects in this paper and common terms in LLM and systems engineering.
The right column states interpretations, not results.

\begin{table}[h]
\centering
\small
\begin{tabularx}{\textwidth}{
  >{\raggedright\arraybackslash}p{0.33\textwidth}
  >{\raggedright\arraybackslash}X
}
\hline
\textbf{Physics / math concept} &
\textbf{LLM / engineering analogue} \\
\hline
Path-space entropy production $\Delta S_T$ &
Irreversibility of the memory trajectory over a session; how distinguishable its forward evolution is from the chosen protocol reversal; not invertibility or semantic drift. \\

Per-step entropy production $\sigma_t$ &
Irreversibility cost of a single memory update; a candidate regularization target. \\

Stationary entropy production rate $\sigma_{\mathrm{ss}}$ &
Long-run cost per step of sustained, directed memory processes (housekeeping); the steady-state ``cost of circulation'' for the memory stack. \\

Relaxation entropy production (reversible case) &
Excess entropy released as an out-of-equilibrium memory state (e.g.\ after a surprising input) settles back. \\

Reversibility / detailed balance &
Statistical time symmetry of memory updates, distinct from invertibility and traceability. \\

Forward / reversed path measures $(\mathbb P_T,\widetilde{\mathbb P}_T)$ &
Actual rollouts of a conversation's memory versus the same dynamics run backward under the reversed input sequence. \\

Protocol divergence $D_T(o\Vert o')$ &
Sensitivity of the memory trajectory to prompt, retrieval, or tool-output perturbations. \\

Information bottleneck objective $\Lib$ or $\LsymIB$ &
Capacity allocation between task-relevant features and redundant context; effective memory budget per token. \\

Critic range $B$ in DV estimation &
Why measuring large amounts of stored information is statistically expensive; motivation for small-range critics or contrastive bounds. \\

Graph Laplacian $L$ and spectral gap $\lambda_2(L)$ &
Memory topology and mixing rate: how quickly local edits propagate through the memory graph and form a global ``gist''. \\

Laplacian eigenmodes / diffusion on graphs &
Global memory patterns (topics, schemas) emerging from local attention and update rules. \\

Concentration inequalities (Poincar\'e, Gaussian / log-Sobolev) &
Concentration of specified distance observables about their mean under the stated law; calibration is separate. \\

Thermodynamic uncertainty relation (TUR) &
Under the imported continuous-time hypotheses: relative precision of directed currents is constrained by the EP budget; not a general discrete memory guarantee. \\

Antisymmetric update Jacobian $A_a$ &
Linear isotropic circulation proxy; use noise whitening and a full norm constraint for the exact bound. \\

Lag $d_t$ behind $m^\star_o$ &
How far memory trails what current evidence supports; the entropic cost of keeping up with changing context. \\

Two-filter smoother $\mu^-+\mu^+$ &
Bidirectional re-reading of context; available at training time or within a turn, not as an online memory update. \\

Valid memory set $\mathcal M_{\mathrm{valid}}$ &
Hypothesized task-dependent region defined by a specified validity functional; validator approval need not establish correctness. \\

Drift away from $\mathcal M_{\mathrm{valid}}$ (exit from $\mathcal T_\delta$) &
Candidate diagnostic of departures from the stipulated valid region; empirical relation to hallucination is untested. \\
\hline
\end{tabularx}
\caption{Heuristic correspondence between the entropy-geometric objects used in this paper and common LLM / systems-engineering terminology.}
\end{table}

\clearpage
\section{Notes on manuscript development and corrections}
\label{app:development-notes}

The first circulated draft is dated December 11, 2025. The present manuscript incorporates mathematical revisions and AI-assisted independent reviews completed on November 28, 2026. The following record is retained for transparency. The mathematical statements and assumptions in the preceding sections govern the results.

\subsection*{Development history}
\textbf{Version 1 (December 11, 2025).} Initial framework connecting path-space entropy production, symmetric information bottlenecks, and graph-structured learned memory.

\textbf{Version 2.} Replaced the degenerate Bayesian backward comparator with the protocol-reversal measure of Definition~\ref{def:reverse}, following \citet{crooks1999,seifert2005}. Distinguished relaxation from stationary housekeeping EP, and corrected the proof and scope issues summarized below.

\textbf{Version 3.} Added Section~\ref{sec:symmem-bridge}: residual Gaussian transition formulas, the stationary estimator, the isotropic reversibility criterion, the moving-evidence tracking example, and the exact two-filter decomposition. Corrected the description of \SymMem{} slot coupling.

\textbf{Version 4 (November 28, 2026).} Scoped the mean-shift, reversibility, concentration, and estimation claims precisely; established the sharp one-sided Gaussian entropy-contraction result and the exact stationary EP bounds under a noise-whitened spectral-norm constraint; strengthened counterexamples, numerical checks, and prior-art attribution. The final presentation pass consolidated development commentary in this appendix.

\subsection*{Technical correction record}
\begin{itemize}
\setlength{\itemsep}{2pt}
\setlength{\parsep}{0pt}
  \item \textbf{Path-space comparator and protocol divergence.} The initial Bayesian backward kernel, started at the final marginal and read in forward order, reproduced the forward law exactly, making KL identically zero and the associated stability bounds vacuous. Appendix~\ref{app:ep-proofs} gives the telescoping calculation. Definition~\ref{def:reverse} instead compares distinct protocol laws. The former ``relative entropy production'' comparing two forward protocols is now explicitly distinguished from $\Delta S_T$.
  \item \textbf{Pinsker inequality.} The original pointwise argument used $(f-1)^2/f\ge\tfrac12(f-1)^2$, which holds only for $0<f\le2$. Appendix~\ref{app:pinsker} provides the binary reduction proof with the correct constant.
  \item \textbf{Information estimation.} Sub-Gaussian tails of $T_\theta$ alone do not guarantee sub-exponential tails of $e^{T_\theta}$; the Gaussian example gives a log-normal variable. The bounded critic class and uniform parameter-Lipschitz condition in Section~\ref{sec:symmetric-ib} replace that assumption. The empirical optimal-value error needs a factor of one, not two, under realizability. Finite critic attainment is distinguished from approximation of the variational supremum.
  \item \textbf{Graph boundary conditions and zero mode.} The expression $2(1-\cos(\pi k/(n_m+1)))$ with sine eigenvectors applies to the Dirichlet operator, not the free-end path Laplacian. Appendix~\ref{app:path-graph} uses the latter. The consensus mode is removed because noise injected into the unit-eigenvalue direction produces an unbounded random walk.
  \item \textbf{Markov spectrum and stationary covariance.} The initial spectral-gap expression $1-\max_{k\ge2}(1-\eta\lambda_k)^2$ confused the gap of the Markov operator with the decay of the squared linear-mode amplitude. The gap is $\eta\lambda_2$ under the nonnegative-mode assumption. The joint eigenbasis accommodates degeneracies, and the reversed-pair covariance uses the transposed off-diagonal blocks in Appendix~\ref{app:graph-gaussian}.
  \item \textbf{Entropy dissipation.} The initial derivation of a general two-sided sandwich from a log-Sobolev assumption on the discrete Dirichlet form is withdrawn. The exact two-sided result concerns mean shifts, and Gaussian semigroup contraction yields the sharp lower dissipation bound for finite-KL initial laws. The Euclidean-normalized dissipation scales quadratically in $\eta$ at fixed noise variance and displacement, rather than linearly.
  \item \textbf{Stationary circulation.} The original claim that slow modes contribute less to EP, and the proposed direct $\lambda_2$--$\lambda_{\max}$ sandwich, were unsupported. The transition formula \eqref{eq:stationary-ep-D} and expansion \eqref{eq:housekeeping-quadratic} give the inverse modal weighting at small step size. Comparisons require matched circulation magnitude, orientation, and step size; the perturbative coefficient is not a finite-drive guarantee. The exact resolvent bound requires the full whitened spectral norm below one.
  \item \textbf{Gaussian concentration.} Poincar\'e alone does not imply a Gaussian tail. Proposition~\ref{prop:hallucination-tail} uses the Gaussian stationary law and bounds deviations from the mean distance, not semantic validity or hitting times.
  \item \textbf{Symmetric memory.} The original path-graph interpretation of memory slots was inaccurate: the exponential kernel acts on token positions and slot attention is generally dense. The historical one-sided autoregressive approximation in the early companion manuscript is replaced by the two-filter identity of Proposition~\ref{prop:two-filter}. Training symmetry, stochastic reversibility, invertibility, contractivity, and semantic correctness are distinct. Pointwise skew-Jacobian control alone is not a nonlinear detailed-balance certificate. The historical Bayesian-count diagnostic is identically zero; opposite-flow comparisons provide the nontrivial diagnostic.
  \item \textbf{Thermodynamic uncertainty relation.} The original application of the continuous-time TUR to discrete-time memory chains was unjustified. Appendix~\ref{app:tur} states the imported finite-time result under its continuous-time hypotheses and gives a stationary discrete-time counterexample.
  \item \textbf{Fractal geometry.} The proposed connection to quantum-fractal tensor networks remains speculative and is developed separately in \citealp{candler-qftn2025}.
\end{itemize}

\paragraph{Review provenance.} Claude assisted the foundational mathematical revisions; Uriel performed referee work, adjudication, and integration; DeepSeek supplied an independent adversarial audit; and Gemini reviewed the revised source and replayed its numerical checks. These were AI-assisted reviews, not independent human peer review. No new model training was conducted.

\subsection*{Human--AI collaboration disclosure}
\addcontentsline{toc}{subsection}{Human--AI collaboration disclosure}

\noindent\textbf{Human contribution.}
Justin Candler originated the research direction and is responsible for conceptual framing, research questions, source selection, interpretation, editing, and final claims and release decisions.

\noindent\textbf{AI contribution.}
Uriel, a project-level research harness within OpenAI's ChatGPT environment, supported synthesis, formalization, drafting, proof checking, numerical verification, and \LaTeX{} production. Claude, DeepSeek, and Gemini contributed as detailed above. Exact model identifiers are not consistently recorded.

\noindent\textbf{Collaborative process and verification.}
The iterative human--AI workflow included documented corrections, adversarial review, adjudication, and reproducible checks on synthetic mathematical systems. AI systems are acknowledged as research assistance, not authors. Independent human peer review, external replication, and trained-model validation remain outstanding. Final accountability rests with the human author.

\end{document}